\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,left=1.09in,right=1.09in,top=1.02in,bottom=1.08in,headheight=22pt,headsep=20pt,footskip=33pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,courier,mathpazo,microtype,fancyhdr,xcolor,enumitem,titlesec}
\usepackage[scaled=.91]{helvet}
\microtypesetup{expansion=false}
\definecolor{navy}{HTML}{17232C}
\definecolor{jade}{HTML}{20485A}
\definecolor{grayink}{HTML}{465D6D}
\usepackage[colorlinks=true,linkcolor=jade,urlcolor=jade,citecolor=jade,hyperfootnotes=false,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=0]{hyperref}
\hypersetup{pdftitle={Mordell-Lang for products of Drinfeld modules in generic characteristic},pdfsubject={Finite rank, Hasse derivatives and geometric Galois actions},pdfauthor={Thomas Coverdale}}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]

\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{jade}\leaders\hrule height\headrulewidth\hfill}}
\fancypagestyle{front}{\fancyhead[L]{}\fancyhead[R]{}\renewcommand{\headrulewidth}{0pt}}
\titleformat{\section}{\large\color{navy}\bfseries}{\thesection.}{.45em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{jade}}{\thesubsection.}{.4em}{}
\titlespacing*{\section}{0pt}{14pt plus 4pt minus 3pt}{5pt}
\titlespacing*{\subsection}{0pt}{10pt plus 3pt minus 3pt}{3pt}
\setlist{leftmargin=1.65em,topsep=3pt,itemsep=1pt,parsep=1pt}

\newtheoremstyle{main}{7pt}{6pt}{\itshape}{}{\bfseries\color{navy}}{.}{.5em}{}
\theoremstyle{main}
\newtheorem{primary}{Theorem}

\newtheorem{lemma}{Lemma}[section]

\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\newcommand{\tagline}[1]{\par\noindent\textbf{#1.}\enspace}
\newcommand{\Z}{\mathbb Z}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\papertitle}[1]{%
\thispagestyle{front}
\begin{center}
{\fontsize{19.5}{23.8}\selectfont\bfseries\color{navy}#1\par}
\vspace{7pt}
{\large Thomas Coverdale\par}
\end{center}\vspace{2pt}}
\newcommand{\disclosure}[1]{%
\begingroup\renewcommand{\thefootnote}{}\footnotetext{%
\noindent\textsc{AI use declaration.} #1}\endgroup}
\newenvironment{synopsis}{\begin{list}{}{\leftmargin=1.55em\rightmargin=1.55em}\item\small\textsc{Abstract.}\enspace}{\end{list}}

\newcommand{\entry}[3]{\par\medskip\noindent\hyperref[#1]{\textbf{\color{jade}#2}}\hfill{\color{grayink}\sffamily\small p.~\pageref{#1}}\par\nopagebreak\noindent #3\par}
\newcommand{\Fb}{\mathbf F_b}
\newcommand{\Fz}{\mathbf F_0}
\newcommand{\Ksep}{K^{\mathrm{sep}}}
\newcommand{\Fpc}{\overline{\mathbb F}_p}
\newcommand{\code}[1]{\mbox{\sffamily\small #1}}
\begin{document}
\pdfbookmark[1]{Principal results}{main}
\papertitle{Mordell--Lang for products of Drinfeld modules\\in generic characteristic}
\begin{synopsis}
We present a proof of the finite-rank Denis--Mordell--Lang conjecture for powers of a Drinfeld module in generic characteristic. For every closed subvariety and every finite-rank module of points, their intersection is a finite union of cosets cut out by connected algebraic submodules. Hasse derivatives recover translated polynomial relations at a fixed height scale. The geometric Galois action at infinity then yields an endomorphism relation. A Lean formalization proves the single-module theorem by a variant of this argument.

For products of different modules the same conclusion holds after twisting the action according to the ranks. For a division group spanned by $R$ points over a common extension of bounded degree, we bound the number of cosets by $C^{1+R}$ for equations of bounded degree. If the equations also have a field of definition of bounded degree, a small height neighbourhood of the division group gives the same Zariski closure of the intersection. For fixed $R\ge1$, the exponent $R$ in the inverse dependence of the radius on the sum of the generator heights is optimal in general. We also treat products of tensor powers of the Carlitz module.
\end{synopsis}
\entry{sec:assertion}{Powers of a single Drinfeld module}{Theorem~\ref{thm:mainfull} follows from the finitely generated case in Section~\ref{sec:global} and the descent in Section~\ref{sec:fullrank}. The Lean proof in \hyperref[sec:lean]{Appendix~\ref*{sec:lean}} derives the torsion case by two reductions and replaces the open image theorem by a commutant calculation.}
\entry{sec:mixedinfty}{Products of different modules}{Theorems~\ref{thm:mixfg}--\ref{thm:mixrank} use a comparison at infinity and two finite places. Example~\ref{ex:twists} explains the need for twists.}
\entry{sec:rankuniform}{Bounds as the group varies}{Theorem~\ref{thm:rankuniform} controls the number of cosets. Theorem~\ref{thm:thick} specifies a radius in terms of the heights of the spanning points.}
\entry{sec:tensor}{Carlitz tensor powers}{Theorem~\ref{thm:tensor} treats arbitrary products with repetitions and specifies the simultaneous action in characteristic $p$.}
\entry{sec:lean}{Lean formalization}{Appendix~\ref{sec:lean} gives the theorem statements and verification instructions. Appendices~\ref{sec:atlas}--\ref{sec:passage} compare the formal and written proofs.}
\disclosure{Thomas Coverdale directed the work through prompts. OpenAI's ChatGPT and Codex generated the mathematical results, arguments, examples and manuscript text, developed the Lean formalization, and reviewed the proofs and references. Coverdale has not independently verified the proofs or citations. The Lean verification covers Theorem~\ref{thm:mainfull} only.}
\clearpage
\section{The single and mixed statements}\label{sec:assertion}
The finite-rank problem asks when the points of a module can be Zariski dense in a variety. For a power of one Drinfeld module the expected answer is that an irreducible variety with dense intersection must be a translate of an algebraic submodule. For products, the stability condition on its direction requires care.

Let $A$ be the ring of functions regular away from a single closed point on a smooth projective geometrically integral curve over a finite field. Let $\Omega$ be an algebraically closed field of characteristic $p$ with an embedding $A\hookrightarrow\Omega$. A Drinfeld module $\phi$ in generic characteristic acts by additive polynomials $\phi_a$ with linear coefficient $a$ and positive Frobenius degree for nonconstant $a$. The rank is the constant ratio $\deg_\tau(\phi_a)/\dim_{\mathbb F_p}(A/aA)$ for nonconstant $a$, with $\tau(x)=x^p$. Write $\phi$ also for the coordinatewise action on a power of $\mathbb G_a$. An algebraic $\phi$-submodule will mean a connected reduced algebraic subgroup stable under every $\phi_a$. For an $A$-module of points $\Gamma$, finite rank means that $\Gamma\otimes_A\operatorname{Frac}(A)$ has finite dimension. Equivalently, there is a finitely generated submodule $\Lambda\subseteq\Gamma$ such that for every $x\in\Gamma$ some $0\ne a\in A$ satisfies $\phi_a(x)\in\Lambda$. This follows by choosing lifts of a basis, clearing denominators and killing the resulting torsion difference. We write $\mathcal T$ for the product of the coordinate torsion groups.

\begin{primary}[Denis--Mordell--Lang, single-module case]\label{thm:mainfull}
Let $g\ge1$, let $X\subseteq\mathbb G_a^g$ be a closed subvariety, and let $\Gamma\subseteq\Omega^g$ be a finite-rank $\phi$-module. Then there exist finitely many $\gamma_i\in\Gamma$ and algebraic $\phi$-submodules $H_i$ such that $\gamma_i+H_i\subseteq X$ and
\[
                X(\Omega)\cap\Gamma
                   =\bigcup_i\big(\gamma_i+(H_i(\Omega)\cap\Gamma)\big).
\]
\end{primary}

\tagline{The mixed statement}
Take modules $\phi_i$ for the same embedding $A\hookrightarrow\Omega$. Group their ranks into classes according as their ratio belongs to $p^{\mathbb Z}$. Within each class let $p^{s_i}$ be the largest rank divided by the rank in coordinate $i$. Theorem~\ref{thm:mixrank} gives the same decomposition for any additive $\Gamma$ whose coordinate projections lie in finite-rank $\phi_i$-modules, with $H_i$ replaced by connected reduced additive subgroups stable under
\[
                       (x_i)_i\longmapsto
                  (\phi_{i,a^{p^{s_i}}}(x_i))_i,\qquad a\in A.
\]
Equal ranks recover the ordinary action. Even when $\Gamma$ is not stable under the twisted action, each $H_i(\Omega)\cap\Gamma$ is an additive subgroup.

\begin{example}[A two-generator obstruction]\label{ex:twists}
Denis's characteristic-two example appears in \cite[Proposition~2.12]{De}. Here we use every prime $p$ and a free $A$-module of rank two. Set $A=\mathbb F_p[t]$. Denote the two actions by $U,V$, with
\[
        V_t=t+\tau,\qquad U_t=\tau^{-1} V_t^{\,p}\tau ,
\]
where the middle power means $p$-fold composition and $\tau^{-1}$ denotes inverse Frobenius on $\Omega$. Conjugation here takes the $p$th root of each coefficient and leaves all exponents unchanged. The coefficients of $U_t$ belong to $\mathbb F_p(t^{1/p})$. Its linear coefficient is $t$ and its rank is $p$, whereas $V$ has rank one. For all $a\in A$ the identity $\tau U_a=V_{a^p}\tau$ makes the graph $Y=\{(z,z^p)\}$ stable under $(U_a,V_{a^p})$.

Take $x=1/t$ and let $\Gamma$ be generated under the ordinary action by $(x,0)$ and $(0,x^p)$. At $t=0$ the two defining polynomials are monic with integral coefficients. On either axis a negative valuation is multiplied at each step by the ordinary degree, since the leading term uniquely has least valuation. Thus the nonzero terms of any polynomial combination of the iterates on that axis have distinct pole orders. Neither generator is $A$-torsion, so $\Gamma$ is free of rank two. The points
\[
                    \big(U_a(x), V_{a^p}(x^p)\big),\qquad a\in A,
\]
are distinct and exhaust $Y\cap\Gamma$. Indeed a pair $(U_a(x),V_b(x^p))$ lies on the graph precisely when $V_{b-a^p}(x^p)=0$, or equivalently $b=a^p$. The trace is therefore cyclic for the twisted action, generated by $(x,x^p)$. If an ordinary stable subgroup $H$ lies in $Y$, each $(z,y)\in H$ satisfies $V_t(y)=V_{t^p}(y)$. Thus $V_{t^p-t}(y)=0$, and $H$ is finite. This also rules out the untwisted mixed statements in \cite[Conjecture~2.4]{GT} and \cite[Conjecture~2.3]{Gex}, which require equality only on the trace. Indeed, the differences of points in each proposed coset belong to $Y$. Its direction on the trace is therefore an ordinary stable subgroup of $Y$ and is finite, whereas the trace is infinite.
\end{example}

\tagline{Scope and prior results}
Theorem~\ref{thm:mainfull} is the single-module conjecture of Denis \cite{D} in the form of \cite[Conjecture~2.2]{G}. Scanlon \cite{S} proves the torsion case. Ghioca \cite[Theorems~2.4 and~3.1]{G} assumes modular transcendence degree at least two and excludes positive-dimensional additive cosets in the variety. Theorem~\ref{thm:mainfull} removes both hypotheses. In particular it includes the field $\overline{\mathbb F_p(t)}$ and the finitely generated case of \cite[Conjecture~1.1]{GS}, including modules defined over global function fields.

For $A=\mathbb F_q[t]$ over global function fields, Ghioca and Tucker \cite[Theorems~2.5 and~4.1]{GT} give cyclic and finitely generated rank-one results. For two modules of equal rank, Binyamini, Novikov and Saettone \cite{BNS} treat the torsion problem. The present mixed argument uses the height lemmas for the individual modules and proves its own torsion statement. These results concern generic characteristic. Theorem~\ref{thm:tensor} below treats a particular class of higher-dimensional $t$-modules.

In a contemporaneous preprint, Goel \cite[Theorems A and B]{Goel} treats torsion in products and finite rank for curves and translates of algebraic subgroups. His formulation equalizes the Frobenius degrees by iteration. Both approaches use the action at infinity on sequences of increasing height. Here Hasse derivatives recover translated equations in arbitrary dimension. Our argument for arbitrary subvarieties rests on Proposition~\ref{prop:drglobal} for a single module and on the comparison in Sections~\ref{sec:mixedinfty} and~\ref{sec:mixheight} for mixed products. Neither proof uses Goel's theorems.

\tagline{Proof map}
Theorem~\ref{thm:mainfull} follows from Theorems~\ref{thm:drglobal} and~\ref{thm:rankreduce}, independently of Sections~\ref{sec:uniform}--\ref{sec:mixrank}. The key step is Proposition~\ref{prop:drglobal}. For a fixed finitely generated group, Theorem~\ref{thm:drquant} also gives a linear height bound for one of finitely many nonzero endomorphism combinations in terms of the heights of a polynomial and its value. Dividing a sequence of module points by longer iterates of $\Phi=\phi_t$ separates each point into a sum of large Frobenius powers and a remainder. Keeping $N+1$ terms leaves a proportion $O(p^{-N})$ of the original height. A polynomial relation of fixed degree $d$ on these points gives a translated space of relations on the remainders. Recovering a basis by derivatives costs only a polynomial in $N$, because products of at most $d$ of the $N+1$ coefficients span all coefficients needed. The height saving survives that cost.

The next step compares two descriptions of the same translation. The equations and their geometric conjugates have small coefficients, forcing the translating vector to be small modulo the stabilizer. For powers of one module the Galois action at infinity supplies all sufficiently deep inverse iterates up to negligible height. The left span of the corresponding rows $Q\Phi^{-m}$ contains $Q\Phi^j$ for every $j\ge0$. For mixed products, Sections~\ref{sec:mixedinfty} and~\ref{sec:mixheight} recover the required forward iterates by comparing the geometric representations in different coordinates. In each case a polynomial row of minimal support and minimal degree in one entry gives a relation among the coordinates.

\tagline{Dependencies of the extensions}
Lemma~\ref{lem:rankdeep} revisits the derivative estimates when the fields of the points vary with bounded degree. Theorem~\ref{thm:rankuniform} uses this lemma together with mixed torsion. Theorem~\ref{thm:thick} combines that bound with a small-point theorem and a simultaneous approximation argument. Theorem~\ref{thm:tensor} returns to the translated equations of Section~\ref{sec:global} and proves its own representation and torsion statements.

\section{Derivatives and the representation at infinity}\label{sec:drjets}
Put $\tau(x)=x^p$. We use skew multiplication $\tau c=c^p\tau$, so multiplication of additive polynomials means composition. Over a perfect coefficient field the skew series with exponents bounded above form a division ring. Indeed one can factor out the leading monomial and invert the remaining principal unit geometrically. A nonzero product has degree the sum of the degrees.

Choose a nonconstant $t\in A$, so that $A$ is finite over $\mathbb F_p[t]$. Write $\Phi=\phi_t$ and $r=\deg_\tau\Phi>0$. Fix $K\subset\Omega$ finitely generated over $\mathbb F_p$ containing the data for the finitely generated case. The finite-rank argument will only require a finite list of rational spanning points. The restriction to $\mathbb F_p[t]$ is itself a Drinfeld module of generic characteristic, now of rank $r$. This is the module used for the representation at infinity. Finite generation over $A$ implies finite generation for the restriction since $A$ is finite over $\mathbb F_p[t]$.
Set $A_0=\mathbb F_p[t]$ and write
\[
   F=\mathbb F_p(t),\quad F_\infty=\mathbb F_p((t^{-1})),\quad
   \mathcal L=\overline K((\tau^{-1})).
\]
The skew series ring uses the Frobenius multiplication rule. The embedding $A_0\to\mathcal L$ given by $t\mapsto\Phi$ extends by continuity and inversion to $F_\infty$. Define
\[
 \mathcal O=\operatorname{Cent}_{\overline K[\tau]}(\Phi),\qquad
 E=\mathcal O\otimes_{A_0}F,\qquad E_\infty=\mathcal O\otimes_{A_0}F_\infty.
\]
By Drinfeld's endomorphism theorem, as recalled in Zywina \cite[\S1.2]{Z}, $\mathcal O$ is commutative and finite projective over $A_0$, and $E,E_\infty$ are fields in $\mathcal L$. In particular all of $\mathcal O$ commutes with $\phi(A)\subseteq\mathcal O$.

\subsection{All derivatives at once}

Take a separating transcendence basis of $K$ over $\mathbb F_p$, of size $b$. For a tuple $U=(U_1,\ldots,U_b)$ of indeterminates, translate the basis by $U$ and extend the resulting Taylor homomorphism to $K^{\rm sep}$ by lifting simple roots with their prescribed constant terms. Write
\[
   \mathcal D_U(x)=\sum_{\nu\in\mathbb N_0^b} D_\nu(x)\,U^\nu,\qquad
   D_0(x)=x,\qquad
   D_\nu(xy)=\sum_{\alpha+\beta=\nu}D_\alpha(x)D_\beta(y).
\]
All coefficient operations of a given order use only a finite truncation. Successive translations by independent tuples add, by uniqueness of the lift. Thus
\[
         D_\mu D_\nu=\binom{\mu+\nu}{\mu} D_{\mu+\nu}.
\]
Here $\mathbb N_0$ includes zero, and a star on a field in Section~\ref{sec:global} will denote an ultrapower. The common constants are $\overline{\mathbb F}_p$. Indeed the basis is a $p$-basis in each finite separable intermediate field. Modulo $(U_1^{p^m},\ldots,U_b^{p^m})$, Taylor expansion of a field element in the monomial basis over $p^m$th powers is ordinary translation of a polynomial of individual degrees below $p^m$. Only constant polynomials stay constant in the translation variables. Thus an element with all positive derivatives zero lies in every $p^m$th-power subfield of one fixed finitely generated field. A nonconstant element has a pole of nonzero integral order on a normal projective model, which excludes this possibility.

\begin{lemma}[Hasse derivatives and constant coefficients]\label{lem:drwr}
For any finite list $a_i\in K^{\rm sep}$ independent over $\overline{\mathbb F}_p$, the columns $(D_\nu a_i)_\nu$ are independent over $\overline K$.
\end{lemma}
\begin{proof}
Any dependence can first be taken over $K^{\rm sep}$, since there are finitely many columns. Take a minimal dependent sublist, normalizing its last coefficient to $1$. All positive derivatives of the other coefficients vanish by induction on their total order. Indeed apply $D_\mu$ to each row of the relation. The terms with no derivative on the coefficients vanish by the iterated translation identity and the row $\mu+\nu$. Intermediate derivatives vanish by induction. The remaining relation among the preceding columns has coefficients the $D_\mu$ of the original coefficients. Minimality gives their vanishing. The original row at $\nu=0$ now contradicts independence over the constants.
\end{proof}

Choose a degree-zero series $Z=\sum_{m\le0}z_m\tau^m$ with coefficients in $K^{\rm sep}$, $z_0\ne0$, satisfying
\begin{equation}\label{eq:drconj}
                       \Phi Z=Z\tau^r .
\end{equation}
Successive coefficients require solving equations $a_r z_m^{p^r}-z_m=c$ with $c$ known from earlier choices, starting with a nonzero solution for $c=0$. These equations are separable.
Choose a divisorial valuation $v$ on a normal projective model of $K$ over the finite ground field. Extend it to $\overline K$ and write $\lambda(x)=-v(x)$, allowing $-\infty$ at zero. For each fixed $|\nu|$ we have
\begin{equation}\label{eq:drbound}
                  \lambda(D_\nu x)\le\lambda(x)+O_{v,\nu}(1),
                              \qquad x\in K .
\end{equation}
Indeed the discrete valuation ring $\mathcal O_v$ is a localization at a height-one prime of a finitely generated algebra. Derivatives up to total order $|\nu|$ of its elements have uniformly bounded pole order. This follows by writing polynomials in the generators, since at most $|\nu|$ differentiated factors occur in a term, and by taking reciprocals of elements of valuation zero in the truncated series ring. For arbitrary $x$ write $x=\pi^m u$ with $\pi$ a uniformizer and $u$ a unit. The coefficients up to total order $|\nu|$ of $(\mathcal D_U(\pi)/\pi)^m$ have uniformly bounded pole order for all $m\in\Z$ by the integral binomial expansion at $1$. This gives \eqref{eq:drbound}.

\subsection{The open image at infinity}
\begin{lemma}[Deep inverse iterates]\label{lem:drgalois}
Fix a finite extension $K'/K$ inside $\overline K$. For every sufficiently large $m$ there is a $\sigma\in\operatorname{Aut}(\overline K/K'\overline{\mathbb F}_p)$ such that
\[
                   \sigma(Z)Z^{-1}=1+\Phi^{-m}.
\]
\end{lemma}
\begin{proof}
Put $D=\operatorname{Cent}_{\mathcal L}(\Phi)$ and $B=\operatorname{Cent}_D(E_\infty)$. By Zywina \cite[Theorem~1.2 and Lemma~2.2]{Z} for the restriction to $\mathbb F_p[t]$, the Weil representation at infinity has image whose intersection with $B^\times$ is an open subgroup of finite index in $B^\times$. Apply this theorem over $K'$, enlarged if necessary to define all endomorphisms. This is still a finitely generated field. Our $Z$ is admissible in \cite[Lemma~2.2]{Z}, since conjugation by $Z$ sends $\Phi$ to $\tau^r$ in the sense of \eqref{eq:drconj}, and hence
$Z^{-1}\phi(F_\infty)Z=\mathbb F_p((\tau^{-r}))$.
The representation is
\[
                   \rho(\sigma)=\sigma(Z)\tau^{\deg\sigma}Z^{-1}
\]
by \eqref{eq:drconj}, with the Weil degree measured relative to $\mathbb F_p$. The elements $\Phi^{-m}$ lie in the center of $D$ and have $\tau$-degrees $-rm$. Thus $1+\Phi^{-m}\in B^\times$ tends to $1$ and eventually lies in the open image intersection. Its $\tau$-degree is zero. By \cite[Lemma~2.2(iv)]{Z}, each preimage has Weil degree zero, hence fixes $\overline{\mathbb F}_p$. Extend it uniquely across the purely inseparable closure. The resulting automorphism fixes $K'$ and gives the displayed identity.
\end{proof}

\section{Arbitrary subvarieties and finitely generated modules}\label{sec:global}

We retain the single Drinfeld module and the notation $\Phi,r,E,\mathcal O,Z$ of Section~\ref{sec:drjets}. In particular $\Phi Z=Z\tau^r$, with $Z$ of degree zero and coefficients in $K^{\rm sep}$. Write $z_j$ for its coefficient at $\tau^j$ for $j\le0$, and put $z_j=0$ for $j>0$.

\begin{primary}\label{thm:drglobal}
Let $\phi$ be a Drinfeld module of generic characteristic and let $\Gamma\subset\mathbb G_a^g$ be a finitely generated module for its diagonal action. For every closed subvariety $X$ of $\mathbb G_a^g$, the intersection $X\cap\Gamma$ is a finite union of sets
\[
                  \gamma+(H\cap\Gamma),
\]
where $\gamma\in\Gamma$ and $H$ is a connected reduced algebraic $\phi(A)$-submodule with $\gamma+H\subseteq X$.
\end{primary}

We prove a stronger assertion about algebraic relations at a prescribed height scale. A truncation in inverse Frobenius removes all but an exponentially small proportion of the height of the inputs. Translating the polynomial relations by this truncation gives a space of equations whose coefficients can be recovered by linear algebra on Hasse derivatives. Its matrix size grows only polynomially with the truncation length. The resulting height bound holds also for its geometric Galois conjugates. Comparing translations of these spaces will produce an additive relation among the inputs modulo terms of negligible height.

\subsection{Height and the action of series}\label{sec:series}

Fix a normal projective model of $K$ over a finite field and an ample polarization. Use the absolute logarithmic function-field height $h$ on $\overline K$, normalized by extension degree. Explicitly, sum positive pole orders with the degrees of the prime divisors on the model, using the pulled-back polarization on each finite normalization and dividing by the field degree. Compatibility follows from the projection formula for divisors. Principal divisors have degree zero. In particular
\[
 h(ab),\, h(a+b)\le h(a)+h(b),\qquad h(1/a)=h(a)\ (a\ne0),
 \qquad h(a^{p^j})=p^j h(a) \quad(j\in\mathbb Z).
\]
A root of a monic polynomial has height at most the sum of the coefficient heights, by the local pole bound. A polynomial $P$ of degree $d>0$ gives $h(P(a))=d h(a)+O_P(1)$, by using the leading term at poles beyond the local thresholds. For a determinant we may use the sum of the heights of all entries, by the local maximum bound on products of entries.

For the Hasse derivatives of Section~\ref{sec:drjets}, we use the estimates
\begin{equation}\label{eq:drheightder}
 \begin{aligned}
 h(D_\nu a)&\le h(a)+O_{\nu,S}(1)
           &&(a\in K\text{ with poles in a fixed finite set }S),\\
 h(D_\nu a)&\ll_\nu h(a)+1 &&(a\in K).
 \end{aligned}
\end{equation}
Indeed for fixed $\nu$, off finitely many divisors the derivatives up to $\nu$ preserve the valuation ring. To see this, use generators of the coordinate rings on a finite affine cover and omit the poles of their derivatives. Localization at units preserves integrality. At such a place a pole of order $m$ gives pole order at most $m+|\nu|$, by Taylor expansion of a unit times a power of a uniformizer. At the remaining places use \eqref{eq:drbound}. Summing gives both estimates. The first estimate has leading coefficient $1$ independently of $\nu$.

Take a nonprincipal ultrafilter $\mathcal U$ on the positive integers. A star denotes an ultrapower, identifying sequences equal on a set in the ultrafilter. Fix positive real scales $M_n\to\infty$ and write
\[
 \mathbf F=(\overline K)^*,\qquad
 H(a)=\lim_{\mathcal U} h(a_n)/M_n,\qquad
 \mathbf F_b=\{H<\infty\},\qquad
 \mathbf F_0=\{H=0\}.
\]
Limits may take the value $+\infty$. The field $\mathbf F$ is algebraically closed, by choosing roots coordinatewise. Its subsets $\mathbf F_b,\mathbf F_0$ are fields by the height inequalities, and are relatively algebraically closed in it by the monic root bound. Both contain the diagonal copy of $\overline K$. In using $H$, an equality or inequality of representatives on any member of $\mathcal U$ suffices.

The additive quotient $\mathbf M=\mathbf F_b/\mathbf F_0$ has metric $d([a],[b])=H(a-b)$. The triangle inequality shows that changing either representative by an element of $\mathbf F_0$ preserves this distance. Multiplication by a nonzero element of $\mathbf F_0$ preserves this distance, by applying the height inequality in both directions. On the metric completion $\widehat{\mathbf M}$ there is a left vector space structure over
\[
                  \mathbf L=\mathbf F_0((\tau^{-1})).
\]
Indeed a monomial $c\tau^j$ with $c\ne0$ scales distances by $p^j$. Terms of a series with exponents below $-N$ therefore contribute at most $H(a)\sum_{j<-N}p^j$ to the size of its value on $a$. These additive operators extend continuously to the completion. For series supported in degrees $j\le J$ and $k\le K_1$, the double sum for composition at $[a]$ is bounded in total distance from zero by $H(a)\sum_{j\le J,\,k\le K_1}p^{j+k}$. It can therefore be grouped by $j+k$ in the complete metric group. The rule $\tau^j c=c^{p^j}\tau^j$ gives exactly the skew product on each diagonal. Every nonzero series is invertible in this skew field. We write $[a]$ for the class of a tuple in the completed space coordinatewise.

\begin{proposition}[Algebraic relations at one height scale]\label{prop:drglobal}
Let $\Lambda\subset K$ be a finitely generated $\mathbb F_p[\Phi]$-module, $x\in(\Lambda^*)^g$, and $H(x_i)<\infty$ for every $i$. If the $[x_i]$ are left linearly independent over $E$ in $\widehat{\mathbf M}$, the $x_i$ are algebraically independent over $K^*\cap\mathbf F_0$.
\end{proposition}

\subsection{A truncation with constant inputs}\label{sec:trunc}

All $D_\nu$ act componentwise on $(K^{\rm sep})^*$. Denote their common constant field by $C_*$, consisting of the elements killed by all $D_\nu$ with $\nu\ne0$. Use the field
\[
                         L=K^{\rm sep} C_*
                   \ \subseteq\ (K^{\rm sep})^*.
\]
Here $D_\nu$ ranges over ordinary finite multi-indices. The product and iteration formulas hold componentwise. The minimal-dependence proof of Lemma~\ref{lem:drwr} therefore works in the ultrapower with constant field $C_*$, without identifying it with an ultrapower of the algebraic constants. In particular, a finite list has the same linear rank over $C_*$ as its matrix of all Hasse derivatives over $(K^{\rm sep})^*$. For a list of diagonal elements of $K^{\rm sep}$ independent over $\overline{\mathbb F}_p$, Lemma~\ref{lem:drwr} gives a nonzero minor using finitely many derivative rows. The same minor stays nonzero in the ultrapower. Hence the list is independent over $C_*$, proving linear disjointness of $K^{\rm sep}$ and $C_*$ over $\overline{\mathbb F}_p$. Thus each geometric Galois automorphism of $K^{\rm sep}/K$ extends to $L$ fixing $C_*$ pointwise. This action on $L$ need not agree with the componentwise action on sequences. In particular the coordinates of $u_N$ below belong to $K^*\cap L$ and may move under the action on $L$. We apply $\sigma$ to diagonal coefficients and fix the inputs in $C_*$. We never assume that $\sigma$ preserves the height $H$ on $L$.

\tagline{Bounded coefficient fields}
For Proposition~\ref{prop:drglobal} one can make all these choices inside $\mathbf F_b$. Put
\[
 J_b=\{z\in(K^{\rm sep})^*:H(D_\nu z)<\infty\text{ for every fixed }\nu\},
 \qquad C_b=C_*\cap\mathbf F_b,\qquad L_b=K^{\rm sep}C_b.
\]
The order zero condition is included. The product and inverse rules make $J_b$ a field. Iterativity gives stability under each derivative, and the joint constants in $J_b$ are $C_b$. The preceding minor argument applies with $C_b$ in place of $C_*$. In particular the geometric action on $L_b$ fixes $C_b$, and $L_b\subset J_b$. Estimate~\eqref{eq:drheightder} puts $K^*\cap\mathbf F_b$ in $J_b$. The inner factors in the next proof have bounded normalized height and lie in $C_b$. Hence one may take the initial space of equations over $L_b$ and run the recovery argument there throughout. This choice avoids any assumption that every joint constant has bounded height.

\begin{lemma}\label{lem:drtail}
For each integer $N\ge0$ there is a vector $u_N\in L^g$ whose entries lie in the $C_*$-span of $z_0,\ldots,z_{-N}$, with
\[
           s_N=x-u_N\in(K^*)^g,\qquad H(s_{i,N})\ll p^{-N}.
\]
The $s_{i,N}$ are represented by elements with poles in a fixed finite set. For every geometric automorphism $\sigma$ as above,
\[
             [\sigma u_N]\longrightarrow \sigma(Z) Z^{-1}[x]
                    \qquad (N\longrightarrow\infty).
\]
\end{lemma}
\begin{proof}
For $k\ge1$ fix representatives of $\Lambda/\Phi^k\Lambda$, a finite group since it is finitely generated over $\mathbb F_p[t]/(t^k)$. Write
\[
              x_{i,n}=\Phi^{k_n}(y_{i,n})+b_{i,n}
\]
with $y_{i,n}\in\Lambda$, $b_{i,n}$ a representative and $k_n\to\infty$ sufficiently slowly. We require that the maximum representative height, the sum of the coefficient heights of $\Phi^{k_n}$, and the height error in $h(\Phi^{k_n}(y))=p^{rk_n}h(y)+O_{k_n}(1)$ all be $o(M_n)$. This is possible since the bounds are finite for each fixed $k$. Consequently $p^{rk_n}h(y_{i,n})/M_n$ has finite ultralimit.

Write $Z^{-1}=\sum_{a\ge0} b_{-a}\tau^{-a}$ in $\overline K((\tau^{-1}))$. For $a>0$, comparison of the coefficient of $\tau^{-a}$ in $ZZ^{-1}=1$ gives
\[
           z_0 b_{-a}=-\sum_{j=1}^a z_{-j} b_{-(a-j)}^{p^{-j}}.
\]
Starting with $b_0=z_0^{-1}$, raising this identity to $p^a$ proves by induction that $b_{-a}^{p^a}\in K^{\rm sep}$. Set $Y_i=(y_{i,n}^{p^{rk_n}})_n$ and let $c_a=(b_{-a}^{p^{rk_n}})_n$. We further slow $k_n$ so that $p^{rk_n}h(b_{-a})/M_n\to0$ for each fixed $a$, by diagonal choice. Explicitly, take increasing bounds $B_k\ge1$ for the three costs above and for $p^{rk}h(b_{-a})$ with $0\le a\le k$. Take $k_n$ maximal in $1\le k\le n$ with $kB_k\le M_n$, using $1$ when the set is empty. Each fixed $k$ eventually qualifies and the selected costs are at most $M_n/k_n$. This rule also works when $M_n$ tends to infinity only along $\mathcal U$, with all limits then taken along $\mathcal U$. Thus $c_a\in\mathbf F_0$. No separability of $b_{-a}$ itself is required. For fixed $a,j$ and $rk_n\ge a+j$,
\[
          (b_{-a}^{p^{rk_n}})^{p^{-j}}
                =(b_{-a}^{p^a})^{p^{rk_n-a-j}}\in K^{\rm sep}.
\]
The same argument works for $Y_i$. In each case the fixed inverse powers belong to $C_*$: the Taylor series of a $p^e$th power has all its exponents divisible by $p^e$, and $e$ tends to infinity. Values outside a member of $\mathcal U$ can be replaced by zero when necessary.

Define the triangular truncation
\[
              u_{i,N}=\sum_{a,j\ge0,\ a+j\le N}
                   z_{-j}\big(c_a Y_i^{p^{-a}}\big)^{p^{-j}}.
\]
By $Z\tau^{rk_n}Z^{-1}=\Phi^{k_n}$, this is exactly the sum of the top $N+1$ terms of $\Phi^{k_n}$ evaluated at $y_{i,n}$, for $rk_n\ge N$. It belongs to $K^*$. Indeed the coefficient of $\tau^{rk_n-a-j}$ arising from this pair of indices is $z_{-j} b_{-a}^{p^{rk_n-j}}$. On collecting equal powers these coefficients belong to $K$. By the coefficient and representative bounds,
\[
 H(s_{i,N})\le H(Y_i)\sum_{\ell>N}p^{-\ell}
             =\frac{H(Y_i)}{p-1}\,p^{-N}.
\]
For the pole support, outside the poles of the generators of $\Lambda$ and of the coefficients of $\Phi$, all elements of $\Lambda$ and every coefficient of every iterate are integral. This applies to the collected truncation and its remainder. Finally in $\widehat{\mathbf M}$ the series
\[
                  W_i=\sum_{a\ge0} c_a\tau^{-a}[Y_i]
\]
converges absolutely. The triangular sums $[\sigma u_{i,N}]$ converge to $\sigma(Z)W_i$ since $\sigma$ fixes the constant inputs. Taking $\sigma=1$ gives $ZW_i=[x_i]$, proving the assertion.
\end{proof}

\subsection{Recovering the translated equations}

To prove Proposition~\ref{prop:drglobal}, suppose there is a nonzero polynomial relation on $x$ over $K^*\cap\mathbf F_0$. Write the relation as $\sum_\alpha a_\alpha x^\alpha=0$ with a nonzero finite tuple $a$. Since the coefficients need not lie in $L$, introduce a second tuple of indeterminates $A=(A_\alpha)_\alpha$ and use $P_0(X,A)=\sum_\alpha A_\alpha X^\alpha$. Choose $d$ at least its total degree in all variables. Let $W$ be the $\mathbb F_p$-space of polynomials of total degree at most $d$ in these variables, write $W(L)$ for its extension to $L$, and put
\[
 \begin{aligned}
        I&=\{P\in W(L):P(x,a)=0\},\\
        I_N&=\{P\in W(L):P(s_N,a)=0\}=T_{u_N}I,\qquad
        T_v P(X,A)=P(X+v,A).
 \end{aligned}
\]
Translations act on the $X$ variables alone. We give coordinates to a subspace of $W$ by the reduced row echelon matrix of a basis in a fixed monomial order. The number of entries depends only on $W$.

\begin{lemma}\label{lem:drsmallmatrix}
There is a constant $B$ independent of $N$ and of the geometric automorphism $\sigma$ such that every echelon coordinate $e$ of $\sigma I_N$ satisfies
\[
                             H(e)\le B(N+1)^{3d}p^{-N}.
\]
\end{lemma}
\begin{proof}
Choose an $L$-basis of $I$ and clear its denominators in $L=K^{\rm sep}C_*$. Its coefficients now lie in the $C_*$-span of a fixed finite list in $K^{\rm sep}$. Translating by $u_N$ gives a basis of $I_N$ with coefficients in the $C_*$-span of a list $\beta_1,\ldots,\beta_l$ in $K^{\rm sep}$. We may take the original list multiplied by all products of at most $d$ entries from $z_0,\ldots,z_{-N}$. Hence $l=O((N+1)^d)$.

Let $M$ run over the monomial basis of $W$. Form the matrix with columns indexed by $(j,M)$ and rows by $\nu$, with entries
\[
                            D_\nu(\beta_j M(s_N,a)).
\]
Each entry has $H$ at most $C p^{-N}$ for a constant $C$ independent of the row. Here the order of the limits matters. For any fixed $N,\nu$, the derivatives of $\beta_j$ have height independent of the sequence index. The finitely many derivatives of the entries of $a$ have $H=0$ by \eqref{eq:drheightder}. All derivatives of any given $s_{i,N}$ of orders up to $\nu$ have pole divisors bounded simultaneously by the pole divisor of $s_{i,N}$ plus a fixed divisor independent of the sequence index, by \eqref{eq:drbound} and the fixed pole support. Taking local maxima in the product rule therefore costs at most $d\sum_i H(s_{i,N})$, even if very many derivatives appear. This proves the uniform bound.

Choose finitely many rows of full row-span rank. The selected multi-indices are standard and may depend on $N$. No derivative of order depending on the sequence index $n$ is used. The bound for each entry holds after taking the ultralimit in $n$ with $N$ and the derivative index fixed. The kernel has a basis over $C_*$ in the following precise sense. Select pivot columns. By the Wronskian criterion these columns correspond to a $C_*$-basis of the span of the original undifferentiated list. The unique expressions for the other columns in terms of them therefore have coefficients in $C_*$. Cramer's rule and the determinant bound give each coefficient height $H=O(l^2p^{-N})$, with constants depending on $W$. Taking the associated elementary kernel vectors gives a basis for all $C_*$-linear relations on the list.

Each kernel vector $(b_{jM})$ yields a polynomial $\sum_{j,M} b_{jM}\beta_j M$ in $I_N$. They span $I_N$ over $L$, since the translated basis chosen at the start has precisely this form. Under $\sigma$ the coefficients $b_{jM}$ are fixed and each $\sigma\beta_j$ still has $H=0$. Summing over $j$ costs at most another factor $l$ in the height bound. Choosing a basis among these generators and reducing it to echelon form requires a bounded number of field operations, depending only on $W$. The resulting bound is $O(l^3p^{-N})=O((N+1)^{3d}p^{-N})$.
\end{proof}

\subsection{Stabilizers and Galois translations}

View the spaces of equations over $\mathbf F$ by scalar extension. For a conjugate space, apply $\sigma$ to an $L$-basis first and then extend scalars to $\mathbf F$. This definition is independent of the basis. It requires no action of $\sigma$ on all of $\mathbf F$ or on the tuple $(x,a)$. Define
\[
                  S=\{v\in\mathbf F^g:T_v I=I\}.
\]
This is a proper closed additive subgroup. Indeed translation matrices on $W$ are polynomial in $v$, and if every translation preserved $I$, the chosen polynomial relation would vanish identically in $X$ after specialization at $a$. In detail, $P_0$ belongs to $I$ and every element of its scalar-extended space still vanishes at $(x,a)$. If every $v$ were in $S$, then $P_0(x+v,a)=0$ for all $v\in\mathbf F^g$, contrary to $a\ne0$.

\begin{lemma}\label{lem:drstabilizer}
The subgroup $S$ has defining equations over $\mathbf F_0$. For every additive polynomial $Q(X)=\sum_i Q_i(X_i)$ over $\mathbf F_0$ vanishing on $S$ and every geometric $\sigma$ with $\sigma I=I$, we have
\[
                    \sum_i Q_i\big(\sigma(Z)Z^{-1}-1\big)[x_i]=0
                          \quad\text{in }\widehat{\mathbf M}.
\]
Products in this display are compositions in $\mathbf L$.
\end{lemma}
\begin{proof}
The entries of the polynomial matrix
\[
                   I\ \xrightarrow{T_v}\ W\ \longrightarrow W/I
\]
cut out $S$, since $T_v$ is invertible. Their span as polynomials in $v$ is independent of the bases of source and target. It is also unchanged on replacing $I$ by $I_N$, since $T_{u_N}$ commutes with $T_v$ and induces the relevant isomorphisms on both spaces. Compute this span using the echelon matrix of $I_N$ and the complementary nonpivot monomials. Its own echelon coordinates involve only a bounded number of field operations on the coordinates of $I_N$, because the dimensions and degrees are fixed. Lemma~\ref{lem:drsmallmatrix} bounds their $H$ by $O((N+1)^{3d}p^{-N})$. They are independent of $N$, so belong to $\mathbf F_0$.

Put $\delta_N=\sigma u_N-u_N$. Since $\sigma I=I$ we have $T_{\delta_N} I_N=\sigma I_N$. The set of all $v$ satisfying $T_v I_N=\sigma I_N$ is $\delta_N+S$. It is defined by the entries of the matrix
\[
                   I_N\ \xrightarrow{T_v}\ W\ \longrightarrow W/\sigma I_N.
\]
Once more the number and degrees of these equations are bounded and their coefficients have $H$ tending to zero. We explain why $H(Q(\delta_N))$ tends to zero along a nonprincipal ultrafilter on $N$.

Take a second ultrapower of $\mathbf F$, this time indexed by $N$, and its subfield
\[
             F_{00}=\{(b_N):\lim_{\mathcal U,N} H(b_N)=0\}.
\]
The height inequalities and the monic root bound show that $F_{00}$ is algebraically closed. The displayed equations for the translating coset have coefficients in $F_{00}$ and a common solution $(\delta_N)$ in the larger field. By the Nullstellensatz they have a solution $(v_N)$ in $F_{00}^g$. To see that the system is a single finite system over the second ultrapower, use the echelon bases and complementary nonpivot monomials on the two sides of the matrix. Its size and the set of possible powers of $v$ do not depend on $N$. Thus the finitely many equations hold simultaneously for $v_N$ on a member of the second ultrafilter. For these indices $\delta_N-v_N\in S$. Thus $Q(\delta_N)=Q(v_N)$ there, and the latter has $H$ tending to zero along the ultrafilter since all coefficients of $Q$ are in $\mathbf F_0$. Finally $[\delta_N]$ converges in the ordinary metric to $(\sigma(Z)Z^{-1}-1)[x]$ by Lemma~\ref{lem:drtail}. The map on the completed space induced by $Q$ is continuous, since each of its nonzero monomial operators of exponent $p^j$ scales distances by $p^j$. Its value at the ordinary limit must be zero, since its distances to zero have ultralimit zero.
\end{proof}

\subsection{From iterates to a polynomial row}

The following lemma also applies after normalizing the actions in Section~\ref{sec:mixheight}. It uses only polynomial division and the invertibility of Frobenius on $\widehat{\mathbf M}$.

\begin{lemma}[A polynomial row of minimal support]\label{lem:polyrow}
Let $\Theta_j\in\overline K[\tau]$ have positive $\tau$-degree and common linear coefficient $t$, transcendental over $\mathbb F_p$. Set $T=\operatorname{diag}(\Theta_j)$ and let $w\in\widehat{\mathbf M}^{\,g}$ be a column. Suppose a nonzero row $Q\in\mathbf F_0[\tau]^g$ satisfies
\[
                            QT^m w=0\qquad(m\ge0).
\]
There are an index $h$, a nonzero $b\in\mathbb F_p[t]$ and a row $P\in\overline K[\tau]^g$ with
\[
       Pw=0,\qquad P_h=b(\Theta_h),\qquad
       P_j\Theta_j=\Theta_hP_j\quad\text{for every }j .
\]
\end{lemma}
\begin{proof}
The rows $R$ annihilating $T^m w$ for all $m\ge0$ form a left $\mathbf F_0[\tau]$-module stable under right multiplication by $T$. Fix a support of minimum cardinality among its nonzero rows and an index $h$ in that support. Choose such a row $R$ minimizing $\deg_\tau R_h$. Divide with $R_h$ on the right,
\[
                    R_h\Theta_h=C R_h+J,\qquad
                    J=0\ \text{or }\deg_\tau J<\deg_\tau R_h .
\]
The row $RT-CR$ belongs to the module. Its support is contained in the chosen support and its $h$th entry is $J$. If nonzero, this row contradicts one of the two minimality choices. Thus $R_j\Theta_j=CR_j$ for all $j$.

If $R_j\ne0$ has least exponent $v_j$, comparison of least exponents gives $C_0=t^{p^{v_j}}$ for the constant coefficient of $C$. All $v_j$ coincide because $t$ is transcendental. A common positive value $v$ would give $R=\tau^v R'$ since $\mathbf F_0$ is perfect. The invertibility of $\tau$ on $\widehat{\mathbf M}$ would put $R'$ in the same module with smaller pivot degree. Thus $R_h$ is separable as an additive polynomial.

Its finite kernel is stable under $\Theta_h$. Some nonzero $b\in\mathbb F_p[t]$ annihilates this finite $\mathbb F_p$-space under that action. Right division gives $b(\Theta_h)=D R_h$, since the remainder would have smaller degree and vanish on all $\deg(R_h)$ distinct roots, with ordinary degree here. The identity
\[
             DC R_h= D R_h\Theta_h=\Theta_h D R_h
\]
gives $DC=\Theta_h D$ by cancellation. Put $P=DR$. Then $P$ has the required identities.

Finally each nonzero $P_j$ has coefficients in $\overline K$. In $P_j\Theta_j=\Theta_hP_j$ first compare degrees, giving a common degree $r>0$ for $\Theta_j,\Theta_h$. Write their leading coefficients as $a_j,a_h$. Reading the equation from the highest power down, the coefficient $u$ at $\tau^\ell$ in $P_j$ satisfies
\[
                 a_h u^{p^r}-a_j^{p^\ell}u
                       =\text{an expression in already determined coefficients}.
\]
This is a nonzero polynomial equation over $\overline K$ at each step.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:drglobal}]
Under the assumed polynomial relation, take the proper subgroup $S$ of Lemma~\ref{lem:drstabilizer}. There is a nonzero additive polynomial $Q=\sum_i Q_i(X_i)$ over $\mathbf F_0$ vanishing on $S$. Indeed choose a polynomial of least degree vanishing on the subgroup over the algebraically closed field $\mathbf F_0$. For such a nonzero polynomial $Q$, translation by any point of the subgroup preserves $Q$, since the difference has strictly smaller total degree and still vanishes on the subgroup. Thus $Q(X+Y)-Q(X)-Q(Y)$ vanishes for every $Y$ in the subgroup. Its degree in $Y$ is smaller than that of $Q$, so it is identically zero by minimality. Additivity gives the asserted expression in powers of Frobenius by the binomial theorem. Vanishing persists over $\mathbf F$ by the Nullstellensatz.

A fixed finite extension of $K$ inside $K^{\rm sep}$ contains the diagonal coefficients needed to express a basis of $I$ over $L$ after clearing denominators as in Lemma~\ref{lem:drsmallmatrix}. Geometric automorphisms fixing this extension fix $I$, because their action on $L$ fixes $C_*$. By the open-image assertion in Lemma~\ref{lem:drgalois}, applied over that extension, for every sufficiently large $m$ one such automorphism satisfies $\sigma(Z)Z^{-1}=1+\Phi^{-m}$. Thus
\[
                      \sum_i Q_i\Phi^{-m}[x_i]=0\qquad(m\gg0).
\]
Take $T=\operatorname{diag}(\Phi,\ldots,\Phi)$ and let $U$ be the left $\mathbf L$-span of the rows $QT^{-m}$ for all $m$ beyond this threshold. All its rows annihilate $[x]$. Right multiplication by $T^{-1}$ is an injective left-linear endomorphism of $U$. Since $\dim_{\mathbf L} U\le g$, it is surjective. Thus $U$ is stable under right multiplication by $T$ and contains $QT^j$ for every $j\ge0$. Lemma~\ref{lem:polyrow} with $w=[x]$ gives a nonzero annihilating row with entries in $\mathcal O\subset E$, contradicting independence.
\end{proof}

\subsection{Descending to the original subvariety}

\begin{proof}[Proof of Theorem~\ref{thm:drglobal}]
It is enough to show that an irreducible $Y$ on which $Y\cap\Gamma$ is Zariski dense is a translate of a connected reduced algebraic $\phi(A)$-submodule. Apply this assertion to the components of the closure of $X\cap\Gamma$, each of which has a dense intersection. Work by induction on $\dim Y$, the dimension-zero assertion being immediate.

Take $K$ finitely generated containing all data including the coefficients of an $\mathbb F_p[\Phi]$-basis of $\mathcal O$, or of a finite generating set. Choose a sequence $x_n\in Y\cap\Gamma$ eventually avoiding each proper closed subset of $Y$ over $\overline K$. This is possible by countability and irreducibility. Then
\[
                         M_n=\max_i h(x_{i,n})\longrightarrow\infty.
\]
Indeed points of $\Gamma$ have poles in a fixed finite set. Under a height bound their pole divisors are bounded by a fixed divisor, giving only finitely many points by projectivity over the finite field. Drop any finitely many terms of zero maximum height. Write $x$ for the resulting tuple in the ultrapower with these scales. At least one $[x_i]$ is nonzero.

Let $k<g$ be the $E$-dimension of the space of rows $e$ with $\sum_i e_i[x_i]=0$. Extend a basis to an invertible $g$ by $g$ matrix over $E$ and clear denominators, obtaining a matrix $B$ over $\mathcal O$. The induced additive homomorphism on $\mathbb G_a^g$ is finite and surjective. In fact clearing denominators in the inverse gives a matrix $D$ over $\mathcal O$ with $DB=BD=\phi_b$ diagonally for some nonzero $b\in\mathbb F_p[t]$. The identity $DB=\phi_b$ makes each coordinate integral over the algebra generated by the outputs of $B$, and $BD=\phi_b$ gives surjectivity. All these maps commute with $\phi(A)$.

Write $Bx=(s,y)$ where $s$ has $k$ coordinates. Then $s$ lies in $(K^*\cap\mathbf F_0)^k$, and the classes of the entries of $y$ are independent over $E$. To see independence, a nonzero relation on the last rows of $B$ would put a nontrivial combination of them in the span of the first $k$ rows. The entries of $y$ come from a common finitely generated $\mathbb F_p[\Phi]$-module, since $\Gamma$ is finitely generated for the restricted action and all entries of $B$ commute with $\Phi$. Proposition~\ref{prop:drglobal} makes $y$ algebraically independent over $K^*\cap\mathbf F_0$, and hence over its algebraic extensions inside $\mathbf F$. It follows that
\[
                            B(Y)=Y_0\times\mathbb G_a^{g-k},
\]
where $Y_0$ is the closure of the projection on the first $k$ coordinates. For a polynomial $\sum_\alpha f_\alpha(S)Y'^\alpha$ over $\overline K$ vanishing on $B(Y)$, evaluation at $(s,y)$ gives a relation on $y$ over $(K^*\cap\mathbf F_0)\overline K$, an algebraic extension of the independence field. Thus $f_\alpha(s)=0$ for every $\alpha$. The preimage of any proper closed subset of $Y_0$ over $\overline K$ under the projected map from $Y$ is proper by density. The choice of sequence makes $s$ generic on $Y_0$, so each $f_\alpha$ vanishes on $Y_0$. As $B(Y)$ is closed by finiteness and both varieties are defined over $\overline K$, this proves the equality.

Now $\dim Y_0=\dim Y-(g-k)<\dim Y$, and $Y_0$ has dense intersection with the projection of $B\Gamma$, a finitely generated module. If $k=0$ the base is a point. Otherwise apply induction. Thus $B(Y)$ is a translate of an algebraic $\phi(A)$-submodule. Its full inverse image is a translate of a closed subgroup stable, after removing the translation, under $\phi(A)$. Finiteness gives that $Y$ is an irreducible component of this inverse image. Each such component is a translate of the reduced identity component, which is stable under $\phi(A)$ by connectedness. Taking the translating point in $Y\cap\Gamma$ completes the proof.
\end{proof}
\section{A general passage from finite generation to finite rank}\label{sec:fullrank}

Here $\phi$ is again a single Drinfeld module, acting on every coordinate. We spell out how to pass from a theorem for finitely generated groups to one for division points, including on varieties containing many additive cosets. This argument is independent of the proof of the finitely generated case in Section~\ref{sec:global}. Write $\mathcal T$ for the product of the coordinate torsion groups.

\begin{primary}[Finite-rank reduction]\label{thm:rankreduce}
Assume that in all powers of $\phi$, a closed irreducible variety with a dense intersection with a finitely generated $\phi$-module is a translate of a connected algebraic $\phi$-submodule. Then the same conclusion holds for every finite-rank $\phi$-module. Equivalently, for every closed variety $X$ its intersection with a finite-rank $\Gamma$ is a finite union of cosets $\gamma+(H\cap\Gamma)$ with $\gamma\in\Gamma$ and $H$ a connected algebraic $\phi$-submodule such that $\gamma+H\subseteq X$.
\end{primary}

The conjugate-counting argument follows Ghioca's proof of \cite[Theorem~3.1]{G}. When $X$ contains positive-dimensional cosets, the count must be made on a suitable open set. For the geometry of these exceptional loci and maximal directions see \cite[Theorems~2.4--2.5]{Gex}. The following determinantal argument is an instance of Scanlon's automatic uniformity method \cite[\S3 and the discussion following Theorem~4.7]{SU}. It records explicitly which connected directions can occur in a fiber. The torsion input here is \cite[Theorem~1]{S} on powers of the same Drinfeld module.

\begin{lemma}\label{lem:fewdirections}
For a fixed $X$, there is a finite list of connected algebraic $\phi$-submodules and a uniform integer $B$ such that, for every $x$, the torsion in $X-x$ is covered by at most $B$ translates of groups in the list, each contained in $X-x$.
\end{lemma}
\begin{proof}
Take $d$ bounding degrees of a set of defining equations for $X$. Write $V(y)$ for the vector of all monomials of degrees at most $d$ in $y$, including the constant. Choose torsion points $v_1,\ldots,v_l$ in $X-x$ whose vectors form a basis for the span of $V((X-x)\cap\mathcal T)$. If the trace is empty use no cosets. The length $l$ is bounded by the number of monomials. For each $l$ use the fixed closed rank locus
\[
      \operatorname{rank}\big(V(w_1),\ldots,V(w_l),V(y)\big)\le l
\]
in the $(l+1)$-fold product. By \cite{S} the Zariski closure of its torsion points is a finite union of translates of connected algebraic $\phi$-submodules, all contained in that locus. Take the fiber over $(v_1,\ldots,v_l)$. Write a fixed translate as $c+J$ and let $\pi$ project onto the first $l$ points. If the fiber is nonempty, it is a translate of $J\cap\ker\pi$ in the last factor. We take the reduced fiber on geometric points, since inseparable projections need not have reduced kernels. Its finitely many components have common direction $(J\cap\ker\pi)_{\mathrm{red}}^0$. This direction depends only on $J$ and $l$. Each $\phi_a$ preserves the kernel and sends its identity component into itself. Summing the component counts for the finitely many translates and taking the maximum over $l$ gives $B$. The entire fiber is contained in $X-x$, since every equation of degree at most $d$ vanishing at the $v_i$ is a linear form on the monomial vector and hence vanishes throughout the fiber. Every torsion point of $X-x$ belongs to this fiber, proving the uniform assertion.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:rankreduce}]
It suffices to take an irreducible $X$ with $X\cap\Gamma$ dense. For the general case apply this assertion to the components of the closure of the intersection. We induct on the ambient dimension. A point presents no issue.

First suppose that the translation stabilizer of $X$ contains a positive-dimensional connected algebraic $\phi$-submodule $H$. Project onto a subset $I$ of $\dim H$ coordinates algebraically independent on $H$. The restriction $H\to\mathbb G_a^I$ is a surjective group homomorphism with finite kernel, by density and closedness of the image. The subgroup $M$ of $H(\Omega)$ lying over $\operatorname{pr}_I\Gamma$ has finite rank. Indeed the projection is equivariant, and each element of its finite kernel is killed by a nonzero polynomial in $\Phi$ by finiteness of its orbit. Tensoring with $\operatorname{Frac}(A)$ thus identifies the spans of $M$ and $\operatorname{pr}_I\Gamma$. For each $x\in X\cap\Gamma$ choose a lift $h\in M$ of its projection. Then
\[
                x-h\in X_0=X\cap\{x_i=0:i\in I\},\qquad
                x-h\in\Gamma+M.
\]
Projecting the latter module onto the remaining coordinates preserves finite rank. By induction the points obtained in $X_0$ lie in finitely many translates of connected algebraic $\phi$-submodules contained in $X_0$. Adding $H$ to each gives such translates inside $X$. They are closed since sums of algebraic subgroups are closed. Density and irreducibility give the result.

In the remaining case use the finite list of positive-dimensional directions in Lemma~\ref{lem:fewdirections} for the uniform cover above. For each direction $H$, the set $\{x:x+H\subseteq X\}$ is closed, being the intersection of the $X-h$, and is proper in $X$ by the stabilizer hypothesis. Remove this finite union. On the resulting dense open set $U$, any member of the cover of the torsion of $X-x$ containing zero must be a singleton. Other members could still be positive dimensional. We therefore count conjugates lying in the same open set.

Choose a finitely generated field $K$ containing the data of $X,\phi$, the finitely many directions and generators for a rational spanning module of $\Gamma$. Denote that spanning module by $\Lambda$ and its division hull by $\mathcal D$. We have $\Gamma\subseteq\mathcal D$. For $x\in U\cap\Gamma$ choose $0\ne b\in A$ with $\phi_b(x)\in\Lambda\subseteq K^g$. The polynomial $\phi_b$ has derivative $b\ne0$, so $K(x)/K$ is separable. Each $K$-conjugate $y$ belongs to $U$, since the directions as well as $X$ are defined over $K$. Also $\phi_b(y-x)=0$. Membership of $y$ in the original $\Gamma$ is unnecessary. If $y-x$ belonged to a positive-dimensional member of the cover for $X-x$, then $y+H\subset X$ for one of the listed directions, impossible. Consequently $[K(x):K]$ is bounded by the uniform size of the cover, using separability. If the cover has at most $B$ members, then
\[
              [K(y-x):K]\le [K(x,y):K]\le B^2.
\]
Torsion points of bounded degree form a finite set \cite[Fact~3.4]{G}. A common nonzero $a\in\mathbb F_p[t]$ kills those differences. Indeed $A$ is finite over $\mathbb F_p[t]$, and each nonzero ideal of $A$ has finite quotient, so it meets $\mathbb F_p[t]$ nontrivially. Thus $\phi_a(x)$ is Galois invariant and separable over $K$, so belongs to $K^g$ on $U\cap\Gamma$. These images belong to $\mathcal D\cap K^g$. The tameness argument of the next subsection, cf.\ \cite{W}, puts them in one finitely generated module. Its preimage under $\phi_a$ is finitely generated by lifting generators and adjoining the finite kernel. The assumed theorem applies to its dense intersection with $X$.
\end{proof}

\subsection{Finite generation over the field of definition}
We recall the needed finite-generation argument for one coordinate. Let $M\subset K$ be a finite-rank module for $\mathbb F_p[t]$ acting by $\Phi$. Fix generators of its rational span from $M$. Outside a finite set of prime divisors of a normal projective model, those points and the coefficients of $\Phi$ are integral and its leading coefficient is a unit. Every $x\in M$ is integral there, since a nonzero multiple lies in the span of the chosen elements over $\mathbb F_p[t]$ and any pole would persist under that multiple. Write $H_0(x)$ for the maximum of zero and the pole orders at the remaining places. Bounded sets for this height are finite by projectivity over a finite field, and
\[
                    H_0(\Phi x)\ge p^r H_0(x)-O(1)
\]
by leading-term dominance at large poles. Torsion in $M$ is finite since its individual forward orbits are finite and the estimate forces a uniform height bound. Write $M'=M/M_{\rm tor}$ and let $s$ be its rank. Given $s+1$ elements of $M'$, clear denominators in a rational linear dependence. Cancel the largest power of $t$ common to the coefficients, using torsion-freeness. Reduction modulo $t$ now gives a nontrivial dependence in $M'/tM'$. Thus this quotient has dimension at most $s$ over $\mathbb F_p$. The kernel of $M/\Phi M\to M'/tM'$ is an image of the finite torsion submodule, proving finiteness of $M/\Phi M$. Choose a finite set of representatives $z$. In $x=\Phi y+z$ the height of $y$ is smaller than that of $x$ outside a fixed bounded set. Descent proves finite generation.

For use above, take in each coordinate the intersection with $K$ of the projection of the division hull. This intersection has finite rank over $\mathbb F_p[t]$, since $A$ is finite over $\mathbb F_p[t]$. The product of the resulting modules contains all of the images in question. Taking the $A$-span of a finite set of generators also gives a finitely generated module for the original action.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:mainfull}]
Theorem~\ref{thm:drglobal} applies in every ambient dimension. In the dense irreducible case one of its finitely many closed cosets must equal the whole variety. This supplies the hypothesis of Theorem~\ref{thm:rankreduce}, which gives the assertion.
\end{proof}
\section{Uniformity for a fixed finite-rank module}\label{sec:uniform}

\begin{corollary}\label{cor:uniform}
Fix $\phi$, $g$, a finite-rank $\Gamma$ and an integer $d$. There is a bound $B$ and a finite list of algebraic $\phi$-submodules such that the decomposition in Theorem~\ref{thm:mainfull} uses at most $B$ cosets and only directions in this list for every $X$ cut out by polynomials of degree at most $d$, with arbitrary coefficients in $\Omega$. In particular all finite intersections in this family have uniformly bounded size.
\end{corollary}
\begin{proof}
Apply the monomial-vector argument of Lemma~\ref{lem:fewdirections} with $\Gamma$ in place of torsion and with $X$ itself in place of the translate. For each of the finitely many possible basis lengths $l$, the rank locus is fixed. Apply Theorem~\ref{thm:mainfull} on it with the finite-rank group $\Gamma^{l+1}$. Take the algebraic cosets supplied by the theorem, then their fibers over the chosen basis tuples. As before these lie in $X$ and have only a fixed finite list of possible connected directions. In each component meeting $\Gamma$ use one intersection point as the translating point. Finally, in a finite intersection any contributing subgroup $H\cap\Gamma$ is finite, so the list gives a bound for the number of points as well.
\end{proof}

\begin{corollary}[Coefficient tuples for fixed inputs]
Fix $u_1,\ldots,u_g\in\Omega$ and $d$. For any system of polynomial equations of degree at most $d$ on
\[
                    \big(\phi_{a_1}(u_1),\ldots,\phi_{a_g}(u_g)\big),
                      \qquad (a_i)_i\in A^g,
\]
the set of coefficient tuples satisfying all the equations is a union of a bounded number of translates of submodules from a fixed finite list in $A^g$.
\end{corollary}
\begin{proof}
Take the image of the displayed $A$-linear map as $\Gamma$ and pull back the previous decomposition. The argument allows torsion among the $u_i$, since injectivity of the parameter map is never used. The inverse image of a nonempty coset in the image is a coset of the inverse image of its direction.
\end{proof}

\tagline{Dependence on the group}
The restriction to a fixed $\Gamma$ is necessary. Let $m\ge2$ be an integer that is not a power of $p$. The irreducible curve $y=x^m$ contains no positive-dimensional additive coset. Such a coset would equal the curve, which passes through zero, forcing $x^m$ to be additive. For each $N$ choose $N$ distinct points on the curve and take the module that they generate. By Theorem~\ref{thm:drglobal} its intersection with the curve is finite and has at least $N$ elements.

\tagline{Effectivity}
These bounds are existential. The arguments do not supply an algorithm to compute the cosets.

\section{Uniform height bounds for a fixed module}\label{sec:drquant}

Here $\Gamma\subseteq K^g$ is finitely generated for a single Drinfeld module $\phi$ acting diagonally. We use the height of Section~\ref{sec:global} and write $h(x)=\max_i h(x_i)$ for a tuple. For a polynomial $f$, let $h_c(f)$ denote the sum of its coefficient heights. We may enlarge $K$ by a fixed finite extension to contain the coefficients of generators of $\mathcal O$, retaining the absolute normalization of height.

\begin{primary}[A height bound for polynomial values]\label{thm:drquant}
Fix $d\ge1$. There exist a constant $C$ and a finite nonempty list of nonzero rows $U=(U_1,\ldots,U_g)\in\mathcal O^g$, depending only on the fixed data and $d$, such that
\[
           \min_U h\left(\sum_i U_i(x_i)\right)
                     \le C\big(1+h_c(f)+h(f(x))\big)
\]
for every $x\in\Gamma$ and every nonconstant $f\in K[X_1,\ldots,X_g]$ of degree at most $d$.
\end{primary}

\begin{proof}
We first give a multiscale consequence of Proposition~\ref{prop:drglobal}. Let $r_n\ge1$ be arbitrary real numbers and set
\[
        K_r=\{a\in K^*: \lim_{\mathcal U} h(a_n)/r_n<\infty\}.
\]
Here the star denotes the ultrapower, including its zero element. The inequalities for sums, products and inverses show that $K_r$ is a field. Suppose $x\in\Gamma^*$ and
\begin{equation}\label{eq:drallrows}
                \lim_{\mathcal U} h(Ux_n)/r_n=\infty
                        \qquad(0\ne U\in\mathcal O^g).
\end{equation}
Then $x$ is algebraically independent over $K_r$.

We prove this by induction on $g$. The empty tuple starts the induction. Put $M_n=1+h(x_n)$. Applying \eqref{eq:drallrows} to coordinate projections gives $\lim_{\mathcal U}M_n/r_n=\infty$. Thus $K_r\subseteq K^*\cap\mathbf F_0$ for this scale. The slow choice in Lemma~\ref{lem:drtail} works with divergence along $\mathcal U$, so Proposition~\ref{prop:drglobal} applies at this scale. As in the proof of Theorem~\ref{thm:drglobal}, choose a matrix $B$ over $\mathcal O$, invertible over $E$, with $Bx=(s,y)$, where $s$ has fewer than $g$ coordinates, all in $K^*\cap\mathbf F_0$, and the classes of the entries of $y$ are independent over $E$. The tuple $y$ is algebraically independent over $K^*\cap\mathbf F_0$ by Proposition~\ref{prop:drglobal}. Condition~\eqref{eq:drallrows} persists for $s$, because any nonzero row acting on $s$ gives a nonzero row acting on $x$ by composition with $B$. The tuple $s$ comes from a fixed finitely generated module. Thus by induction $s$ is algebraically independent over $K_r$, with the empty tuple as base case. The combined tuple $(s,y)$ is algebraically independent over $K_r$, since $K_r(s)\subseteq K^*\cap\mathbf F_0$. As $B$ is a polynomial map defined over the diagonal copy of $K\subseteq K_r$, we get
\[
      g=\operatorname{trdeg}_{K_r}K_r(s,y)
        \le \operatorname{trdeg}_{K_r}K_r(x)\le g .
\]
This proves the asserted independence.

Now enumerate the nonzero rows of $\mathcal O^g$. This list is countable because $\mathcal O$ is finite over $\mathbb F_p[t]$. If the theorem fails, choose $x_n,f_n$ with
\[
            h(Ux_n)>n r_n,\qquad
            r_n=1+h_c(f_n)+h(f_n(x_n))
\]
for every one of the first $n$ rows. The preceding assertion applies. But the bounded degree polynomials $f_n(X)-f_n(x_n)$ define a nonzero polynomial over $K_r$ vanishing at $x$. Nonzeroness follows because one of finitely many nonconstant monomials has nonzero coefficient on a set in the ultrafilter. This is a contradiction.
\end{proof}

\begin{corollary}\label{cor:druniform}
For fixed data and $d$ there exist $B,C$ and a finite list of connected reduced algebraic $\phi(A)$-submodules such that the following holds. Suppose $X$ is cut out by polynomials over $K$ of degree at most $d$ and coefficient heights $h_c$ at most $L$. Then $X\cap\Gamma$ is a union of at most $B$ sets $\gamma+(H\cap\Gamma)$, where $H$ belongs to the list, $\gamma\in\Gamma$, $\gamma+H\subseteq X$ and $h(\gamma)\le C(1+L)$.
\end{corollary}

\begin{proof}
First obtain a finite cover with the height bound, temporarily allowing the number of sets to vary. We induct on $g$. The whole space and the empty set are immediate. Otherwise use a nonconstant defining equation in Theorem~\ref{thm:drquant}. Each hit lies in a fiber $Ux=b$ with $U$ in a fixed finite list and $h(b)\ll1+L$. For each $L$ only finitely many such $b$ occur since $U\Gamma$ has fixed pole support. The number obtained this way could depend on $L$. We remove that dependence in the final paragraph.

Each $b\in U\Gamma$ lifts to some $\gamma_0\in\Gamma$ with $h(\gamma_0)\ll 1+h(b)$. Indeed choose finite representatives modulo $\Phi(U\Gamma)$ and fix lifts of them. Write $b=b_0+\Phi(b_1)$ with $b_0$ a representative. Then $h(b_1)\le p^{-r}h(b)+O(1)$. Repeat $k$ times with $p^{rk}$ comparable to $1+h(b)$, leaving a bounded-height element of $U\Gamma$, from a fixed finite set. Lift the resulting expression term by term, including this last element. The sum of the heights of the lifted terms is $O(p^{rk})$ by the geometric progression and $h(\Phi(z))\le p^r h(z)+O(1)$.

Let $H$ be the reduced identity component of $\ker U$. A fixed finite list of representatives for $(\Gamma\cap\ker U)/(\Gamma\cap H)$ added to $\gamma_0$ suffices to treat the fiber componentwise. Write $\gamma'$ for any such sum. If $U_h\ne0$, a finite surjection $P:\mathbb G_a^{g-1}\to H$ is given by
\[
           P(z)_j=U_h(z_j)\quad(j\ne h),\qquad
           P(z)_h=-\sum_{j\ne h}U_j(z_j).
\]
Indeed commutativity of $\mathcal O$ puts the image in $H$, and projection off coordinate $h$ is finite and surjective on the parametrizing space. The image therefore has dimension $g-1=\dim H$ and is closed. In fact each parameter $z_j$ is integral over the output algebra by its equation $U_h(z_j)=P(z)_j$. The subgroup $\Gamma\cap H$ is finitely generated since $A$ is Noetherian. Equivariance and surjectivity of $P$ show that $P^{-1}(\Gamma\cap H)$ is finitely generated by lifting generators and adjoining the finite kernel. This module, independent of $b$, is rational over a fixed finite extension. Pull back the equations by $z\mapsto\gamma'+P(z)$. Their degrees are bounded in terms of fixed data and their coefficient heights are $O(1+L)$. Induction and pushforward give the desired finite cover by translates with the height bound. In detail, a coset $\delta+J$ maps to $({\gamma'}+P(\delta))+P(J)$, where $P(J)$ is a connected algebraic submodule, and $h({\gamma'}+P(\delta))\ll 1+h({\gamma'})+h(\delta)$. Only the finitely many choices of $U$ affect the list of maps $P$ and the induction data. For $g=1$ the parameter space is a point.

Finally a second cover, with uniformly bounded size, follows by applying Theorem~\ref{thm:drglobal} to a fixed rank locus. Let $V(u)$ list all monomials of degree at most $d$. Choose $v_1,\ldots,v_l\in X\cap\Gamma$ whose vectors form a basis for the span of all $V(u)$ with $u\in X\cap\Gamma$. For each possible $l$, apply the theorem to $\Gamma^{l+1}$ and
\[
                \operatorname{rank}(V(w_1),\ldots,V(w_l),V(u))\le l.
\]
The fiber of its module intersection over $(v_1,\ldots,v_l)$ is precisely $X\cap\Gamma$, by linearity of the defining equations in $V(u)$. Each coset in the fixed decomposition has fiber empty or a translate of a fixed subgroup of $\Gamma$. Its Zariski closure therefore has uniformly boundedly many irreducible components. Consequently the closure of $X\cap\Gamma$ has uniformly boundedly many components. Each component lies in at least one of the finitely many closed cosets $\gamma+H$ of the first cover, by irreducibility. Taking one such coset per component proves the result.
\end{proof}
\section{Comparing different geometric Galois actions}\label{sec:mixedinfty}

Write $\boldsymbol\phi$ for the original coordinatewise action. Here $r_i=\deg_\tau\Phi_i$ for $\Phi_i=\phi_{i,t}$. These degrees differ from the ranks over $A$ by the same factor $\dim_{\mathbb F_p}(A/tA)$, so their ratios are unchanged. For the tuple $\phi_i$ with a common structure embedding fix exponents $s_i\ge0$ satisfying
\[
      r_i p^{s_i}=r_j p^{s_j}\qquad\text{if }r_i/r_j\in p^{\mathbb Z}.
\]
As in Section~\ref{sec:assertion}, take $r_i p^{s_i}$ to be the largest $r_j$ in the class of $r_i$. Retain these exponents when restricting to subtuples. Write $\Psi_{i,a}=\phi_{i,a^{p^{s_i}}}$, $\Psi_i=\Psi_{i,t}$, $\Psi_a=\operatorname{diag}(\Psi_{i,a})$. The following argument recovers this action from the geometric Galois representations alone. Its central step uses degree-zero products of Frobenius elements whose reduced norms, up to constants, are powers of two specified principal units at infinity.

For the restriction to $\mathbb F_p[t]$ use the notation of Section~\ref{sec:drjets} with index $i$, in particular
\[
     \Phi_i Z_i=Z_i\tau^{r_i},\qquad
     \rho_i(\sigma)=\sigma(Z_i)\tau^{\deg\sigma}Z_i^{-1}.
\]
On the geometric endomorphism ring $\mathcal O_i$ the linear coefficient is an injective ring map to $\overline K$. Indeed comparison of lowest powers in a nonzero endomorphism commuting with $\Phi_i$ forces lowest exponent zero. Extend this map by fractions to embed $E_i$ in $\overline K$. View $E_{i,\infty}$ also in its series realization, which sends $t$ to $\Phi_i$. Put
\[
     B_i=\operatorname{Cent}_{\overline K((\tau^{-1}))}(E_{i,\infty}),
       \qquad n_i=r_i/[E_i:\mathbb F_p(t)] .
\]
These are central division algebras over $E_{i,\infty}$ of degrees $n_i$ by \cite[\S6]{Z}. We use $K$ finitely generated over $\mathbb F_p$, enlarged finitely to define all endomorphisms.

\begin{lemma}[Intertwiners of geometric actions]\label{lem:mixcenter}\label{lem:mixedinfty}
Let $k'$ be any algebraically closed extension of $\overline K$. Suppose $0\ne R\in k'((\tau^{-1}))$ satisfies
\[
                   R\rho_i(\sigma)=\rho_j(\sigma)R
\]
for all geometric automorphisms over a fixed finite extension of $K$. Then $r_i/r_j\in p^{\mathbb Z}$ and $R\Psi_i=\Psi_j R$.
\end{lemma}
\begin{proof}
Throughout we may replace $K$ by any further finite extension. The Weil image lies in $B_i^\times$ by \cite[Lemma 2.2(vi)]{Z}. By \cite[Theorem 1.2 and Lemma 2.2(iii)--(iv)]{Z} its geometric subgroup contains a neighborhood of $1$, since the $\tau$-degree is the Weil degree. The geometric image generates $B_i$ as a division ring. Indeed for every $b\in B_i$ it contains $1+\Phi_i^{-m}b$ and $1+\Phi_i^{-m}$ for sufficiently large $m$. Subtracting $1$ and dividing on the left recovers $b$. Since $R$ conjugates one geometric image onto the other, it identifies $B_i$ with $B_j$. It identifies their centers by an isomorphism $\theta$, and $n_i=n_j$. Reduced norms correspond under $\theta$, as follows by passing to splitting fields.

\smallskip\noindent\textit{Passing to the maximal order.}
We give the isogeny argument explicitly to track the structure embeddings. Let $A_i'$ be the integral closure of $\mathbb F_p[t]$ in $E_i$. There is a unique place of $E_i$ over infinity because $E_{i,\infty}$ is a field. Thus $A_i'$ is the ring regular away from that place. Work in the skew polynomial ring $\mathcal R=\overline K[\tau]$, viewing $A_i'$ in the series field. The left ideal
\[
       \mathfrak a=\{v\in\mathcal R:v A_i'\subseteq\mathcal R\}
\]
contains $b(\Phi_i)$ for some nonzero $b\in\mathbb F_p[t]$. Indeed $A_i'$ is finite over $\mathbb F_p[t]$, so a common denominator puts its generators in $\mathcal O_i$. By division with the divisor on the right, $\mathfrak a=\mathcal R f$ for a nonzero $f$ of minimal degree. The additive polynomial $f$ is separable because it is a right factor of $b(\Phi_i)$, whose linear coefficient is $b(t)\ne0$. For $\alpha\in A_i'$ we have $f\alpha\in\mathfrak a$, so
\[
                 \psi_\alpha=f\alpha f^{-1}\in\mathcal R .
\]
Comparing linear coefficients in $f\alpha=\psi_\alpha f$ for $\alpha\in\mathcal O_i$ and then extending by fractions shows that $\psi$ uses exactly the prescribed embedding of $A_i'$.

Let $\mathbb F_q$, $q=p^c$, be the full constant field of $E_i$. Its nonzero elements act by scalars, since they have finite multiplicative order. Thus the operators of $\psi$ use $T=\tau^c$. The negative of the series degree on $E_i^\times$ is a multiple of the valuation at the unique infinite place, since it restricts to $r_i\operatorname{ord}_\infty$ on $\mathbb F_p(t)$. Hence nonconstant elements of $A_i'$ act with positive degree. This gives a Drinfeld module of rank $n_i$, as seen at $t$ from $\deg_T\psi_t=r_i/c$ and $\dim_{\mathbb F_q} A_i'/(t)=[E_i:\mathbb F_p(t)]/c$.

Conjugation by $f$ identifies $B_i$ with the centralizer of $\psi(A_i')$ in $\overline K((T^{-1}))$. Indeed commuting with the constants forces the exponents of $\tau$ to be divisible by $c$, and commuting with the order suffices by passage to fractions and completion. Over a finite extension defining $f$ and $\psi$, let $u$ conjugate $\psi$ into constant series, as in \cite[Lemma~2.2]{Z}. Then $f^{-1}u$ does so for the original action. Lemma~2.2(i) of \cite{Z} gives separability of the coefficients of this conjugating series, and part~(iii) gives independence from the initial choice of conjugating series. Substitution in the definition of the representation gives
\[
       \rho_i(\sigma)=\sigma(f^{-1}u)\tau^{\deg\sigma}(f^{-1}u)^{-1}
                     =f^{-1}\rho_\psi(\sigma)f .
\]
Here $\deg\sigma$ is measured over $\mathbb F_p$, so $\tau^{\deg\sigma}=T^{\deg\sigma/c}$. Thus the reduced characteristic polynomials agree under the indicated identification of centers.

\smallskip\noindent\textit{Norm at a closed point.}
Choose one finite extension for both indices and replace $K$ by that field. Shrink a common normal model of $K$ to a nonempty open with good reduction for all these modules and with the two maximal orders mapping to regular functions. All residue degrees refer to this model. For each closed point $x$ there write $F_x$ for an arithmetic Frobenius lift of degree $[\kappa(x):\mathbb F_p]$ and $\mathfrak p_{i,x}$ for the prime induced by $x$ on $E_i$. We claim
\begin{equation}\label{eq:mixnorm}
 \begin{aligned}
     d_{i,x}&=\operatorname{Nrd}_{B_i/E_{i,\infty}}\big(\rho_i(F_x)\big)\in E_i^\times,\\
     \operatorname{div}_{\rm fin}(d_{i,x})
        &=[\kappa(x):\kappa(\mathfrak p_{i,x})]\,\mathfrak p_{i,x} .
 \end{aligned}
\end{equation}
The finite divisor omits the unique place over infinity.

Write $k=\kappa(x)$ and $h=[k:\mathbb F_q]$. Let $f_x$ be the minimal polynomial over $E_i$ of the Frobenius endomorphism $T^h$ of the reduction of $\psi$, in its endomorphism algebra after tensoring with $E_i$. The Frobenius polynomial is $f_x^{n_i/\deg f_x}$. By \cite[Lemma 2.3 and Example 2.4]{Z} it equals the reduced characteristic polynomial of $\rho_i(F_x)$. In particular its constant term is $(-1)^{n_i}d_{i,x}$ and belongs to $E_i$.

For the finite divisor, let $k[T]$ denote the skew polynomial ring, as a right $A_i'$-module by composition with the reduced action. It is torsion free of rank $hn_i$. Indeed, for nonconstant $b\in A_i'$, the reduced operator of $b$ has $T$-degree $n_i\dim_{\mathbb F_q} A_i'/(b)$. Over $\mathbb F_q[b]$ a basis consists of smaller powers of $T$ times an $\mathbb F_q$-basis of $k$ on the left, by leading-term division. Divide the resulting rank by $[E_i:\mathbb F_q(b)]=\dim_{\mathbb F_q} A_i'/(b)$. Left multiplication by $T^h$ on this module has, over $E_i$, characteristic polynomial the $h$th power of the preceding Frobenius polynomial. Indeed $T^h$ is central in $k[T]$, so its left action equals its right action. After tensoring with $E_i$, this makes the module a vector space over the field $E_i[X]/(f_x)$. The characteristic polynomial is therefore $f_x^{hn_i/\deg f_x}$, even for inseparable $f_x$, and the determinant is $d_{i,x}^h$. At each finite prime its valuation is the local length of $k[T]/T^h k[T]$, by elementary divisors. Filtering by powers of $T$ gives $h$ copies of $k$ with action by the reduced linear coefficient followed by a power of Frobenius. Each therefore has length $[k:\kappa(\mathfrak p_{i,x})]$ at $\mathfrak p_{i,x}$ and zero elsewhere. This proves \eqref{eq:mixnorm}. Use the same formula for $j$.

\smallskip\noindent\textit{A simultaneous principal divisor.}
Let $M=E_i E_j\subseteq K$ by the linear-coefficient embeddings. Set $m_l=[M:E_l]$ for $l=i,j$. Our common good model maps dominantly to the smooth projective curve of $M$ after shrinking the model, and its image contains a nonempty open. Choose $s\in\mathbb F_p(t)^\times$ with a zero of order at least two at infinity and zeros at all finite primes below the omitted places. For example take a product of the prescribed monic irreducibles divided by a sufficiently high power of a different monic irreducible. Use successively $a=1+s$ and $a=1+ts$. They have trivial valuation at infinity and at all omitted places.

For each place $v$ in the support of either divisor on $M$ select a closed point $x_v$ over $v$ in the good model. Choose a common multiple $N$ of the degrees $e_v=[\kappa(x_v):\kappa(v)]$. For either $a$ form the ordered product
\[
                   \gamma_a=\prod_v F_{x_v}^{(N/e_v)\operatorname{ord}_v(a)} .
\]
Its degree is $N\sum_v [\kappa(v):\mathbb F_p]\operatorname{ord}_v(a)=0$. Thus it is geometric. For $l=i,j$, equation~\eqref{eq:mixnorm} and pushforward of divisors give
\[
   \operatorname{div}_{\rm fin}
          \operatorname{Nrd}_{B_l/E_{l,\infty}}(\rho_l(\gamma_a))
        =N m_l\operatorname{div}_{\rm fin}(a)\quad\text{on }E_l.
\]
Indeed the coefficient at a prime $w$ is $N\sum_{v\mid w}[\kappa(v):\kappa(w)]\operatorname{ord}_v(a)$. This equals $Nm_l\operatorname{ord}_w(a)$ even if $M/E_l$ is inseparable. In fact
\[
                 \sum_{v\mid w} e(v/w)[\kappa(v):\kappa(w)]=m_l
\]
by computing the length modulo a uniformizer in the integral closure of the local ring at $w$, a free module of rank $m_l$ over that ring. Since $E_l$ has just one infinite place, the quotient of the norm by $a^{Nm_l}$ has trivial divisor and is a finite-field constant.

Only now do we use the intertwining relation, on $\gamma_a$ itself. The two norms correspond under $\theta$. In writing the next identity, $a$ on the left is evaluated at $\Phi_i$ and on the right at $\Phi_j$. Conjugation preserves series degree and therefore sends principal units to principal units. The quotient of the two principal units below has finite order by the preceding divisor calculation. It is $1$, since principal units in a local field of characteristic $p$ have no nontrivial torsion. Thus
\begin{equation}\label{eq:mixunit}
                  \theta(a)^{Nm_i}=a^{Nm_j}.
\end{equation}

\smallskip\noindent\textit{Recovering the parameter.}
Write $Nm_l=p^{b_l}u_l$ with $p\nmid u_l$. For $a=1+s$ compare the degrees after subtracting $1$ in \eqref{eq:mixunit}. The first nonzero binomial term has exponent $p^{b_l}$. Since the degree of $s(\Phi_l)$ is $-r_l\operatorname{ord}_\infty(s)$, with the order taken on $\mathbb F_p(t)$, we obtain $r_i p^{b_i}=r_j p^{b_j}$. Also $n_i=n_j$ gives $r_i m_i=r_j m_j$. Hence $u_i=u_j$. A power prime to $p$ is injective on principal units, so \eqref{eq:mixunit} for the two choices of $a$ gives
\[
       \theta(s^{p^{b_i}})=s^{p^{b_j}},\qquad
       \theta((ts)^{p^{b_i}})=(ts)^{p^{b_j}}.
\]
Division recovers $\theta(t^{p^{b_i}})=t^{p^{b_j}}$. The exponents $b_i,b_j$ differ from $s_i,s_j$ by a common integer. Raising both sides to a common power or using injectivity of Frobenius in the commutative center gives $\theta(t^{p^{s_i}})=t^{p^{s_j}}$. This is the required intertwining.
\end{proof}
\section{The height argument for mixed products}\label{sec:mixheight}

Use the rank classes and the action $\Psi_a$ of Section~\ref{sec:mixedinfty}, retaining the same exponents $s_i$ on subtuples. Thus $r_i p^{s_i}=r_jp^{s_j}$ whenever $r_i/r_j\in p^{\mathbb Z}$.

\begin{primary}[Mixed finitely generated modules]\label{thm:mixfg}
Let $\Gamma$ be finitely generated for either the original coordinatewise action or the action $\Psi$. For any closed $X\subseteq\mathbb G_a^g$ the intersection $X\cap\Gamma$ is a finite union of
\[
                    \gamma+(H\cap\Gamma)
\]
where $\gamma\in\Gamma$, $\gamma+H\subseteq X$, and $H$ is a connected reduced additive subgroup stable under every $\Psi_a$. For the original action the intersections $H\cap\Gamma$ are asserted to be additive subgroups.
\end{primary}

On geometric points make the coordinate change $x_i\mapsto x_i^{p^{-s_i}}$. Its inverse is an additive finite universal homeomorphism, so irreducibility, dimension, Zariski density and closed additive subgroups on geometric points are preserved in both directions. The new action is
\[
          \Theta_{i,a}=\tau^{-s_i}\phi_{i,a^{p^{s_i}}}\tau^{s_i},
                    \qquad \Theta_i=\Theta_{i,t}.
\]
These are Drinfeld modules with common structure embedding, since the linear coefficient is $a$. The new degrees $\deg_\tau\Theta_i=r_i p^{s_i}$ are equal whenever their ratio is a power of $p$. Every transformed coordinate belongs to a finitely generated module for $\Theta_{i,a}$. Indeed in the original-action case use that $A$ is finite over $A^{p^{s_i}}$, as follows by taking monomials of exponents below $p^{s_i}$ in finite algebra generators. In the $\Psi$ case the assertion is immediate. We can thus work with a product of finitely generated coordinate modules and restrict the answer to the given additive group. A nonempty intersection of this group with an affine coset is translated from its intersection with the subgroup.

\subsection{Invariant rows at a fixed height scale}

Take the same scales, fields and completed space as in Section~\ref{sec:global}, with $K$ containing the normalized data. Write $\rho_i(\sigma)=\sigma(Z_i)Z_i^{-1}$ for the geometric representation at infinity for $\Theta_i$. Here $\Theta_i Z_i=Z_i\tau^{\deg_\tau\Theta_i}$, and $\sigma$ fixes the algebraic constants. Set
\[
             D_\sigma=\operatorname{diag}(\rho_i(\sigma)),\qquad
             T=\operatorname{diag}(\Theta_i).
\]

\begin{lemma}\label{lem:mixrow}
For each $i$ let $\Lambda_i\subseteq K$ be a fixed finitely generated $\mathbb F_p[\Theta_i]$-module and take $x_i\in\Lambda_i^*$ with $H(x_i)<\infty$. If the tuple $x$ is algebraically dependent over $K^*\cap\mathbf F_0$, there exist an index $h$ and additive polynomials $P_j\in\overline K[\tau]$, $P_h\ne0$, such that
\[
         P_j\Theta_{j,a}=\Theta_{h,a}P_j\quad(a\in A),\qquad
                     H\left(\sum_j P_j(x_j)\right)=0.
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:drtail} separately in every coordinate, using one sufficiently slow division sequence for the finitely many modules. Use one separating basis of $K$ and one field $L=K^{\rm sep}C_*$ for all the coordinates. For fixed $N$ the combined list of coefficients of the $Z_i$ through order $-N$ has length at most $g(N+1)$. Its products of length at most $d$ thus give the same $O((N+1)^d)$ bound in Lemma~\ref{lem:drsmallmatrix}. The union of the pole supports required by Lemma~\ref{lem:drtail} is still finite, so the height estimate also holds for the combined tuple. The translation proof of Lemma~\ref{lem:drstabilizer} then gives a nonzero row $Q\in\mathbf F_0[\tau]^g$ satisfying
\[
                          Q(D_\sigma-1)[x]=0
\]
for all geometric automorphisms over a fixed finite extension. Indeed one uses the same partial stabilizer of the space of equations in $(x,a)$, where here $a$ denotes the tuple of coefficients of a polynomial relation. The least-degree argument in the proof of Proposition~\ref{prop:drglobal} gives an additive equation for this proper stabilizer. The extension need only fix the finitely many diagonal coefficients of the original basis after clearing denominators. The common constant field $C_*$ is fixed by the action on $L$.

Use reduced row echelon bases over the division ring $\mathbf L$, so each pivot column is a unit vector. Let $U$ be the left $\mathbf L$-span of the rows $Q(D_\sigma-1)$. It is stable under right multiplication by every $D_\eta$, since \cite[Lemma~2.2(v)]{Z} gives
\[
           Q(D_\sigma-1)D_\eta=Q(D_{\sigma\eta}-1)-Q(D_\eta-1).
\]
 Moreover $Q\in U$. To see this, reduce $Q$ against echelon rows of $U$, leaving a row $b$ supported in the nonpivot columns. Then $b(D_\sigma-1)$ lies in $U$ and is supported in those same columns, hence is zero. Each individual geometric representation is nontrivial on this group by the open image theorem applied over the finite extension, so $b=0$.

For an echelon row $R$ with pivot $i$, comparing pivot entries gives
\[
                   R D_\sigma=\rho_i(\sigma)R.
\]
Consequently every nonzero entry $R_j$ intertwines the $j$th and $i$th geometric actions. Apply Lemma~\ref{lem:mixedinfty} with $k'=\mathbf F_0$ and the normalized modules. Their degrees coincide within each class, so the required twists may all be taken zero. It yields $R_j\Theta_j=\Theta_i R_j$. Thus $U$ is also stable under right multiplication by $T$. Since $U$ annihilates $[x]$, we have
\[
                            QT^m[x]=0\qquad(m\ge0).
\]

Apply Lemma~\ref{lem:polyrow} with $w=[x]$. This gives a nonzero row $P$ over $\overline K[\tau]$ with $P_h=b(\Theta_h)$, $P[x]=0$ and $P_j\Theta_j=\Theta_h P_j$. For $a\in A$ the difference $P_j\Theta_{j,a}-\Theta_{h,a}P_j$ still intertwines $\Theta_j$ and $\Theta_h$ and has zero linear coefficient. A nonzero such difference with least exponent $v>0$ would force $t^{p^v}=t$. Hence it vanishes. The equality $P[x]=0$ is the claimed height assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mixfg}]
In normalized coordinates suppose $Y$ is irreducible with dense intersection with the product module. We argue by induction on dimension. For positive dimension choose a generic sequence and set $M_n=\max_i h(x_{i,n})$ as in Theorem~\ref{thm:drglobal}. Starting with the whole tuple, apply Lemma~\ref{lem:mixrow} whenever the remaining coordinates are algebraically dependent over $K^*\cap\mathbf F_0$. Replace coordinate $h$ by $\sum_j P_j(x_j)$ and set it aside. This additive morphism commutes with the normalized action. Once the other coordinates are fixed, the old $h$th coordinate satisfies a polynomial equation of positive degree with constant nonzero leading coefficient in terms of the new coordinates. Thus the morphism is finite and surjective. Enlarge $K$ finitely to include its coefficients and proceed on the remaining coordinates. Heights are unchanged on passing to the normalized model of a finite extension with the pulled-back polarization and the same absolute normalization. Each image coordinate belongs to a finitely generated module, since it is a sum of images under the intertwiners $P_j$. We keep the original scales throughout and test dependence afresh over the current field at each step.

After at most $g$ steps the transformed tuple consists of entries $s$ with $H=0$ and a tuple $y$ algebraically independent over the current $K^*\cap\mathbf F_0$. At least one coordinate remains in $y$. Otherwise each original coordinate would have $H=0$ by reversing the replacements and using $h(P_h(u))=\deg(P_h)h(u)+O(1)$, where $\deg$ denotes ordinary degree. This contradicts the choice of scale.

In the final field $K$, the entries of $s$ lie in $K^*\cap\mathbf F_0$. Thus $y$ is algebraically independent over $\overline K(s)$, an algebraic extension of a subfield of $K^*\cap\mathbf F_0$. The transformed tuple is generic on the image of $Y$ over $\overline K$. Every polynomial over $\overline K$ vanishing there has all its coefficients in the $y$ variables vanishing at $s$. As in Theorem~\ref{thm:drglobal}, the image is therefore a cylinder over the closure of its projection on the $s$ coordinates. The base has smaller dimension and dense intersection with a product of finitely generated coordinate modules. Induction makes the base a translate of a connected normalized submodule. The original $Y$ is an irreducible component of its cylinder's inverse image under the finite composite, hence is also a translate of a connected normalized submodule. Returning by the coordinate Frobenius powers and intersecting with the given group proves the assertion.
\end{proof}
\section{Mixed torsion by two reductions}\label{sec:higherdim}

Scanlon uses Frobenius at two primes of good reduction for powers of one module \cite[proof of Theorem~1]{S}. His Remark~19 discusses extensions to products. The obstruction of \cite[Proposition~2.12]{De} applies to torsion as well. In Example~\ref{ex:twists} the points $(z,z^p)$ with $z$ a torsion point of $U$ are dense on the graph, yet every subgroup in the graph stable under the ordinary action is finite.

We deduce the mixed torsion statement from Theorem~\ref{thm:mixfg}, including its application over algebraic closures of function fields. At the first prime we construct a polynomial recurrence for torsion points of bounded local degree. The second prime will bound that degree on a dense open set. Keep the same exponents $s_i$ on subtuples and repeated blocks. Write $\mathcal T$ for the product of the coordinate torsion groups. Torsion may be tested over $A_0=\mathbb F_p[t]$, since each nonzero ideal of $A$ meets $A_0$ nontrivially. It is unchanged by the twists, since $a^{p^{s_i}}$ is a multiple of $a$ and the tuple is finite.

For powers of one module, the argument below uses Theorem~\ref{thm:drglobal} in place of Theorem~\ref{thm:mixfg} over the same algebraically closed function field. This gives a second route to the torsion input in Section~\ref{sec:fullrank}, independent of the comparison in Section~\ref{sec:mixedinfty}.

\begin{primary}\label{thm:mixedtor}
For any closed variety $X$ the closure of $X\cap\mathcal T$ is a finite union of translates by torsion points of connected reduced additive subgroups stable under all $\Psi_a$. Conversely each such translate has dense torsion.
\end{primary}

\tagline{Descent of directions}
A connected reduced $\Psi$-stable subgroup $H$ has dense torsion. Choose $\dim H$ independent coordinate functions. Their projection gives a surjective homomorphism with finite kernel by closedness of the image and equality of dimensions. A lift of a torsion tuple is torsion, since an element of $A\setminus\{0\}$ under the twisted action takes it into the finite stable kernel and another kills its image. Each coordinate has infinitely many torsion points. The closure of the lifts has dimension at least $\dim H$, since its projection is dense. As $H$ is irreducible, the lifts are dense in $H$. This proves the converse and also shows that every such $H$ over any algebraically closed extension descends to $\overline K$ if the modules are defined over $K$. Indeed every torsion point is already algebraic over $K$. For any set of $\overline K$-points its closure commutes with extension of algebraically closed fields. Indeed, in any equation vanishing on the set, expand the finite list of coefficients in a basis of their $\overline K$-span to obtain equations over $\overline K$ separately.

\label{sec:tortwist}
\subsection{A monic recurrence at a good reduction}

Choose a finitely generated field $K$ defining the tuple and containing $A$. When we require equations of a particular variety to be defined over $K$, adjoin their finitely many coefficients before making the local choices. We reuse $E$ for a union of fraction fields of completed rings. Take a smooth closed point of a finite-type integral model of $K$ over $\mathbb F_p$ where all coefficients of the $\Phi_i$ are regular and the leading ones are units. Its residue field is $\kappa=\mathbb F_q$ with $q=p^e$. The completed local ring is $R=\kappa[[z_1,\ldots,z_m]]$ by smoothness. Write $\pi\in\mathbb F_p[t]$ for the monic irreducible polynomial of the residue of $t$. We can arrange two such points with distinct $\pi$. Indeed the map to the $t$-line is dominant, so the image of the open locus in question contains a nonempty open set.

For one coordinate, put $\overline\Phi$ for the reduction and $r=\deg_\tau\overline\Phi$. Make $\kappa[\tau]$ a right $\mathbb F_p[t]$-module by right multiplication by $\overline\Phi$ for $t$. It is free on $\alpha \tau^j$, with $\alpha$ running over an $\mathbb F_p$-basis of $\kappa$ and $0\le j<r$. In fact for each $j$ and $k\ge0$ the leading coefficients of $\alpha\tau^j\overline\Phi^k$ form a basis in degree $j+rk$, giving both spanning and independence. Left multiplication by $\tau^e$ is a linear operator on this module. Let
\[
                    h(Z)=\sum_{i=0}^D a_i Z^i\in\mathbb F_p[t][Z]
\]
be its monic characteristic polynomial. Applying Cayley--Hamilton to $1$ gives
\begin{equation}\label{eq:torred}
                    \sum_i \overline\phi_{a_i}\tau^{ei}=0
\end{equation}
since $\tau^e$ is central over $\kappa$.

We only need monicity and the identity \eqref{eq:torred}. In particular the recurrence can be chosen for each coordinate independently of the others.

\subsection{Frobenius on the completed base}

Let $E$ be the union of the fraction fields of $\kappa'[[z_1,\ldots,z_m]]$ over finite extensions $\kappa'/\kappa$. Work in an algebraic closure of $E$ with an embedding of $\overline K$ over $K$. The coefficientwise $q$-power map fixing the parameters $z_j$ extends to a field automorphism $\sigma$ of this closure fixing $K$. For the polynomial just constructed write
\[
                  \mathcal H(Z)=\sum_i \phi_{a_i} Z^i\in K[\tau][Z],
\]
with $Z$ central. Its action at $Z=\sigma$ uses the indicated field automorphism and commutes with $\phi_a$ for $a\in\mathbb F_p[t]$.

All torsion of order prime to $\pi$ lies in $E$. For $b\in A_0$ prime to $\pi$, the polynomial $\phi_b$ has unit leading coefficient by good reduction of $\Phi$ and unit derivative $b$. Its reduction has the same degree and distinct roots. After splitting the reduction over a finite extension $\kappa'/\kappa$, Hensel's lemma in $\kappa'[[z_1,\ldots,z_m]]$ lifts all the roots.

The least total degree $\nu$ of a nonzero power series extends by subtraction to a valuation on $E$, with $\nu(0)=+\infty$. Indeed the lowest homogeneous parts multiply in a polynomial ring over a field. Its value group is $\Z$. Coefficient Frobenius preserves $\nu$ and fixes $K\subseteq\operatorname{Frac}(R)$.

Write $h_i,\mathcal H_i$ for the resulting polynomials on the separate coordinates and $\mathcal T_i$ for their torsion groups.
\begin{lemma}\label{lem:torlocal}
The lift $\sigma$ may be chosen so that on torsion of any fixed bounded degree over $E$ the images under $\mathcal H_i(\sigma)$ form a finite set. For any fixed $N\ge1$ there are only finitely many such torsion points fixed by $\sigma^N$.
\end{lemma}
\begin{proof}
Extend the coefficient Frobenius first to the completion of $E$ for $\nu$ and then to an algebraic closure of that completion. Uniqueness of the extended valuation over a complete discretely valued field makes the resulting automorphism an isometry. Restrict it to the elements algebraic over $E$ to obtain the required lift $\sigma$. This restriction preserves $\overline K$ as well. Every torsion point is integral for $\nu$ by its division equation with unit leading coefficient. Although the residue field can have positive transcendence degree, the reduction of that equation has coefficients in $\kappa$, so the residue of a torsion point belongs to $\overline\kappa$. On these constants $\sigma$ acts by $q$-power Frobenius, because $E$ contains all finite constant extensions.

Fix a coordinate $i$ and a positive integer $M$. We first prove that there are only finitely many torsion points $u$ with $\nu(u)>0$ and $[E(u):E]\le M$. If $u\ne0$, put $v=\nu(u)$. Then $v\ge1/M$. Indeed, elements with values in distinct cosets modulo $\Z$ are linearly independent over $E$, by the unique term of least valuation in any putative relation. Thus the index of the value groups is at most $M$. For $b\in A_0$ prime to $\pi$, the linear term of $\phi_{i,b}(u)$ has valuation $v$ and all other terms have strictly greater valuation. Consequently $u$ is killed by a power of $\pi$, by factoring an annihilator into its $\pi$-part and its coprime part. Write $c=\nu(\pi)>0$. We have
\[
 \nu(\phi_{i,\pi}(u))\ge\min(v+c,pv).
\]
While $0<v\le c/(p-1)$ a nonzero iterate therefore has value at least $pv$. Once $v>c/(p-1)$ the linear term strictly dominates and no subsequent iterate can be zero. If $p^j/M>c/(p-1)$, all the points under consideration must thus be killed by $\phi_{i,\pi^j}$. This proves finiteness.

Now let $[E(u):E]\le D'$ for a torsion point $u$. The element $\mathcal H_i(\sigma)u$ is torsion, and its reduction is zero by \eqref{eq:torred}. Writing $d_i=\deg h_i$, we have
\[
 [E(u,\sigma u,\ldots,\sigma^{d_i}u):E]\le (D')^{1+d_i},
\]
since $\sigma$ preserves $E$ setwise. Apply the preceding argument with this larger bound to obtain the first assertion.

Finally, if $\sigma^N u=u$, the residue lies in $\mathbb F_{q^N}$. Two such points in the same residue class have torsion difference of positive valuation and degree at most $(D')^2$ over $E$. The preceding finiteness argument bounds each fiber, and there are only finitely many residues.
\end{proof}

\subsection{Torsion of bounded local degree}

Fix a finitely generated $K$ defining the modules. Use one of the good smooth closed points from the preceding construction and its associated $E$ with coefficient Frobenius lift $\sigma$ preserving the valuation as in Lemma~\ref{lem:torlocal}. For an integer $B\ge1$ put
\[
                 T_B=\{x\in\mathcal T:[E(x):E]\le B\}.
\]
This need not be a group. By Lemma~\ref{lem:torlocal}, the values $\mathcal H_i(\sigma)u$ range over a finite set for bounded-local-degree torsion. In addition,

\begin{equation}\label{eq:boundedperiod}
                  |\{x\in T_B:\sigma^l x=x\}|<\infty
                           \quad (l\ge1).
\end{equation}

\begin{lemma}\label{lem:localcoset}
If $X$ is irreducible and $X\cap T_B$ is dense, then $X$ is a torsion translate of a connected $\Psi$-stable subgroup.
\end{lemma}
\begin{proof}
It suffices to work over $\overline K$ by density. Induct on $\dim X$, simultaneously for all bounds $B$. Assume positive dimension and choose $m\ge1$ such that $\sigma^m$ fixes the coefficients defining $X$. By the finiteness just recalled, some dense subset $D$ of $X\cap T_B$ has common right sides in
\[
                         \mathcal H_i(\sigma)x_i=b_i .
\]
Each $b_i$ is algebraic over $K$. Put $d_i=\deg h_i$ and form the initial tuples $(\sigma^j x_i)_{i,0\le j<d_i}$ for $x\in D$. Choose an irreducible component $W$ of their closure projecting dominantly onto $X$ in the initial coordinates. Such a component exists by irreducibility and density. Actual initial tuples are dense in $W$, as is seen by removing the other components.

For coordinate $i$ write $h_i(Z)=Z^{d_i}+\sum_{j<d_i}a_{ij}Z^j$. Denote the initial coordinate functions on $W$ by $F_{i,j}$ for $0\le j<d_i$. Define polynomial functions recursively for $n\ge0$ by
\[
 F_{i,n+d_i}=\sigma^n b_i-
         \sum_{j<d_i}\phi_{i,a_{ij}}(F_{i,n+j}),\qquad
 F_n=(F_{i,n})_{1\le i\le g}.
\]
At the initial tuple of $x\in D$ these give $\sigma^n x$, since $\sigma$ fixes the module coefficients. Here $\sigma$ acts only on constants in the recursion. No extension of $\sigma$ to the generic point is required.

Take the generic point $\eta$ of $W$ over $\overline K$. The $F_{mn}(\eta)$ lie in $X$ by density of the actual initial tuples in $W$ and $\sigma^m X=X$. They lie in the product of the coordinate modules generated by the initial functions at $\eta$ and the finite $\sigma$-orbits of the $b_i$. This product is finitely generated for the original action, using generators supported on individual coordinates. If two such points with indices $n<n'$ agreed, the polynomial maps would agree on all of $W$. All actual tuples there would project to points of period dividing $m(n'-n)$, a finite set by \eqref{eq:boundedperiod}. This contradicts dominance onto the positive-dimensional $X$.

Apply Theorem~\ref{thm:mixfg} over an algebraic closure of this function field. The infinitely many distinct points cannot be covered by finitely many singletons. Thus for one fixed $n$ and one positive-dimensional connected $\Psi$-stable subgroup $H$ we have $F_{mn}(\eta)+H\subseteq X$. By descent of directions, $H$ is defined over $\overline K$. The condition $y+H\subseteq X$ is closed over $\overline K$, by intersection of the translates $X-h$ for $h\in H(\overline K)$. Its pullback by this single $F_{mn}$ contains the generic point, hence all of $W$. On the dense actual tuples this gives $\sigma^{mn}x+H\subseteq X$. Applying $\sigma^{-mn}$ shows that $X$ is stabilized by the fixed positive-dimensional subgroup $H'=\sigma^{-mn}H$, since these $x$ are dense in $X$ and $\sigma$ fixes the actions.

Take a coordinate projection $\pi$ finite and surjective on $H'$ as in the descent argument. For each $x\in X\cap T_B$ choose a lift $h\in H'$ of $\pi(x)$. Each lift is torsion because some twisted multiple lies in the finite stable kernel and a further nonzero multiple kills that kernel. Choose a finite extension $E'/E$ defining $H'$, and let $c$ be the cardinality of the geometric kernel of $\pi|_{H'}$. Every conjugate of $h$ over $E'(x)$ lies in the same fiber of cardinality $c$. Since each coordinate of $h$ is killed by a division polynomial with nonzero constant derivative, $h$ is separable over $E'(x)$. Hence
\[
 [E(x-h):E]\le [E'(x,h):E]\le c B[E':E].
\]
Thus $x-h$ belongs to $X\cap\ker\pi$ and to $T_{c B[E':E]}$. This intersection of varieties has smaller dimension since $\pi(X)$ is the entire target. Apply induction to the components of the closure of these differences. Adding back $H'$ gives finitely many closed torsion cosets in $X$ covering a dense subset. Irreducibility finishes the induction.
\end{proof}

\tagline{Uniform local covers}
If $X$ is cut out in degrees at most $d$, then $X\cap T_B$ is covered by a bounded number of translates in $X$ of groups from a fixed finite list of connected $\Psi$-stable directions. To prove this, take the monomial vector $v_d$ through degree $d$ and a basis $v_d(w_1),\ldots,v_d(w_l)$ of the span on the trace, with $w_i\in X\cap T_B$. The empty case is immediate. For every other trace point $w$ the tuple $(w_1,\ldots,w_l,w)$ satisfies the fixed incidence condition
\[
              \operatorname{rank}(v_d(w_1),\ldots,v_d(w_l),v_d(w))\le l
\]
and has local degree at most $B^{l+1}$. For each $l$ take the closure of \emph{all} torsion tuples on this rank locus of local degree at most $B^{l+1}$ in the repeated product. This closed set is independent of $X$. By Lemma~\ref{lem:localcoset} each component is a torsion coset. Fibers over the basis tuples lie in $X$, by linearity on monomial vectors. Each nonempty fiber of a fixed coset is a translate of the kernel of projection on its direction. The reduced identity component of this kernel is $\Psi$-stable by connectedness and equivariance. Split the fiber into its finitely many components and retain those meeting the trace. The bound follows because $l$ is bounded. This reasoning allows arbitrary coefficients for $X$.

\subsection{From bounded local degree to unrestricted torsion}

\begin{proof}[Proof of Theorem~\ref{thm:mixedtor}]
It suffices to consider irreducible $X$ with dense torsion, so we may include its coefficients in $K$. Induct on dimension as above. A positive-dimensional $\Psi$-stable direction in the translation stabilizer gives the same induction by projection and lifting, now without degree bounds.

Otherwise choose two good points with different residual primes, and write $E_1,E_2$ for their fields. Use a separate embedding of the same $\overline K$ in each local algebraic closure. At the second point take the uniform local covers with $B=1$ for all $X-x$. For every positive-dimensional direction $H$ on this finite list delete the proper closed set $\{y:y+H\subseteq X\}$ from $X$. Delete also its finitely many conjugates over $K$ since the directions descend to $\overline K$. Denote the remaining dense open by $U$.

For $x\in U\cap\mathcal T$ and any conjugate $y$ of $x$ over $E_1$, one has $y\in U$ and $y-x$ is primary for the first residual prime. Indeed, decomposing a torsion point into that primary part and the part of relatively prime order, the latter part is already rational over $E_1$. The chosen copy of $\overline K$ in the first local algebraic closure consists precisely of its elements algebraic over $K$. Thus every $E_1$-automorphism restricts to a $K$-automorphism of this copy, and the deletion of all conjugates ensures membership in $U$. Transfer $x,y$ through the abstract $\overline K$ to the second embedding. Since the two residual primes are distinct, the difference $y-x$ has order prime to the second one. It follows by lifting that $y-x\in E_2^g$. As $y-x\in X-x$, it is covered by the second local cover. It can belong only to singleton members, since a positive-dimensional member would imply $y+H\subseteq X$. For fixed $x$ the differences $y-x$ are distinct as $y$ varies. Separability therefore bounds $[E_1(x):E_1]$ by the uniform number of members of the second cover. Lemma~\ref{lem:localcoset} at the first point now applies to the dense set $U\cap\mathcal T$, proving the assertion.
\end{proof}

\begin{corollary}\label{cor:mixedtoruniform}
For a fixed tuple and bound on defining degrees, the closure of $X\cap\mathcal T$ is covered by a bounded number of translates in $X$ of groups from a fixed finite list of connected $\Psi$-stable directions, independently of the field of definition of $X$.
\end{corollary}
\begin{proof}
Repeat the monomial-vector proof of uniform local covers with unrestricted torsion and Theorem~\ref{thm:mixedtor} on the incidence varieties. A finite union of the resulting closed cosets contains the closure of the trace.
\end{proof}

For a fixed finitely generated field $K$ defining the tuple, torsion of bounded degree over $K$ is finite by \cite[Fact 3.4]{G} applied to each module. This also follows from Lemma~\ref{lem:torlocal}. For a global degree bound $b$ the lift $\sigma$ permutes at most $b$ conjugates, so $\sigma^{b!}$ fixes each such point. Its degree over $E$ is at most $b$. The height descent in Section~\ref{sec:fullrank} applies to each rational coordinate inside a division hull.
\section{Finite rank and uniformity for mixed modules}\label{sec:mixrank}

Use the twists $\Psi_a$ of Section~\ref{sec:mixedinfty} on the original ambient space throughout. Let $\Gamma$ be an additive subgroup of $\Omega^g$ such that each coordinate projection lies in a finite-rank $\phi_i(A)$-module. This includes finite-rank modules for either $\boldsymbol\phi$ or $\Psi$. Indeed the division hull of a finitely generated module for either action lies in the product of the ordinary division hulls of its coordinate generators. The coordinatewise hypothesis does not require $\Psi$ to preserve $\Gamma$.

\begin{primary}[Uniform mixed finite-rank theorem]\label{thm:mixrank}
For any closed subvariety $X\subseteq\mathbb G_a^g$,
\[
             X\cap\Gamma=\bigcup_{j=1}^m
                    \big(\gamma_j+(H_j\cap\Gamma)\big),
            \qquad \gamma_j\in\Gamma,\quad \gamma_j+H_j\subseteq X,
\]
where the $H_j$ are connected reduced additive subgroups stable under every $\Psi_a$. For fixed $\Gamma$ and a bound $D$ on the degrees of defining equations, $m$ is bounded and the $H_j$ may be drawn from a fixed finite list, even for unrestricted coefficients of the equations.

The intersections $H_j\cap\Gamma$ are additive subgroups. They are $\Psi$-submodules when $\Gamma$ is stable under $\Psi$. In particular if the ranks are equal and $\Gamma$ is a finite-rank module for the original action, the conclusion uses ordinary submodules.
\end{primary}

For each $i$ fix a finitely generated $\phi_i(A)$-module $\Lambda_i$ whose division hull contains the $i$th projection of $\Gamma$. Write $\mathcal D_i=\Lambda_i^{\rm div}$ and $\mathcal D=\prod_i\mathcal D_i$. Fix a finitely generated field $K$ containing the defining data of the modules and the chosen generators. Division by $A$ here gives the same hull as division by $\mathbb F_p[t]$, since every nonzero ideal of $A$ contains a nonzero element of $\mathbb F_p[t]$. In particular $\mathcal D$ lies in $(K^{\rm sep})^g$.

\begin{proposition}[A bounded-degree refinement]\label{prop:mixcapture}
For fixed $D,b$ there is a single product $M=\prod_i M_i\subseteq\mathcal D$, with each $M_i$ finitely generated over $\phi_i(A)$, having the following property. Suppose $X$ is cut out by equations of degrees at most $D$ over an extension of $K$ of degree at most $b$. Every $x\in X\cap\mathcal D$ for which there is no positive-dimensional connected $\Psi$-stable subgroup $H$ with $x+H\subseteq X$ belongs to $M$. All these points have uniformly bounded degree over $K$.
\end{proposition}

\begin{proof}
Let $K'$ be the extension of definition. For any $K'$-conjugate $y$ of such an $x$, $y-x$ belongs to $(X-x)\cap\mathcal T$. By Corollary~\ref{cor:mixedtoruniform} this trace is covered by at most $B_D$ translates contained in $X-x$. A positive-dimensional member through $y-x$ would give $y+H\subseteq X$. Applying the inverse conjugation gives a forbidden direction through $x$, since the action is defined over $K$. Hence all the differences come from singleton members. By separability,
\[
                 [K(x):K]\le [K'(x):K]\le b B_D .
\]
For every $K$-conjugate $z$ of $x$, the difference $z-x$ is torsion of degree at most $(bB_D)^2$. There are only finitely many such torsion points, by the bounded-degree argument in Section~\ref{sec:higherdim}. Fix a nonzero $a\in\mathbb F_p[t]$ killing them all. Then $\phi_{i,a}(x_i)\in\mathcal D_i\cap K$. This latter module is finitely generated by the height descent in Section~\ref{sec:fullrank}. Its full preimage $M_i$ under $\phi_{i,a}$ lies in $\mathcal D_i$ and is finitely generated by lifting generators and adjoining the finite kernel.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mixrank}]
First prove the decomposition without uniformity. It suffices to consider an irreducible $X$ with $X\cap\Gamma$ dense, by taking components of the closure of the intersection. We induct on $\dim X$, keeping the ambient tuple and its twists unchanged. Dimension zero is immediate.

Suppose a positive-dimensional connected reduced $\Psi$-stable subgroup $H$ stabilizes $X$ by translations. Choose a projection $\pi$ onto $\dim H$ coordinates algebraically independent on $H$. Its restriction to $H$ is a surjective homomorphism with finite kernel. The preimage $N$ in $H$ of $\pi(\mathcal D)$ is a finite-rank $\Psi$-module. Indeed $\pi(\mathcal D)$ has finite rank for the restricted twisted action, since $A$ is finite over each $A^{p^{s_i}}$ and each coordinate division hull is unchanged on restricting the denominators to that subring. The kernel is finite and hence a torsion $A$-module, so $N$ has finite rank for $\Psi$ by exactness of localization. To check the coordinatewise hypothesis, take generators of the rational span of $N$ in $N$. For each $h\in N$ there is a nonzero $a\in A$ such that $\Psi_a h$ belongs to their $A$-span for the twisted action. Hence $\phi_{i,a^{p^{s_i}}}(h_i)$ lies in the ordinary $\phi_i(A)$-span of the projected generators. Each coordinate of $N$ lies in an ordinary division hull, and adjoining the generators of $\Lambda_i$ gives the same assertion for $\Gamma+N$.

Each $x\in X\cap\Gamma$ is $h+y$ with $h\in N$ and
\[
                   y\in(X\cap\ker\pi)\cap(\Gamma+N).
\]
The first intersection has smaller dimension since $X$ is irreducible and $\pi(X)$ is the whole target. Apply induction and add $H$ to each resulting translate. The sums are translates of connected $\Psi$-stable subgroups contained in $X$, since sums of algebraic subgroups are closed and $H$ stabilizes $X$. Density and irreducibility force $X$ itself to be one such translate.

Otherwise use the finite list of directions from Corollary~\ref{cor:mixedtoruniform} for the translates $X-x$. For every positive-dimensional $H$ on that list, the set $\{x:x+H\subseteq X\}$ is closed and proper in $X$. Delete all these sets to get a dense open $U$. In fact no point of $U$ lies on any positive-dimensional $\Psi$-stable coset inside $X$. Taking the identity component of the direction of such a coset through $x$ would put a positive-dimensional connected subgroup with dense torsion in $X-x$, by Theorem~\ref{thm:mixedtor}. By irreducibility this subgroup lies in one member of the finite cover of the torsion closure. That member contains zero, contrary to the deletion. Enlarge $K$ to include the defining data of $X$. Proposition~\ref{prop:mixcapture} puts $U\cap\Gamma$ in a single finitely generated module for $\boldsymbol\phi$. Theorem~\ref{thm:mixfg} now gives the desired description of $X$ by density. In either case take a point of $X\cap\Gamma$ for the translate.

For uniformity apply the decomposition to the fixed rank loci of Corollary~\ref{cor:mixedtoruniform} with $\Gamma^{k+1}$. This group satisfies the coordinatewise hypothesis. As in Corollary~\ref{cor:uniform}, take the fiber over $k$ points whose monomial vectors form a basis for the span on $X\cap\Gamma$. Its cosets lie in $X$. The vertical kernels are fixed and $\Psi$-stable because the twists agree on repeated copies. Split into connected components, choosing a point of $\Gamma$ in each occupied component. The bound follows from $k\le\binom{D+g}{g}$.
\end{proof}
\section{An exponential bound in the rank}\label{sec:rankuniform}

Fix the tuple over the finitely generated field $K$ and keep the exponents of Section~\ref{sec:mixedinfty} on all repeated blocks and subtuples. Write $[b]=\Psi_b$ for $b\in A_0=\mathbb F_p[t]$. For $w=(w_1,\ldots,w_R)$ in $(\Omega^g)^R$ set
\[
  \mathcal D(w)=\{x\in\Omega^g:[b]x\in\textstyle\sum_{\nu=1}^R[A_0]w_\nu
                         \text{ for some }0\ne b\in A_0\}.
\]
This division hull contains all torsion, and equals the torsion group when $R=0$. We allow $R$ and the points to vary, with a bound on the degree of a common field of definition. For the exponential dependence on rank in the characteristic-zero setting of polarized abelian varieties see Gao, Ge and K\"uhne \cite[Theorem~1.1]{GGK}.

\begin{primary}\label{thm:rankuniform}
For $d,B\ge1$ there are $C\ge 1$ and a finite list of connected reduced $\Psi$-stable subgroups depending only on $K$, the tuple, $d$ and $B$, with the following property. Take any extension $F/K$ of degree at most $B$, any $R$ points $w_\nu\in F^g$, and any additive subgroup $\Gamma\subseteq \mathcal D(w)$. For every $X$ defined by equations of degree at most $d$ with arbitrary coefficients, the intersection $X\cap\Gamma$ is covered by at most
\[
                             C^{1+R}
\]
sets $\gamma+(H\cap\Gamma)$ with $H$ from the list, $\gamma\in\Gamma$ and $\gamma+H\subseteq X$.
\end{primary}

Modulo torsion, one may select an $\mathbb F_p(t)$-basis of the rational span from the $w_\nu$. Clearing denominators and killing the torsion differences shows that this selection leaves $\mathcal D(w)$ unchanged. Thus the exponent can use the rank even for a redundant list.

In particular, consider a module of rank $r$ for the original action of $A$ whose rational span is generated by points in $F^g$. Choose $r$ such spanning points. On axis $i$ use their projections, supported on that axis, together with their images under a fixed finite set of generators of $A$ over $\mathbb F_p[t^{p^{s_i}}]$, including $1$. Every nonzero ideal of $A$ meets this subring nontrivially. Thus denominators can be taken in that subring on each axis and then combined by multiplying the corresponding elements of $A_0$. We have used at most a fixed multiple of $r$ points, giving a bound $C_1^{1+r}$. For the twisted action the same conclusion follows by restriction from $A$ to $A_0$.

\subsection{Images of high iterates over fields of bounded degree}

\begin{lemma}\label{lem:rankdeep}
For a fixed closed variety $V$ over $\overline K$ and fixed $B$, there is $k\ge1$ such that
\[
       V\ \cap\! \bigcup_{[F:K]\le B} [t^k](F^g)
\]
is contained in a fixed finite union of torsion translates of connected reduced $\Psi$-stable subgroups lying in $V$.
\end{lemma}

\begin{proof}
In the normalized coordinates of Section~\ref{sec:mixheight}, a point of $[t^m](F^g)$ becomes $(\Theta_i^m(v_i))_i$ with $v_i\in F^{1/p^{s_i}}$. A common field containing these inputs has bounded degree, since $[F^{1/p^s}:F]=p^{s\operatorname{trdeg}_{\mathbb F_p}K}$ for $s=\max_i s_i$. Adjoin the fixed normalized data to the base field and to these variable fields. If $B'$ bounds their relative degrees, enlarge the base once more by its $p^e$th roots, with $p^e\ge B'$, and take composita. The resulting variable extensions are separable of degree at most $B'$. Indeed the $p^e$th power of every element of a former extension is separable over the former base. Taking $p^e$th roots of the coefficients of its separable equation gives a separable equation for the element itself. All base changes are finite. Use $K$ for this new base during the normalized argument, with the height of Section~\ref{sec:global}.

Consider tuples
\[
             x_{i,n}=\Theta_i^{m_n}(v_{i,n}),\qquad
             v_{i,n}\in F_n,\quad [F_n:K]\le B',\qquad m_n\to\infty.
\]
We show that the locus of the ultrapower tuple $x$ over $\overline K$ is a torsion translate of a connected normalized submodule. Here and below the exponents may tend to infinity just along the ultrafilter. We recall two elementary height facts for use with moving fields.

First, elements of bounded degree and bounded height form a finite set. There are only finitely many prime divisors of bounded degree on the projective model of $K$. Indeed graded Noether normalization gives a finite map to projective space pulling the hyperplane class back to a fixed positive multiple of the polarization. By projection, the images are hypersurfaces of bounded degree, of which there are finitely many over the finite ground field. Each has only finitely many primes above it. Bounded pole divisors are therefore dominated by a fixed divisor. Its space of sections is finite, proving the assertion for $K$. For an algebraic element of bounded degree use the monic minimal polynomial over $K$. Its coefficients have heights bounded by a constant times the root height, by the elementary symmetric functions of the conjugates with multiplicities and invariance of absolute height.

Second, for separable $z$ of bounded degree,
\begin{equation}\label{eq:boundedder}
                 h(D_\nu z)\ll_{\nu,B'}1+h(z).
\end{equation}
Apply the Taylor homomorphism to the monic minimal equation of $z$. For $|\nu|>0$ the coefficient of $D_\nu z$ is the nonzero ordinary derivative of this polynomial at $z$. Every remaining term involves only lower-order derivatives of $z$ and derivatives of the coefficients. In particular all $D_\nu z$ lie in $K(z)$ by the same recursion. Induction using \eqref{eq:drheightder} on $K$ proves the estimate. The same reasoning works for any fixed bound in place of $B'$.

If one coordinate has bounded height along the ultrafilter, it is a fixed torsion point there. Indeed $h(\Theta_i u)=p^{r'_i}h(u)+O(1)$ with $r'_i=\deg_\tau\Theta_i$ bounds the heights of its entire chains of predecessors uniformly. Their degrees are bounded too. An arbitrarily long chain in a finite set has a repetition, which makes its endpoint periodic, hence torsion.

Suppose now that the maximum height tends to infinity along $\mathcal U$. Put $M_n=1+\max_i h(x_{i,n})$. For this scale define
\[
 L_0=\{z\in(K^{\rm sep})^*: H(z)=0,\ 
                 [K(z_n):K]\ \text{bounded along }\mathcal U\}.
\]
This is a field by the height inequalities and the degree bound for composita. It contains the diagonal copy of $K^{\rm sep}$. Take any subtuple of these high iterates at the same scale, even if all its coordinates have $H=0$. We claim that algebraic dependence over $L_0$ yields an index $h$ and polynomials $P_j\in K^{\rm sep}[\tau]$ satisfying
\[
 P_h\ne0,\qquad P_j\Theta_{j,a}=\Theta_{h,a}P_j\ (a\in A),\qquad
 H\Big(\sum_j P_j(x_j)\Big)=0.
\]
The fixed-module hypothesis of Lemma~\ref{lem:mixrow} is unavailable here. We check its proof with variable inputs. Introduce the finitely many coefficients of the dependence as additional point variables as in Section~\ref{sec:global}. Their fixed derivatives have $H=0$ by \eqref{eq:boundedder}. The coefficient field of the translated spaces of equations remains $L=K^{\rm sep}C_*$.

Choose $k_n\le m_n$ tending to infinity sufficiently slowly and put $y_{i,n}=\Theta_i^{m_n-k_n}(v_{i,n})$. We have
\[
 x_{i,n}=\Theta_i^{k_n}(y_{i,n}),\qquad
 p^{r'_i k_n}h(y_{i,n})\le h(x_{i,n})+o(M_n).
\]
To arrange this, use the diagonal choice of Lemma~\ref{lem:drtail} for all coordinates, capping $k_n$ by $m_n$ and by $\lfloor M_n^{1/2}\rfloor$. Include the height errors, the sums of the coefficient heights of the iterates and the rescaled heights of the first coefficients of every $Z_i^{-1}$ as in that lemma. All these costs are $o(M_n)$ along $\mathcal U$. The triangular truncations $u_{i,N}$ use the same formula with $Y_i=(y_{i,n}^{p^{r'_i k_n}})_n$. Indeed $y_{i,n}$ is separable, so these inputs and each fixed inverse Frobenius power of them lie in $C_*$. There is no residue representative. All the truncation and convergence arguments of the lemma apply, giving
\[
       [\sigma u_{i,N}]\longrightarrow \sigma(Z_i)Z_i^{-1}[x_i].
\]
The action fixes $C_*$ and need not act componentwise on the varying $F_n$.

Here is the replacement for the fixed pole support in Lemma~\ref{lem:drsmallmatrix}. Write $\Theta_i^{k_n}=\sum_j c_{j,n}\tau^j$ and suppress $i$ in $y$. Then $s_{i,N}=x_i-u_{i,N}$ is represented by
\[
                       \sum_{0\le j<r'_i k_n-N} c_{j,n}y_n^{p^j}.
\]
For fixed $\nu$, bound the pole orders of all derivatives of the sum through total order $|\nu|$ by their maximum at each place of $F_n$. The coefficient derivatives cost $O_\nu(k_n+\sum_j h(c_{j,n}))=o(M_n)$ in total degree by \eqref{eq:drheightder}. Terms with $p^j\le|\nu|$ cost an additional $o(M_n)$ by \eqref{eq:boundedder} and $h(y_n)=o(M_n)$, since there are only finitely many such exponents and derivative orders for fixed $\nu$. In each remaining term only the coefficient is differentiated. Thus the simultaneous pole bound has absolutely normalized degree at most
\[
      h(y_n)\sum_{0\le j<r'_i k_n-N}p^j+o(M_n)
                          \ll p^{-N}M_n+o(M_n).
\]
The leading constant is independent of $\nu$. For each fixed $N,\nu$ take the ultralimit in $n$ first. The product and determinant estimates of Lemma~\ref{lem:drsmallmatrix} now apply to the combined list of the $Z_i$ coefficients, using $O((N+1)^d)$ products for a relation of total degree $d$ in all variables. In particular the bound for the echelon coordinates, including after geometric conjugation, is $O((N+1)^{3d}p^{-N})$.

Lemma~\ref{lem:drstabilizer} gives a nonzero additive row $Q$ with $Q(D_\sigma-1)[x]=0$ for geometric automorphisms over a fixed finite extension, as in the proof of Lemma~\ref{lem:mixrow}. From here that proof uses only the representations and $[x]$. The left span of the rows $Q(D_\sigma-1)$ annihilates $[x]$ and contains $Q$, and Lemma~\ref{lem:mixedinfty} gives its stability under right multiplication by $T$. Hence $QT^j[x]=0$ for every $j\ge0$. Lemma~\ref{lem:polyrow} and the last paragraph of the proof of Lemma~\ref{lem:mixrow} give the asserted row. Its coefficients are separable over $K$, since the successive equations for them in Lemma~\ref{lem:polyrow} have nonzero linear term.

It remains to pass from negligible relative height to an exact locus. Induct on the number of coordinates, starting with the empty tuple. A bounded coordinate is a fixed torsion point and may be dropped. If the tuple is independent over $L_0$ it is independent over $\overline K$, since $K^{\rm sep}\subset L_0$, and its locus is the whole space. Otherwise replace coordinate $h$ by $Px$, leaving the others fixed. This is a finite surjective equivariant map $J$, since, with the other coordinates fixed, it acts by a translate of the nonconstant additive polynomial $P_h$. The new tuple still consists of high iterates with inputs of bounded degree, since $J$ commutes with the normalized action and its coefficients generate just one finite extension. The new negligible coordinate therefore belongs to $L_0$.

Set this coordinate aside and repeat the replacements on the remaining coordinates whenever dependent over $L_0$, keeping the original scale. Each remaining coordinate is unchanged by the previous replacements, so the implication just proved still applies. At least one coordinate remains, since otherwise reversing the finite replacements using $h(P_h(z))=\deg(P_h)h(z)+O(1)$ would give $H(x_i)=0$ for all $i$, contrary to $\max_i H(x_i)=1$. Thus the transformed tuple $(s,y)$ has $s$ negligible, $y$ nonempty and independent over $L_0$. Its locus over $\overline K$ is the cylinder over the locus of $s$, since $\overline K(s)$ is algebraic over a subfield of $L_0$. The tuple $s$ is shorter and is again a tuple of high iterates with a common input field of bounded degree. In fact each new input is obtained by applying the same equivariant row to the original inputs, and only finitely many fixed coefficient fields have been adjoined. Induction with its own height scale gives a torsion translate as its locus. The original locus maps onto the cylinder by finiteness and genericity, so is a component of its inverse image by equality of dimensions. This inverse image is a translate of a stable subgroup. Its components are translates of the reduced identity component and each maps onto the whole cylinder by finiteness and dimension. Thus each contains a lift of a torsion point. Such a lift is torsion, since one nonzero multiple belongs to the finite stable kernel and a further nonzero multiple kills that kernel. This proves the locus assertion.

Return now to the original coordinates by the prescribed Frobenius powers. All torsion translates in $V$ are defined over the countable field $\overline K$ by the descent of directions in Section~\ref{sec:higherdim}. If there were no finite cover at any depth, choose at depth $n$ a point outside the first $n$ such translates, using the whole list if finite. Its ultrapower locus gives one of the excluded translates. This contradiction proves the lemma.
\end{proof}

\subsection{Counting residue classes and removing the field of the equations}

The next observation lets us lift an arbitrary number of points without accumulating field extensions.

\begin{lemma}\label{lem:rankprojection}
Let $H$ be a connected reduced $\Psi$-stable subgroup over $\overline K$. There is a projection $\pi$ onto $\dim H$ coordinates inducing a finite \'etale surjection on $H$. There are a finite extension $K_H/K$ and $0\ne c\in A_0$ such that $H$ is defined over $K_H$, $[c]$ kills the kernel on $H$, and for any extension $F/K$ in $\overline K$,
\[
              h\in H,\quad \pi h\in F^{\dim H}
                         \quad\Longrightarrow\quad [c]h\in(FK_H)^g.
\]
\end{lemma}
\begin{proof}
The group is smooth over $\overline K$, since it is reduced and translations carry a smooth point to every point. Choose coordinates whose differentials are a basis of its cotangent space at zero. The projection is \'etale there and everywhere by translation. Its image is an open subgroup of a connected group, hence is the full target. The map is finite over some nonempty open set by generic finiteness and affineness, as is seen by clearing denominators in the monic equations of the coordinate generators. Translates of this open set cover the target and finiteness is local on the target. The kernel is finite and stable, so a nonzero $c$ annihilates it. Choose a finite extension $K_H/K$ defining $H$. The fibers are finite \'etale also over their fields of definition, since this can be checked after extension to $\overline K$. Thus $h$ is separable over $FK_H$. Its conjugates differ from it by elements of the kernel, so $[c]h$ is separable and invariant over $FK_H$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rankuniform}]
First fix $d,B$. Apply Lemma~\ref{lem:rankdeep} on the repeated tuples to the finitely many fixed incidence loci
\[
         \operatorname{rank}(v_d(z_1),\ldots,v_d(z_l),v_d(z))\le l,
\]
where $v_d$ lists all monomials of degree at most $d$ and $1\le l\le\binom{g+d}{d}$. Take the largest resulting $k$. For any one field $F$ of the stipulated degree, the intersection of any variety of defining degrees at most $d$ with $[t^k](F^g)$ is covered by a bounded number of cosets inside the variety, from a fixed list of directions. Indeed choose a basis of monomial vectors on this intersection and take the fiber of the incidence cover as in Corollary~\ref{cor:mixedtoruniform}. The basis points and any further point all belong to the image over the same field. Translating gives the same assertion on any translate of $[t^k](F^g)$.

Next fix one variety $V$ over $\overline K$. We prove the required exponential bound for $V\cap\mathcal D(w)$ by induction on dimension, allowing constants to depend on $V,B$. Work componentwise, with points immediate. Suppose first that a fixed positive-dimensional connected $\Psi$-stable subgroup $H$ stabilizes $V$. Use $\pi,c,K_H$ from Lemma~\ref{lem:rankprojection}. Lift $\pi(w_\nu)$ to $u_\nu\in H$. All the $[c]u_\nu$ lie in $(FK_H)^g$ with $[FK_H:K]\le B[K_H:K]$, independently of $R$.

For $x\in V\cap\mathcal D(w)$ choose $h\in H$ lifting $\pi(x)$. If $[a]x=\sum_\nu[b_\nu]w_\nu$, then $[a]h-\sum_\nu[b_\nu]u_\nu$ belongs to the projection kernel. Consequently
\[
                 [ca](x-h)=\sum_\nu[b_\nu]\big([c]w_\nu-[c]u_\nu\big).
\]
Thus $x-h$ lies in $V\cap\ker\pi$ and in a division hull with at most $R$ spanning points over a field of bounded degree. The slice has smaller dimension. Apply induction and add back $H$. Sums of connected stable subgroups are closed connected stable subgroups. Discard unoccupied cosets and base each remaining one at a point of $\mathcal D(w)$.

Otherwise use Corollary~\ref{cor:mixedtoruniform} on all $V-x$. As in the proof of Theorem~\ref{thm:mixrank}, delete the proper closed sets $\{x:x+H\subseteq V\}$ for the positive-dimensional listed directions. The remainder $U$ contains no point on a positive-dimensional stable coset in $V$, by density of torsion in every stable direction. The deleted union is handled by induction. Enlarge $F$ by a fixed field of definition of $V$, retaining a bounded degree over $K$. For $x\in U\cap\mathcal D(w)$ the extension $F(x)/F$ is separable, since each coordinate solves a division equation whose linear coefficient is a nonzero power of the denominator. Every $F$-conjugate $y$ satisfies $y-x\in\mathcal T$. The uniform torsion cover of $V-x$ puts these differences in singleton members, since a positive-dimensional coset through $y$ would conjugate back to one through $x$. Hence $[F(x):F]$ is uniformly bounded. The same holds for $[K(y-x):K]$, by taking the compositum $F(x,y)$. Torsion of this bounded degree is finite by Section~\ref{sec:higherdim}. Fix $0\ne a\in A_0$ killing all these differences. Then $[a]x\in F^g$ by separability and invariance.

Put $M=\mathcal D(w)\cap F^g$. It has rank at most $R$ and bounded torsion, uniformly in $F$. Indeed $M$ modulo torsion embeds in the rational span of the $R$ points and its torsion has bounded global degree. Each projection is finitely generated by the height descent of Section~\ref{sec:fullrank} over $F$, applied to $\Psi_i$. The module $M$ is a submodule of their product over the Noetherian ring $A_0$, hence is finitely generated. The free quotient contributes the usual index over $\mathbb F_p[t]$, and the torsion contributes at most its cardinality. Thus
\[
                    |M/[at^k]M|\le C_0 p^{(\deg a+k)R},
\]
where $k$ is the depth obtained above for the enlarged degree bound and the defining degrees of $V$. All points $x$ under consideration have $[a]x\in M$. For each residue class choose a representative $z$ and a lift $z'$ with $[a]z'=z$. Then
\[
                x\in z'+\ker[a]+[t^k]M.
\]
The kernel has fixed finite size. The translated bound from the first paragraph now covers these points by at most $C^{1+R}$ cosets inside $V$ from a fixed list of directions. This finishes the induction.

Finally apply the fixed-variety conclusion to the same incidence loci with the product division hull $\mathcal D(w)^{l+1}$. It has $(l+1)R$ spanning points over $F$, by placing the original points in separate blocks. Choose the basis from the trace on $\Gamma$ itself and take fibers. The subgroup in a fiber depends only on a member of a fixed finite list, so splitting into connected components costs a bounded factor. Every fiber coset is contained in $X$ by linearity in monomial vectors. Choose a point of $\Gamma$ in each occupied component to obtain the asserted form. Since $l$ is bounded, the exponent remains linear in $1+R$.
\end{proof}

\begin{corollary}[Spanning points with parameters]\label{cor:rankparameters}
The same bound and list work whenever the joint locus of $(w_1,\ldots,w_R)$ over $K$ has a Zariski dense set of closed points of degree at most $B$. In particular the spanning points may lie in an extension of degree at most $B$ of $K(T_1,\ldots,T_n)$ for any number of independent parameters, with no change in $C$.
\end{corollary}
\begin{proof}
Put $N=\lfloor C^{1+R}\rfloor$. If the cover fails, a finite subset of the trace witnesses failure. Indeed through any selected point there are only finitely many eligible translates, one per direction for which the translate is contained in $X$. For each choice the remaining trace cannot be covered by $N-1$ translates. Induction on $N$ gives finite witnesses for those remaining traces. Take their union and the selected point.

Specialize that finite subset together with the coefficients of a finite defining system for $X$ and the spanning points. Retain the equations of membership in $X$ and the finitely many division equations expressing membership in $\mathcal D(w)$. Also retain, for each selected point $x$ and listed direction $H$, every true noncontainment $x+H\not\subseteq X$, and for every pair $x,y$ every true exclusion $y-x\notin H$. These are finitely many open conditions, since containment is closed by restricting the defining polynomials to $H$. All listed directions are defined over a fixed finite extension of $K$, which may be adjoined among the data to be specialized, keeping its given embedding in $\overline K$. More explicitly take the joint locus of all the data over that extension and regard it as a $K$-scheme projecting to the spanning locus. The projection of the open conditions contains a nonempty open by dominance and constructibility. Choose a point of degree at most $B$ there and lift it over $\overline K$. If the resulting embedding of the fixed extension differs, conjugate the lifted data over $K$ to restore the given embedding. The spanning point still has degree at most $B$.

Theorem~\ref{thm:rankuniform} applied to the specialized division hull now covers the selected specializations. Each occupied translate may be based at a selected point. By the retained conditions the same choices of points and directions cover the original finite subset inside $X$, a contradiction.

For the last assertion take a finite model of the field extension over a nonempty open of parameter space, shrinking so that the map is finite flat of degree at most $B$ and all the spanning coordinates are regular. The points over $K$-rational parameters have degree at most $B$ and are dense, since $K$ is infinite and a finite flat map is open. Their images are dense on the joint locus.
\end{proof}

\begin{example}[Exponential growth is necessary]
Even for a fixed module repeated twice and $K$ fixed, take the curve $Y=X^m$ with $m=2$ if $p$ is odd and $m=3$ if $p=2$. It contains no positive-dimensional additive coset, since it is irreducible, contains zero and its defining power is not additive. Generate a module by $(t^i,0)$ for $0\le i<n$ and $(0,t^j)$ for $0\le j\le m(n-1)$. Its rank is at most $(m+1)n$. It contains $(u,u^m)$ for all $p^n$ polynomials $u\in\mathbb F_p[t]$ of degree less than $n$, including zero. Each hit requires its own singleton. If $r_n$ denotes the rank, the preceding upper bound applied to a rational basis chosen among the generators forces $r_n\to\infty$. The required number is at least $p^n\ge p^{r_n/(m+1)}$.
\end{example}

\section{Small points and a uniform neighbourhood of a division group}\label{sec:thick}
We work over $\overline K$ with $K$ finitely generated over $\mathbb F_p$ and the absolute height of Section~\ref{sec:global}. The mixed tuple and $\Psi$ are defined over $K$. Set
\[
 \widehat h_i(u)=\lim_{k\to\infty}p^{-kr_i}h(\Phi_i^k u),
 \qquad \lambda(x)=\sum_i\widehat h_i(x_i)^{1/(r_i p^{s_i})},
 \qquad B_\epsilon=\{x:\lambda(x)<\epsilon\}.
\]
Here and below $\Phi_i^k$ denotes iteration. For $R\ge0$ points $w_1,\ldots,w_R$ defined over one field $F$ of degree at most $B$ over $K$, write $\mathcal D=\mathcal D(w)$ for their full division hull under the restriction of $\Psi$ to $A_0=\mathbb F_p[t]$, as in Section~\ref{sec:rankuniform}. In particular it contains all torsion. Products of coordinate division hulls with generators over the same $F$ are examples. Place the generators and their scalar multiples from Section~\ref{sec:rankuniform} on separate axes.

\begin{primary}[Mordell--Lang plus Bogomolov]\label{thm:thick}
For fixed $K$, tuple, $B$ and integers $d,b\ge1$ there are $0<c_0\le1$ and $C_0\ge1$ such that, on putting
\[
 \epsilon=c_0\left(C_0\Big(1+\sum_{\nu=1}^R\lambda(w_\nu)\Big)\right)^{-R},
\]
we have
\[
 \overline{X\cap(\mathcal D+B_\epsilon)}
       =\overline{X\cap\mathcal D}
\]
for every closed $X$ cut out by equations of degrees at most $d$ over one extension of $K$ of degree at most $b$. Closures are Zariski closures. The common set is a finite union of translates by points of $\mathcal D$ of connected reduced $\Psi$-stable subgroups, with the uniform bounds and directions of Theorem~\ref{thm:rankuniform}.
\end{primary}

For the corresponding division-group question on semiabelian varieties over number fields see Poonen \cite[Conjecture~4 and the subsequent remarks]{Po}. Ge \cite{Ge} obtains uniform coset counts in a height neighbourhood for abelian varieties. Here we ask for equality of closures with the exact division trace. We adapt Bosser's construction for torsion fibers \cite[Lemma~8.4]{Bo}, using different iterate lengths to equalize degrees, and apply Theorem~\ref{thm:mixedtor} to identify the directions. The constants in this section refer to the fixed polarized model used for the absolute height.

The height limit exists and differs from $h$ by $O(1)$ by telescoping. It is subadditive by additivity of $\Phi_i$, and scales under a nonzero commuting polynomial by its ordinary degree, by the height formula for a fixed polynomial. Hence $\lambda$ is subadditive and
$\lambda(\Psi_a x)=p^{\deg_t a}\lambda(x)$ for nonzero $a\in\mathbb F_p[t]$.
Canonical height zero is equivalent to torsion. Indeed the forward orbit then has bounded height in a fixed finite extension, so is finite by the bounded-degree finiteness argument of Lemma~\ref{lem:rankdeep}. Conversely a torsion orbit is finite. In particular $\lambda$ is unchanged by torsion translation. It is invariant under conjugation over $K$ and adds on tuples formed by concatenating blocks.

\subsection{Projective heights}
Here are the elementary intersection estimates we need. After a finite extension $L/K$ take the normalization $S$ of the base model in $L$, of dimension $c$, with pulled-back polarization $J$. For a geometrically integral projective $m$-fold $Y\subset\mathbb P^N_L$, write $\mathcal Y$ for its closure in $\mathbb P^N\times S$, $P$ for the hyperplane class, and put
\[
   h_{\rm pr}(Y)=\frac{(P^{m+1}J^{c-1}\cdot\mathcal Y)}{[L:K]} .
\]
The intersection is computed over the same finite ground field throughout. It is nonnegative since both classes are nef, and is compatible with finite field extensions by the projection formula for the generically finite maps between closures. For a geometric cycle choose a common finite field extension defining all its geometric components and sum with geometric multiplicities. For a point with homogeneous coordinates $(a_j)$ in $L$, the formula is the usual projective height
\[
   \frac1{[L:K]}\sum_{v} \max_j\{-v(a_j)\}\deg_J(v).
\]
Indeed at every prime divisor $v$ of $S$ one can rescale to integral coordinates with at least one unit, which computes the hyperplane bundle in codimension one. The formula is invariant under common rescaling by the product formula.

A hypersurface $F$ of degree $a$ cutting $Y$ properly, with coefficients in $H^0(S,\mathcal O(C))$ for an effective Cartier divisor $C$, gives
\begin{equation}\label{eq:thickbez}
 h_{\rm pr}(Y\cdot F)\le a h_{\rm pr}(Y)
                 +\deg(Y)(C\cdot J^{c-1})/[L:K].
\end{equation}
After a finite extension defining the geometric components of the intersection, pull back $C$ and $J$. The divisor cut on the closure has class $aP+C$. The horizontal components are the closures of the generic intersection with their multiplicities, and the remaining effective vertical cycle contributes nonnegatively against $P^mJ^{c-1}$. Finally $(P^m C J^{c-1}\cdot\mathcal Y)=\deg(Y)(C\cdot J^{c-1})$ by projection. This proves \eqref{eq:thickbez}.

Let $\mu(Y)$ be the infimum of the height thresholds giving a dense set of geometric points. Then
\begin{equation}\label{eq:thickmin}
    \mu(Y)\le h_{\rm pr}(Y)/\deg Y\le (m+1)\mu(Y).
\end{equation}
For the first inequality intersect with $m$ hyperplanes over $\overline{\mathbb F}_p$ so that every cut is proper and the final intersection misses a prescribed proper closed subset of $Y$. These are nonempty open conditions on the parameters, so density of constant parameters suffices. Repeated use of \eqref{eq:thickbez} with $C=0$ bounds the sum of heights of the resulting points with multiplicities by $h_{\rm pr}(Y)$. The degree is $\deg Y$. Thus every nonempty open has a point of height at most the indicated average.

For the other inequality let $e_n$ be the dimension of the space of degree $n$ forms modulo those vanishing on $Y$. The Pl\"ucker height of this quotient in the monomial presentation is
\begin{equation}\label{eq:rankplucker}
             \frac{h_{\rm pr}(Y)}{(m+1)!}n^{m+1}+O(n^m).
\end{equation}
We give the argument because the base $S$ need not be a curve. Let $\pi:\mathcal Y\to S$ be the projection. The sheaf $\mathcal E_n=\pi_*\mathcal O_{\mathcal Y}(nP)$ is torsion-free, since $\mathcal Y$ is integral and dominates $S$. For $n\gg1$ relative Serre vanishing applied to the ideal of $\mathcal Y$ makes the monomials generate $\mathcal E_n$, of rank $e_n$. In a rational trivialization of its determinant the maximal minors are the Pl\"ucker coordinates. At each prime divisor the sheaf is free and these minors generate its determinant lattice. The point height formula above therefore gives the Pl\"ucker height as the determinant degree against $J^{c-1}$ divided by $[L:K]$.

Replace $J$ by a very ample multiple for this degree computation and divide out the corresponding factor at the end. Over algebraic constants take a general intersection curve of $c-1$ hyperplanes of this system. It is smooth and misses the singular locus and the nonfree locus, both of codimension at least two. If there are several components, sum their degrees and Euler characteristics. Successive hyperplane exact sequences compute the Euler characteristic of $\mathcal E_n$ on this curve as the $(c-1)$st backward difference at $u=0$ of
\[
  \chi(S,\mathcal E_n(uJ))
             =\chi(\mathcal Y,\mathcal O_{\mathcal Y}(nP+uJ)).
\]
Indeed one may choose each hyperplane to avoid the associated points of the preceding restriction, and the equality follows from relative vanishing and the projection formula. The top homogeneous part of the Euler characteristic polynomial is the intersection number $(nP+uJ)^{m+c}/(m+c)!$. Differencing kills all powers of $u$ below $c-1$, and sends $u^{c-1}$ to $(c-1)!$. Thus the coefficient of $n^{m+1}$ is $(P^{m+1}J^{c-1}\cdot\mathcal Y)/(m+1)!$, and the remaining terms are $O(n^m)$. Riemann--Roch on the curve changes the Euler characteristic to degree by a rank correction of order $e_n=O(n^m)$. This proves \eqref{eq:rankplucker}, including $c=1$ with no differencing.

For any real $\xi>\mu(Y)$ choose $e_n$ geometric points of height at most $\xi$ whose degree $n$ evaluation vectors are independent. Density permits this, since a form vanishing on the dense set vanishes on $Y$. The exterior product of the vectors gives the same Pl\"ucker point and has height at most $ne_n\xi$ by the local determinant bound. Using $e_n=\deg(Y)n^m/m!+O(n^{m-1})$ in \eqref{eq:rankplucker}, then taking $\xi$ down to $\mu(Y)$, proves the upper bound.

\subsection{Torsion fibers}
\begin{proposition}\label{prop:thicksmall}
If $V$ is irreducible and $V\cap B_\epsilon$ is dense for every $\epsilon>0$, then $V$ is a torsion translate of a connected reduced $\Psi$-stable subgroup.
\end{proposition}
\begin{proof}
Induct on $m=\dim V$, the point case following from the height-zero assertion. Choose a dominant coordinate, say the first. Fix any torsion value $\alpha$ of that coordinate in the image and any irreducible component $W$ of its fiber. It has dimension $m-1$ by the principal ideal theorem. Enlarge $L$ once to contain the data of $V,W,\alpha$. For multiples $\ell$ of all $r_i$ put $\delta=p^\ell$ and $f_i=\Phi_i^{\ell/r_i}$. Embed $(\mathbb P^1)^g$ by the graph of the $f_i$ followed by Segre, denoting this map by $j$. Each $f_i$ has degree $\delta$, so for a fixed subvariety $Z$ of dimension $e$,
\[
 \deg j(\overline Z)=(1+\delta)^e\deg_{\rm Segre}(\overline Z),\qquad
 h_{\rm pr}(j(x))=(1+\delta)\sum_i\widehat h_i(x_i)+O(1)
\]
on affine points, with the error independent of $\ell$. Here closure is in $(\mathbb P^1)^g$. The graph pullback of the Segre line bundle has degree $1+\delta$ on each factor. For points the Segre height is the sum of the heights of all factors, and $h(f_i(x_i))=\delta\widehat h_i(x_i)+O(1)$ by the bounded difference between the two heights. For each fixed $\ell$ the hypothesis gives a dense set on which $(1+\delta)\sum_i\widehat h_i(x_i)\le1$. Hence $\mu(j(\overline V))=O(1)$ independently of $\ell$, so \eqref{eq:thickmin} gives $h_{\rm pr}(j(\overline V))=O(\delta^m)$.

We construct an equation of degree $\delta$ on the graph with vanishing order at least $M=\lfloor\delta^{3/2}\rfloor$ along $W$. Choose a fixed effective very ample Cartier divisor $C$ on $S$ dominating the poles of all coefficients of $\Phi_1$, of $\alpha$ and of its finite forward orbit. Such a divisor exists by twisting the ideal of the common pole bound by a sufficiently high very ample power. Write
\[
      Q(X)=\sum_{0\le i,j'<\delta} b_{ij'} X^i f_1(X)^{j'} .
\]
The summands without coefficients have distinct degrees $i+\delta j'$. They are restrictions of degree $\delta$ forms in the Segre coordinates, using $1,X,f_1(X),Xf_1(X)$ on the affine chart. The equations for the first $M$ coefficients of $Q(\alpha+T)$ to vanish have entries with pole divisors bounded by $(2\delta+\ell M)C$. Indeed the coefficient of $T^{p^a}$ in $\Phi_1^k(T)$ has poles bounded by $kp^a C$. In the next composition a term using the $p^b$th power of the old coefficient at $a-b$ has pole divisor at most $C+p^b k p^{a-b}C\le(k+1)p^a C$. Now expand $f_1(\alpha+T)=f_1(\alpha)+f_1(T)$. The constant factors cost at most $2\delta C$, and the sum of exponents of nonconstant factors in any term being used is less than $M$.

Fix $0<\eta<1/(2c)$ and put $N=\lfloor\delta^{3/2-\eta}\rfloor$. Seek all $b_{ij'}$ in $H^0(S,\mathcal O(NC))$. There are $\gg\delta^2 N^c$ scalar unknowns over the finite constant field and at most $O(M(N+2\delta+\ell M)^c)$ scalar conditions by the Hilbert polynomial. The ratio is bounded below by a positive constant times $\delta^{1/2-c\eta}/(1+\ell)^c$, which tends to infinity. A nonzero solution gives a nonzero univariate polynomial by the distinct degrees, so it cuts the graph of $V$ properly by dominance. On the affine chart the equation is divisible by $(X-\alpha)^M$. Thus the intersection cycle contains $j(\overline W)$ with multiplicity at least $M$. This holds also at a singular generic point of the fiber, since in the one-dimensional local domain there the length modulo $(X-\alpha)^M$ is $M$ times the length modulo $X-\alpha$. Applying \eqref{eq:thickbez} with divisor $NC$ gives
\[
 M h_{\rm pr}(j(\overline W))\ll(\delta+N)\delta^m,\qquad
 h_{\rm pr}(j(\overline W))=o(\delta^m).
\]
Since $\deg j(\overline W)\asymp\delta^{m-1}$, the first inequality of \eqref{eq:thickmin} gives $\mu(j(\overline W))=o(\delta)$. Pulling a dense set below the threshold $\mu(j(\overline W))+1$ back to the affine part shows that $\sum_i\widehat h_i=o(1)$ there as $\ell$ grows. For any prescribed $\epsilon>0$, taking $\ell$ sufficiently large therefore gives density of $W\cap B_\epsilon$. By induction and the converse in Theorem~\ref{thm:mixedtor}, torsion is dense on each such fiber. Their union is dense in $V$, since the image of any nonempty open under the dominant first coordinate contains a nonempty open of the affine line and there are infinitely many torsion values. Theorem~\ref{thm:mixedtor} and irreducibility now give the conclusion.
\end{proof}

\subsection{Bounded orbits and the height topology}
For a height gap over the perfect closure of a fixed field under a positive relative modular transcendence degree hypothesis, see Ghioca \cite[Theorem~6.7]{GMW}. We need a bound uniform as the separable field varies.

\begin{lemma}\label{lem:thickgap}
For each integer $D\ge1$ there is $\rho>0$ such that $\lambda(u)\ge\rho$ for all nontorsion tuples $u$ with at most $D$ distinct $K$-conjugates. The inseparable degree is unrestricted.
\end{lemma}
\begin{proof}
It suffices to bound the positive values of each $\widehat h_i$ away from zero. Suppose a sequence of nontorsion elements $u$ with at most $D$ conjugates has $\widehat h_i(u)\to0$. Separable terms may be discarded by bounded-degree finiteness. For each remaining term let $n\ge1$ be least with $v=u^{p^n}$ separable over $K$. Then $[K(v):K]\le D$. Some first derivative $\partial$ for the fixed separating basis satisfies $\partial v\ne0$, since otherwise $v\in K(v)^p$ by the $p$-basis criterion, contrary to minimality. There are only finitely many choices of $\partial$.

For any integer $k\ge1$ put $v_k=(\Phi_i^k u)^{p^n}\in K(v)$. All the coefficients of this additive polynomial in $v$ are $p^n$th powers in $K$, and its linear coefficient is $t^{kp^n}$. Hence
\[
                    \partial v_k=t^{kp^n}\partial v.
\]
By \eqref{eq:boundedder}, uniformly in $k,n$ and the chosen derivative,
\[
 \begin{aligned}
   kp^n h(t)&\le h(\partial v_k)+h(\partial v)\\
            &\ll_D 1+p^n\big(h(\Phi_i^k u)+h(u)\big).
 \end{aligned}
\]
Divide by $p^n$ and let $u$ run through the sequence with $k$ fixed. Both ordinary heights have limsup bounded independently of $k$, since $\widehat h_i(\Phi_i^k u)=p^{kr_i}\widehat h_i(u)\to0$ and the canonical height differs from $h$ by a fixed bound. This contradicts $h(t)>0$ on letting $k$ grow.
\end{proof}

\begin{lemma}\label{lem:thickapprox}
Fix $D\ge1$. For suitable $c_1,C_1>0$ depending only on $K$, the tuple, $B,D$, every $x\in\mathcal D+B_\epsilon$ with at most $D$ conjugates over $F$ belongs to $\mathcal D$, provided
\[
 \epsilon\le c_1\big(C_1(1+\textstyle\sum_\nu\lambda(w_\nu))\big)^{-R}.
\]
\end{lemma}
\begin{proof}
Take $0<\rho\le1$ from Lemma~\ref{lem:thickgap} for the bound $BD$. Write $x=z+u$, $z\in\mathcal D$ and $\lambda(u)<\epsilon$. Modulo torsion the ambient group is a vector space over $\mathbb F_p(t)$, since each nonzero action is surjective with torsion kernel. The function $\lambda$ descends to that quotient and scales under rational coefficients by their absolute values at infinity, with $|t|=p$. Write $z=\sum_\nu c_\nu w_\nu$ there. Put $S=1+\sum_\nu\lambda(w_\nu)$ and $L=\lceil\log_p(2S/\rho)\rceil$. There is a nonzero $a\in A_0$ of degree at most $RL$ such that
\[
               |a c_\nu-b_\nu|\le p^{-L}
                    \quad\text{for some }b_\nu\in A_0,\quad 1\le\nu\le R .
\]
Indeed vanishing of the coefficients of $t^{-1},\ldots,t^{-L}$ in each product gives $RL$ homogeneous linear conditions on $RL+1$ coefficients. Hence
\[
 \lambda\left(\Psi_a x-\sum_\nu\Psi_{b_\nu}w_\nu\right)
             \le p^{RL}\lambda(u)+p^{-L}(S-1)<\rho
\]
when $c_1=\rho/2$, $C_1=2p/\rho$. The displayed tuple has at most $BD$ conjugates over $K$ and must be torsion. This puts $x$ in $\mathcal D$.
\end{proof}

\subsection{Uniform passage to the division hull}
\begin{proof}[Proof of Theorem~\ref{thm:thick}]
There exist $\delta_0>0$, an integer $N_0$ and a finite list of connected reduced $\Psi$-stable directions such that for every closed $Y$ cut out in degrees at most $d$, its trace $Y\cap B_{\delta_0}$ is covered by at most $N_0$ translates of listed groups lying in $Y$. To see this, consider the fixed monomial rank loci of Section~\ref{sec:uniform}. For each locus $Z$ the closures of $Z\cap B_{1/n}$ decrease and hence stabilize by Noetherianity. Every irreducible component of the stable closure has arbitrarily small points dense, by restricting to its open part off the other components. Proposition~\ref{prop:thicksmall} therefore makes each component a torsion coset. For each possible basis length $l$ let $n_l$ be a stabilization index. Choose $\delta_0$ so that $(l+1)\delta_0\le 1/n_l$ for all the finitely many lengths. The basis points of a nonempty trace together with any trace point satisfy this threshold because $\lambda$ adds on blocks. Taking fibers of the fixed torsion cosets over the basis tuple and splitting components as in Corollary~\ref{cor:mixedtoruniform} proves the assertion.

Let $x\in X\cap(\mathcal D+B_\epsilon)$ with $2\epsilon<\delta_0$. Choose a field $K'$ defining the equations with $[K':K]\le b$. Write $x=z+u$ with $z\in\mathcal D$ and $\lambda(u)<\epsilon$. Every conjugate $y=\sigma x$ over $FK'$ has $y-x\in B_{\delta_0}$, since $\sigma z-z$ is torsion and $\lambda(\sigma u-u)\le 2\lambda(u)$. Apply the preceding cover to $Y=X-x$. If $x$ lies on no positive-dimensional stable coset in $X$, the same holds for $y$ by conjugation. Hence the differences belong only to singleton members of the cover. Thus $x$ has at most $N_0$ conjugates over $FK'$ and at most $bN_0$ over $F$, by the tower law for separable degrees. Lemma~\ref{lem:thickapprox} gives $x\in\mathcal D$ for $\epsilon$ of the asserted form.

For the remaining points induct on the ambient dimension, with dimension zero immediate. Any positive-dimensional stable coset through $x$ in $X$ yields $x+H\subset X$ for some positive-dimensional direction on our fixed list. Indeed its direction has dense torsion, hence is contained in the finite closed cover for $X-x$, and by irreducibility in one member through zero. Fix such an $H$ and use $\pi,K_H$ and an annihilator $a$ from Lemma~\ref{lem:rankprojection}. There is a constant $C_H$ such that
\[
                        \lambda(h)\le C_H\lambda(\pi h)\qquad(h\in H).
\]
Indeed for $\lambda(\pi h)\le1$ the finite projection bounds $h$ in ordinary height by monic equations for the other coordinates, so $\lambda(h)$ is bounded. When $\lambda(\pi h)>0$ multiply or divide $h$ in $H$ by a suitable power of $\Psi_t$ to put $\lambda(\pi h)$ in $(p^{-1},1]$. This is possible since the map is finite and has closed image of full dimension on $H$. Scaling back gives the inequality. If $\pi h$ is torsion then so is $h$ by the finite stable kernel.

Lift $\pi w_\nu$ to $h_\nu\in H$. Identify $\ker\pi$ with the remaining coordinates, keeping their original twists. Let $\mathcal D'$ be the division hull there of
\[
                        w'_\nu=\Psi_a(w_\nu-h_\nu) .
\]
By Lemma~\ref{lem:rankprojection} all these points lie over $FK_H$, of degree at most $B[K_H:K]$. Moreover
\[
          \lambda(w'_\nu)\le |a|(1+C_H)\lambda(w_\nu),
          \qquad |a|=p^{\deg_t a}.
\]

Lift $\pi z,\pi u$ to $h_z,h_u$ in $H$. Then $z-h_z\in\mathcal D'$ by clearing a denominator for $z$ and applying $\Psi_a$ to kill the difference of lifts. Conversely $\mathcal D'\subseteq\mathcal D+H$. Indeed each $w'_\nu$ belongs to that sum. Each nonzero action is surjective on both summands, and every torsion point belongs to $\mathcal D$. Thus all inverse images of elements of the sum still lie in it.

Now $x-h_z-h_u$ is within $\lambda$-distance $(1+C_H)\epsilon$ of $z-h_z\in\mathcal D'$ and lies in
\[
                 X'=\{w\in\ker\pi:w+H\subset X\}.
\]
The equations for $X'$ have degrees at most $d$ over $K'$ enlarged by a fixed field of definition of $H$. Indeed expand each equation at $w+h$ in a basis of the restrictions to $H$ of monomials in $h$ of degree at most $d$. Apply induction on the smaller ambient space with degree bounds $B[K_H:K]$ and $b[K_H:K]$ and with constants $c_H',C_H'$. Put $S=1+\sum_\nu\lambda(w_\nu)$ and $L_H=|a|(1+C_H)$, so $1+\sum_\nu\lambda(w'_\nu)\le L_H S$. It suffices to take
\[
         c_0\le c_H'/(1+C_H),\qquad C_0\ge C_H'L_H .
\]
Then $(1+C_H)\epsilon$ is at most the inductive radius with the same exponent $R$, and $x-h_z-h_u\in\overline{X'\cap\mathcal D'}$. The zero-dimensional ambient space requires no restriction on the radius. For each $w\in X'\cap\mathcal D'$, the coset $w+H$ lies in $X$ and contains a point of $\mathcal D$ since $w\in\mathcal D+H$. Its $\mathcal D$-points are dense by density of torsion in $H$. Taking closures and adding $H$ now puts $x$ in $\overline{X\cap\mathcal D}$. Take the indicated restrictions simultaneously for the finitely many directions, together with $c_0\le\min(1,\delta_0/3,c_1)$ and $C_0\ge\max(1,C_1)$ from the first case. The reverse inclusion is immediate, and the description of the closure follows from Theorem~\ref{thm:rankuniform} and density of torsion in each direction.
\end{proof}

\subsection{The number of cosets near a division group}
\begin{corollary}\label{cor:thickrank}
Fix $K$, the tuple, $d$ and $B$ as in Theorem~\ref{thm:rankuniform}. For each division hull $\mathcal D(w)$ of that theorem there is $\epsilon>0$ such that, for every $X$ of defining degrees at most $d$ with arbitrary coefficients, the trace
\[
                  X\cap(\mathcal D(w)+B_\epsilon)
\]
is covered by at most $C^{1+R}$ translates of connected reduced $\Psi$-stable groups contained in $X$. The translates may be based at points of the trace. The constant $C$ and the finite list of possible directions are independent of $R$ and $w$. We may take
\[
  \epsilon=c_2\big(C_2(1+\textstyle\sum_\nu\lambda(w_\nu))\big)^{-m_d R},
       \qquad m_d=1+\binom{g+d}{d},
\]
with fixed $c_2,C_2>0$. If the equations have field of definition of bounded degree over $K$, then after decreasing $\epsilon$ in terms of this degree bound, the translates may be based at points of $\mathcal D(w)$.
\end{corollary}
\begin{proof}
The bounded-degree assertion is Theorem~\ref{thm:thick}.

For arbitrary coefficients apply this bounded-degree conclusion to the fixed rank loci of Section~\ref{sec:uniform}, defined over $\mathbb F_p$, using $\mathcal D(w)^{l+1}$ with $(l+1)R$ spanning points. Choose $\epsilon$ so that $(l+1)\epsilon$ lies below the resulting threshold for every possible basis length $l$. A monomial basis tuple from the stated trace together with any further point then lies in the corresponding covered set. Take fibers at the basis tuple, split into connected components and rebase each occupied component at a trace point. The finite list, exponential bound and displayed choice of radius follow since $l+1\le m_d$ and the sum of the heights of the repeated spanning points increases by a factor of $l+1$.
\end{proof}

\begin{example}[Sharpness of the exponent for every rank]
Even in one coordinate the exponent $R$ in Theorem~\ref{thm:thick} is necessary for each fixed $R\ge1$. Take $K=\mathbb F_p(t)$, $A=A_0$, $s_1=0$ and $\Phi(X)=tX+X^p$. Choose distinct monic irreducible polynomials $f_0,\ldots,f_R$ and put $v_i=1/f_i$. These are independent modulo torsion over $\mathbb F_p(t)$ for the module action. Indeed after clearing denominators any nonzero polynomial multiple of $v_i$ still has a pole at $f_i$, where the other inputs and their multiples are integral. This also excludes torsion, by applying an annihilator.

For each $n\ge1$ put $w_i=\Phi^n(v_{i-1})+v_i$ for $1\le i\le R$. Modulo torsion the $w_i$ are independent and their span omits $v_0$, by comparing the coefficients of $v_R,v_{R-1},\ldots,v_1$ in that order. Their division hull thus omits $v_0$, but modulo torsion it contains
\[
       \sum_{i=1}^R(-1)^{i-1}t^{-ni}w_i
                =v_0+(-1)^{R-1}t^{-nR}v_R .
\]
Thus $v_0$ lies at distance at most $p^{-nR}\lambda(v_R)$ from this hull, whereas $1+\sum_i\lambda(w_i)\asymp_R p^n$ by subadditivity in both directions. For any exponent $\alpha<R$ and any fixed positive constants, a radius proportional to $(1+\sum_i\lambda(w_i))^{-\alpha}$ eventually exceeds this distance bound. For the fixed variety $X=\{v_0\}$ the neighbourhood trace would then be nonempty while the exact division trace is empty. This proves sharpness for the equality of closures.
\end{example}

\section{Products of tensor powers of the Carlitz module}\label{sec:tensor}
Let $q=p^c$, $A=\mathbb F_q[T]$, and let $\theta\in\Omega$ be transcendental over $\mathbb F_q$. Write $F=\tau^c$ for $q$-power Frobenius. For $d\ge1$ let $C_d$ denote the $d$th tensor power of the Carlitz module \cite{AT}. Its operator for $T$ on $\mathbb G_a^d$ is
\[
  L_d=\theta I+\Pi_d,\qquad
  \Pi_d(x_1,\ldots,x_d)=(x_2,\ldots,x_d,x_1^q).
\]
Use $a(L_d)$ for the action of $a\in A$. Put $P_d=p^{v_p(d)}$.

\begin{primary}\label{thm:tensor}
Take any finite product of the $C_d$, with repetitions. Let $\Gamma$ be an additive subgroup whose projection on each block is contained in a finite-rank $A$-module for that block. For any closed subvariety $X$ the intersection $X\cap\Gamma$ is a finite union of
\[
       x+(H\cap\Gamma),\qquad x\in\Gamma,\quad x+H\subseteq X,
\]
where $H$ is a connected reduced additive subgroup stable under all the simultaneous operators
\[
                 \big((a(T)^{P_d})(L_d)\big)_d,\qquad a\in A .
\]
The power here raises the coefficients as well as $T$. For a fixed product and $\Gamma$, a bound on the degrees of the defining equations of $X$ gives a uniform bound on the number of cosets and a finite list of possible directions. When every $d$ is prime to $p$, the action is the ordinary diagonal $A$-action.
\end{primary}

The restriction of scalars matters even for one block. For $q=2$ the line $0\times\mathbb G_a$ in $C_2$ contains infinitely many torsion points and is stable under $L_2^2$ but fails to be stable under $L_2$ \cite[Proposition~2.5]{De}. We first reduce to tensor exponents prime to $p$. Two uses of the Carlitz character then play different roles. At infinity it separates the distinct exponents in a relation of small height. At finite places it controls torsion in translates of a fixed variety.

\subsection{Polynomial rows and restriction of scalars}
Over a perfect field $k$ containing the data, identify the rows $k[F]^{1\times d}$ with $k[T]$ by sending the first coordinate row to $1$, right composition by $L_d$ to multiplication by $T$, and left multiplication by $F$ to
\[
                      f\longmapsto (T-\theta)^d f^{(q)}.
\]
Here the superscript acts only on coefficients. Indeed the $i$th coordinate row corresponds to $(T-\theta)^{i-1}$ by the first $d-1$ rows of $L_d$, and the last row gives the displayed rule on $1$. The images of $F^m$ times these rows are monic of the distinct degrees $dm+i-1$, which exhaust the nonnegative integers. This proves bijectivity. Every nonzero $a(L_d)$ is a finite separable surjection. The quotient of the row module by rows composed with $a(L_d)$ has dimension $\deg a$ over $k$, so the classes of the $F^m$ multiples of any coordinate row are linearly dependent over $k$. Normalizing the highest coefficient gives a monic equation for that coordinate over the algebra of the outputs. This proves finiteness and then surjectivity by dimension. The linear part is triangular with diagonal $a(\theta)\ne0$.

Write $d=Pe$ with $P=P_d$. In the variable $S=T^P$, the direct summands $T^j k[S]$, $0\le j<P$, have the rule $F:f\mapsto(S-\theta^P)^e f^{(q)}$. The rows $T^j(S-\theta^P)^i$, $0\le i<e$, give an invertible linear change of coordinates by their distinct degrees below $d$. Thus restriction to $S$ gives $P$ copies of $C_e$ at $\theta^P$. If $a=\sum_i c_iT^i$, the action of $a^P$ on these copies is given by $\sum_i c_i^P S^i$. Taking the unique $P$th root of each coordinate carries it to the action of $a$ on the copies at $\theta$. This bijection preserves addition and the Zariski topology. Its inverse is a finite polynomial map of degree bounded in terms of $d$. Thus equations of bounded degree pull back to equations of bounded degree on the new coordinates. Images of closed connected subgroups under the inverse map are taken with their reduced structure. Finite rank persists on restriction since $A$ is finite over $\mathbb F_q[S]$, and a denominator can be replaced by its $P$th power. Hence it suffices to treat products with $p\nmid d$ throughout.

In this normalized product call a direction split if, independently on each set of $g_d$ identical blocks, it is carried by a matrix in $\mathrm{GL}_{g_d}(A)$ to a product of whole blocks and zeros. All such matrices act by polynomial automorphisms. By Smith normal form and finiteness of the nonzero scalar maps, the reduced identity component of a kernel of matrices over $A$ acting separately on equal blocks is split. In diagonal form the free variables give whole blocks, and the remaining variables lie in finite kernels. The images of such matrices are split as well. This includes sums of split directions and the connected directions in fibers of split cosets over whole blocks. We prove the normalized assertion with split directions.

\subsection{The geometric action at infinity}
Work over a finitely generated field $K$ containing $\mathbb F_q$, $\theta$ and the specified finite data. In the ordinary commutative variable $T$, choose $\omega\in 1+T^{-1}K^{\rm sep}[[T^{-1}]]$ satisfying
\[
                  \omega^{(q)}=(1-\theta/T)\omega .
\]
For a geometric automorphism $\sigma$ over $K$, the ratio $u=\sigma(\omega)/\omega$ is fixed by coefficient Frobenius. Thus $\sigma\mapsto u$ is a character into $1+T^{-1}\mathbb F_q[[T^{-1}]]$. Its image contains all sufficiently deep principal units, also after any fixed finite extension of $K$. We give a direct proof.

Write $\omega=\sum_{m\ge0}z_mT^{-m}$ with $z_0=1$. For $m\ge1$, at infinity over $\overline{\mathbb F}_q(\theta)$, normalized by $v(\theta)=-1$, the recursion $z_m^q-z_m=-\theta z_{m-1}$ gives $v(z_m)=-(1+q+\cdots+q^{m-1})/q^m$. Thus the first $m$ coefficients generate a field of degree at least $q^m$ by ramification (the numerator is prime to $p$) and at most $q^m$ by the recursion. The recursion is separable. The $q^m$ distinct conjugate solutions, divided by the original series modulo $T^{-m-1}$, are principal units with coefficients in $\mathbb F_q$. Counting gives all such units, and compactness gives the full image in the inverse limit. Over $K\overline{\mathbb F}_q$ the image remains open because the relative algebraic closure of $\overline{\mathbb F}_q(\theta)$ in that finitely generated extension is finite. The same argument applies to any finite extension of $K$.

To construct the conjugating matrices we use a different encoding from that for polynomial rows. Encode a skew series row $(\sum_k a_{jk}F^k)_{1\le j\le d}$ by $\sum_{j,k}a_{jk}T^{dk+j-1}$. Right multiplication by $\Pi_d$ now acts by $T$, and left multiplication by $F$ acts by $T^d$ times coefficient Frobenius. Define $Z_d$ by the encoded rows
\[
                     (T-\theta)^{i-1}\omega^d,\qquad 1\le i\le d.
\]
Its degree in $F$ is zero with invertible lower triangular constant matrix. The displayed equation for $\omega$ gives
\[
       L_d Z_d=Z_d\Pi_d,\qquad
       L_d^d Z_d= Z_d F I,\qquad
       \sigma(Z_d) Z_d^{-1}=u(L_d)^d .
\]
Indeed the first identity follows row by row, with last step $T^d(\omega^d)^{(q)}=(T-\theta)^d\omega^d$. Multiplication of encoded rows by $u^d$ corresponds to right multiplication by $u(\Pi_d)^d$, giving the third identity. More explicitly, with $\mathbf L$ as in Section~\ref{sec:global}, the identity $\Pi_d^d=FI$ gives a well-defined unital field embedding
\[
   \mathbb F_q((T^{-1}))\longrightarrow \operatorname{Mat}_d(\mathbf L),
   \qquad f\longmapsto f(L_d)=Z_d f(\Pi_d)Z_d^{-1}.
\]
Indeed powers of $\Pi_d^{-1}$ tend to zero in the inverse Frobenius topology and $\mathbb F_q$ commutes with $\Pi_d$ and $Z_d$. In particular, every nonzero $f$ gives an invertible matrix.

\subsection{A relation on whole blocks}
\begin{lemma}\label{lem:tensorrow}
Use the fields, scales and completed metric space of Section~\ref{sec:global}. For each block $C_d$ indexed by $1\le j\le g_d$ let $x_{d,j}$ be represented by a sequence in a fixed finitely generated $A$-module in $K^d$. Suppose all scalar coordinates of the tuple $x$ have finite normalized height. If they are algebraically dependent over $K^*\cap\mathbf F_0$, then for some $d$ there are $a_j\in A$, not all zero, with
\begin{equation}\label{eq:tensorrow}
                      \sum_{j=1}^{g_d} a_j(L_d)[x_{d,j}]=0 .
\end{equation}
\end{lemma}
\begin{proof}

By truncating the conjugating matrices we first obtain a nonzero row $Q$ over $\mathbf F_0[\tau]$ with
\[
                Q(D_u-I)[x]=0,\qquad
                D_u=\operatorname{diag}\big(u(L_d)^d\big)
\]
for every sufficiently deep principal unit $u$. We detail the changes needed in Lemmas~\ref{lem:drtail}--\ref{lem:drstabilizer}. Use the height $h_{\max}$ obtained by taking the maximum positive pole order over the coordinates at each divisor. For fixed $k$ write
\[
   (L_d^d)^k=Z_d(F^k I)Z_d^{-1}=\sum_{i=0}^k A_i F^i .
\]
The leading matrix $A_k$ is invertible since the constant matrix of $Z_d$ is invertible. Hence
\[
          h_{\max}((L_d^d)^k y)=q^k h_{\max}(y)+O_{d,k}(1).
\]
At a sufficiently large pole, $A_k^{-1}$ bounds the norm of the leading vector from below, and lower terms have strictly smaller norm. At all but finitely many divisors all the $A_i$ and $A_k^{-1}$ are integral, so the formula there is exact even at small poles.

In each block write the $n$th input as $(L_d^d)^{k_n}y_n+r_n$, using representatives modulo $T^{dk_n}$ in the given module. The quotient is finite for fixed $k_n$. As in Lemma~\ref{lem:drtail}, let $k_n\to\infty$ so slowly that the heights of the representatives, the sum of all coefficient heights of the iterates, and the height errors above are $o(M_n)$ simultaneously. Thus $q^{k_n}h_{\max}(y_n)/M_n$ has finite ultralimit.

Write $Z_d=\sum_{j\ge0}Z_{-j}F^{-j}$ and $Z_d^{-1}=\sum_{a\ge0}B_{-a}F^{-a}$. By triangular inversion $B_{-a}^{(q^a)}$ has entries in $K^{\rm sep}$. Set $Y=(y_n^{(q^{k_n})})_n$ and $C_a=(B_{-a}^{(q^{k_n})})_n$, further slowing $k_n$ to give $H=0$ for every entry of each fixed $C_a$. For fixed $a,j$ the entries of $C_a^{(q^{-j})}$ belong to $C_*$, since eventually they are $q^{k_n-a-j}$th powers of separable elements. The analogous assertion holds for $Y$ and its fixed inverse powers. Consider the block truncation
\[
             u_{d,j_0,N}=\sum_{a+j\le N} Z_{-j}
                    \big(C_a Y^{(q^{-a})}\big)^{(q^{-j})}
\]
for block $(d,j_0)$. For $k_n\ge N$ this collects exactly the top $N+1$ terms of the iterate evaluated at $y_n$, by grouping pairs with the same $a+j$. In particular the truncation lies in $(K^*)^d$. The remaining terms have normalized heights $O(\sum_{\ell>N}q^{-\ell})=O(q^{-N})$ by the coefficient bounds. Their poles and those of the representatives lie among the poles of the module generators and $\theta$.

On $L=K^{\rm sep} C_*$ use the geometric action fixing $C_*$ pointwise. In the completed space the classes of the conjugate truncations tend to
\[
        \sigma(Z_d)\sum_{a\ge0}C_a F^{-a}[Y].
\]
Indeed the double series converges absolutely, with the contribution of each pair bounded by a fixed multiple of $q^{-a-j}$. For $\sigma=1$ the limit equals $[x_{d,j_0}]$, so $\sum_{a\ge0}C_a F^{-a}[Y]=Z_d^{-1}[x_{d,j_0}]$. Thus the limit for the full tuple is $D_u[x]$.

The list of diagonal elements of $K^{\rm sep}$ used for the truncation consists of all entries of the $Z_{-j}$ through order $N$ in all blocks. It has length $O(N+1)$. For the space of equations of total degree at most $D$ used in Lemma~\ref{lem:drsmallmatrix}, products of at most $D$ such entries require only $O((N+1)^D)$ columns. The same derivative and determinant bounds give $O((N+1)^{3D}q^{-N})$ for the heights of the conjugate echelon coordinates. The proper translation stabilizer therefore has equations over $\mathbf F_0$, and the proof of Lemma~\ref{lem:drstabilizer} gives the asserted identity for an additive polynomial vanishing on it. A nonzero such polynomial exists by the least-degree argument in the proof of Proposition~\ref{prop:drglobal}. We fix a finite extension containing the diagonal coefficients of a basis of the original equation space before choosing the depth of the units.

\tagline{Separating exponents}
Let $U$ be the left $\mathbf L$-span of the rows $Q(D_u-I)$. It annihilates $[x]$ and is stable on the right by every $D_u$, since $(D_u-I)D_v=(D_{uv}-I)-(D_v-I)$. For $u=1+T^{-m}$ with $m$ large, $D_u-I$ is invertible, since in each block its first term in the series in $L_d^{-m}$ is $dL_d^{-m}$ and $p\nmid d$. Its restriction to $U$ is therefore bijective by dimension, and $Q(D_u-I)\in U$ implies $Q\in U$.

We show that projection onto each set of equal blocks preserves $U$. Fix $\ell>1$ prime to $p$. For $p\nmid d$ put
\[
 R_d(X,Y)=\operatorname{Res}_W\big((1+W)^d-X,(1+W^\ell)^d-Y\big).
\]
For any $p\nmid e$, the value $R_d((1+z)^e,(1+z^\ell)^e)$ vanishes identically precisely for $d=e$. In fact a common root must be $W=\zeta(1+z)^{e/d}-1$, with $\zeta^d=1$, by simple-root lifting at zero. If $\zeta\ne1$, the constant term in the second equation forces $1+(\zeta-1)^\ell\ne0$. Its left side then has nonzero linear term since $\ell,d,e$ are prime to $p$, whereas the right side has none. Thus $\zeta=1$. For $f(z)=(1+z)^{e/d}-1$ the second equation now forces $f(z)^\ell=f(z^\ell)$ by uniqueness of the principal root. A first nonlinear term of degree $k$ would contribute a nonzero term of degree $\ell+k-1<\ell k$ on the left, impossible. Hence $f$ is linear and comparison of polynomial degrees in $(1+f)^d=(1+z)^e$ gives $d=e$.

Evaluate these resultants on the commuting matrices $D_{1+T^{-m}},D_{1+T^{-m\ell}}$ and multiply those indexed by all sizes other than the chosen one. This operator is zero on every other size and invertible on the chosen size. Indeed on the summand of size $e$ we have substituted $z=L_e^{-m}$ in the preceding identity, and nonzero series give invertible matrices by the field embedding. Call this product $B$. Its coefficients as a polynomial in the two matrices lie in $\mathbb F_p$, so it preserves $U$. It sends $U$ into the intersection with the chosen summand and is bijective there by dimension. For every $v\in U$, the projection of $v$ is the unique row in that summand with image $vB$. Hence it belongs to $U$. Choose a nonzero projection $Q_d$ of $Q$. On this summand the $d$th powers of deep units include $1+T^{-m}$ for all large $m$, by simple-root lifting. Subtracting the identity gives right stability by $L_d^{-m}$ on the intersection. The restriction is injective and hence bijective. Using consecutive $m$ now gives right stability by $L_d$ itself on all copies. Consequently $Q_d L_d^m[x_d]=0$ for every $m\ge0$, with blockwise notation.

\tagline{Recovering a polynomial row}
Put $k=\mathbf F_0$. The polynomial rows $R$ over $k[\tau]$ for which $R L_d^m[x_d]=0$ for all $m\ge0$ form a nonzero $k[T]$-submodule $N$, stable under left $\tau$. In the polynomial row description above, the full module is
\[
           \bigoplus_{b=0}^{c-1} k[T]^{g_d},
       \qquad F:f_b\longmapsto (T-\theta^{p^b})^d f_b^{(q)} .
\]
Indeed use the rows $\tau^b$ times the first coordinate rows as generators, with $T$ acting on the right. Over $k(T)$ the span of $N$ is carried onto itself by this semilinear bijection, by dimension. Comparing its normalized echelon rows with their images, an entry $h\ne0$ from pivot group $b$ to group $a$ satisfies
\[
             h=(T-\theta^{p^a})^d(T-\theta^{p^b})^{-d}h^{(q)} .
\]
For $a\ne b$ this is impossible by summing orders on the infinite orbit $\{\theta^{p^{a+cn}}:n\in\mathbb Z\}$, where the orders of $h$ and $h^{(q)}$ have the same sum, while the two displayed linear factors lie in disjoint orbits. Thus each echelon row is supported in one group. There $h=h^{(q)}$, so the entries belong to $\mathbb F_q(T)$ by uniqueness of the reduced fraction with monic denominator. Clearing rational denominators gives a nonzero $w$ in one group over $A$ with $f(T)w\in N$ for some nonzero $f\in k[T]$. Every $F^j w$ is a polynomial multiple of $w$, so their images modulo $N$ span a finite-dimensional $k$-space. A nonzero element of $k[F]$ therefore sends $w$ into $N$. Applying this relation to each $L_d^m[x_d]$ and cancelling the nonzero operator in $\mathbf L$ gives $w\in N$ itself. Removing the initial $\tau^b$ simply takes inverse $p^b$ powers of its coefficients in $\mathbb F_q$. This gives the first coordinate of \eqref{eq:tensorrow} and of all its $L_d$-shifts. The first $d$ shifts recover every coordinate by the triangular row basis.
\end{proof}

\subsection{Finitely generated intersections}
We show first that an irreducible $X$ with dense intersection with a product of finitely generated block modules is a translate of a split direction. This suffices for arbitrary closed sets by taking the irreducible components of the closure of the intersection. We argue by induction on dimension, the case of a point being immediate.

Include the generators and defining equations in $K$. Choose a sequence in the intersection eventually avoiding every proper closed subset of $X$ over $\overline K$, as in Theorem~\ref{thm:drglobal}. In positive dimension the maximum coordinate heights tend to infinity by fixed pole support. Use these as scales. Whenever the scalar coordinates of the remaining blocks are dependent over $K^*\cap\mathbf F_0$, apply Lemma~\ref{lem:tensorrow}. Divide the resulting row by its gcd, which acts invertibly on the completed space by the field embedding above. The primitive row extends to a unimodular matrix over $A$. Apply that change among the remaining equal blocks, set the resulting block of normalized height zero aside and enlarge the block modules to contain the transformed projections. They are still finitely generated.

Write the transformed tuple as $(s,y)$, where $s$ collects the blocks set aside. At least one block remains in $y$, since the inverse changes are polynomial and the maximum normalized height of the original tuple is positive. The entries of $y$ are algebraically independent over $K^*\cap\mathbf F_0$. This field contains $K$ and the entries of $s$. Independence over $K(s)$ therefore gives independence over its algebraic extension $\overline K(s)$. In any equation of the transformed variety over $\overline K$, each coefficient of a monomial in $y$ thus vanishes at $s$. By genericity it vanishes on the whole closure of the projection to the first blocks. The transformed variety is therefore this closure times the remaining whole blocks. The closure has smaller dimension and dense intersection with the projected product. Induction and inversion of the unimodular changes prove the assertion.

\subsection{The finite-place character}
Let $\mathcal T$ denote the product of the block torsion groups. The character on $C_d[b]$ is the $d$th power of the same Carlitz character for every block \cite[Proposition~1.11.1 and the following remark]{AT}. We recall how this follows from the row description. For a monic $b\in A$ of degree $n>0$ write $R=\Omega[T]/b$ and use the pairing
\[
              (w,f)\longmapsto [T^{n-1}](wf\bmod b).
\]
It is perfect because a nonzero representative of degree $j$ can be paired with $T^{n-1-j}$. Evaluation of polynomial rows on a point killed by $b(L_d)$ is a linear functional on $R$ commuting with $F$ in the sense of the row rule. Conversely any such functional is evaluation at the point given by its values on the coordinate rows, by compatibility with $F$. Writing the functional as $\ell_w(f)=[T^{n-1}](wf\bmod b)$, compatibility means $\ell_w((T-\theta)^d f^{(q)})=\ell_w(f)^q$ for all $f$. Thus the points identify $A$-linearly and Galois equivariantly with
\[
                   \{w\in R:w^{(q)}=(T-\theta)^d w\}.
\]
For $d=1$ there is a unit solution $w_1$. Indeed $C_1[b]$ is cyclic over $A/b$. For a prime power $\lambda^r$ this follows by counting the $q^{r\deg\lambda}$ distinct roots and excluding those killed by $\lambda^{r-1}$, and the general case follows by the Chinese remainder theorem. A generator corresponds to a unit, since the roots of $b$ at which it vanishes would form a Frobenius-stable set by the equation, and a whole prime factor $\lambda$ dividing its representative would give the smaller annihilator $b/\lambda$. Consequently all solutions are $w_1^d(A/b)$, by division and coefficient Frobenius. Therefore $\sigma(w_1)=\chi_b(\sigma)w_1$ gives $\sigma(w_1^d)=\chi_b(\sigma)^d w_1^d$.

For every $b$ the Carlitz character $\chi_b$ over $\mathbb F_q(\theta)$ is onto $(A/b)^\times$ \cite[Proposition~1.3.2]{AT}. These characters are compatible under reduction. Surjectivity at every composite level and compactness give a surjection onto
\[
                    \widehat A^\times=\prod_\lambda A_\lambda^\times,
\]
where $A_\lambda$ is the completion at the monic prime $\lambda$. Over any finitely generated $K$ containing $\mathbb F_q(\theta)$ the image is open, since the relative algebraic closure of $\mathbb F_q(\theta)$ in $K$ is finite. It thus contains the units congruent to $1$ modulo a fixed nonzero $b_0\in A$.

\subsection{Torsion by separating one prime}
Choose distinct primes $\lambda,\mu$ not dividing $b_0$. For either $\nu=\lambda,\mu$, choose $a=\nu^h$ with $h>0$ and $a\equiv1\bmod b_0$. There is a Galois element over $K$ whose character equals $a$ away from $\nu$ and $1$ at $\nu$. On the subgroup $\mathcal T^{(\nu)}$ of torsion prime to $\nu$ it acts by the polynomial map $D=(a(L_d)^d)_d$, where the exponent denotes composition. Its fixed points for each positive iterate on that subgroup are finite, since each $a^{dm}-1$ is nonzero. In particular torsion of globally bounded degree over $K$ is finite. Points of degree at most $B$ are fixed by the $B!$th power of every Galois element, and we may use $\nu=\lambda$ on the prime-to-$\lambda$ part and $\nu=\mu$ on the $\lambda$-primary part.

Suppose an irreducible $X$ has dense intersection with $\mathcal T^{(\nu)}$. It is defined over $\overline K$ by density. Take a positive power of the Galois element fixing a finite extension of $K$ over which $X$ is defined and replace $D$ by the same power. Then $D(X)\subseteq X$ by density. Since $D$ is finite, it maps $X$ onto itself.

Assume $\dim X>0$ and let $\eta$ be a generic point over $\overline K$. Its iterates are distinct. An equality $D^n(\eta)=D^m(\eta)$ for $n>m$ would hold throughout $X$, so on the prime-to-$\nu$ torsion in $X$ we could cancel the $m$th power of the Galois automorphism. This would leave only finitely many points. On the other hand, the orbit lies in the product of the cyclic block modules generated by the projections of $\eta$. The finitely generated result, applied over an algebraic closure of the function field, covers this orbit by finitely many split cosets contained in $X$ after base change. One has positive-dimensional direction $H$ and contains an iterate of $\eta$. That iterate is generic since $D$ is dominant. The direction $H$ is defined over $K$, so the closed condition $y+H\subseteq X$ holds throughout $X$. In split coordinates $X$ is the product of whole blocks and a smaller-dimensional variety with dense prime-to-$\nu$ torsion, since the coordinate changes are $A$-linear. Induction gives a translate of a split direction by a prime-to-$\nu$ torsion point.

\tagline{Uniformity for the trace}
The preceding assertion holds for every finite power of the product, with the same excluded prime $\nu$. It gives a uniform cover of the prime-to-$\nu$ torsion in varieties of bounded defining degree by the incidence argument of Section~\ref{sec:uniform}. More explicitly, let $V$ list the monomials up to the degree bound. For a nonempty trace choose points $z_1,\ldots,z_l$ of it whose vectors form a basis of the span of all its monomial vectors. For each possible $l$ apply the assertion to the components of the closure of the trace on the fixed locus
\[
                   \operatorname{rank}\big(V(z_1),\ldots,V(z_l),V(z)\big)\le l .
\]
Each resulting coset has fiber over the chosen tuple either empty or a translate of a fixed kernel, with finitely many components of split direction. These fibers lie inside $X$ since its equations are linear in $V$. The number and directions of their components are bounded by the fixed cosets, independently of $X$. In each component meeting the group choose a point of the trace as translator. This argument will also apply to unrestricted torsion and to the finite-rank case once the corresponding dense-intersection assertion is proved in all powers.

\tagline{All torsion}
For unrestricted torsion induct on the dimension of an irreducible $X$ with dense torsion, including its defining data in $K$ before choosing the primes. A positive-dimensional split direction stabilizing $X$ gives the same product induction. Otherwise use the uniform prime-to-$\mu$ cover for the translates $X-x$. For each listed positive-dimensional direction $H$ remove from $X$ the proper closed set $\{y:y+H\subseteq X\}$. The remaining dense open is defined over $K$. For a torsion point $x$ there, vary the Galois character only at $\lambda$, freely in $A_\lambda^\times$. Every resulting conjugate $y$ stays in that open and $y-x$ is $\lambda$-primary, hence belongs to the prime-to-$\mu$ trace of $X-x$. If $y-x$ were in a positive-dimensional member of direction $H$, then $y+H\subseteq X$, contrary to the choice of open set. Thus only singleton members of the cover occur. The orbit of the $\lambda$-primary part of $x$ under these units is therefore uniformly bounded. The $\lambda$-primary order is bounded as well. Indeed on a component of exact order $\lambda^r$ the orbit has size the cardinality of the $d$th powers in $(A/\lambda^r)^\times$, at least $|A/\lambda|^{r-1}$ since $p\nmid d$ and principal units form a $p$-group. Only finitely many primary parts are possible. By irreducibility, one of these primary parts occurs on a dense subset. Subtracting it reduces the assertion to prime-to-$\lambda$ torsion. This proves the torsion result and its uniform cover by the incidence argument.

\subsection{Division points}
For each block choose a finitely generated module whose division hull contains the indicated projection. Write $\mathcal D$ for the product of these hulls. One may use lifts of a basis of the rational span as generators, since any torsion error is killed by a further denominator. We show by induction that an irreducible $X$ with dense intersection with $\mathcal D$ is a translate of a split direction. Include all defining data and generators in $K$. Points of $\mathcal D$ are separable over $K$ by the linear part computation. If a positive-dimensional split direction stabilizes $X$, pass to split coordinates and project off those whole blocks. The projected group is contained in a product of finite-rank block modules, so induction on dimension applies. Otherwise, use the finite list of directions in the uniform torsion cover of all translates $X-x$. For each positive-dimensional direction $H$ on that list, delete $\{y\in X:y+H\subseteq X\}$. This gives a dense open defined over $K$. For each remaining $x\in X\cap\mathcal D$, every $K$-conjugate $y$ stays in that open. A common denominator carries $x$ to a rational point of the product of the given modules, so $y-x$ is torsion. The singleton argument bounds $[K(x):K]$ uniformly. Thus $[K(y-x):K]\le [K(x):K]^2$ is bounded. The finiteness of torsion of bounded degree gives a common nonzero $b\in A$ killing all such differences. It follows that $b(L_d)x_d$ is rational over $K$ in each block.

\tagline{Rational height descent} In a fixed block let $M$ be the intersection of its division hull with $K^d$. All coordinates have poles in a fixed finite set containing those of the generators and $\theta$. At any other prime divisor, measuring the pole order by the maximum over coordinates, $L_d$ preserves integrality and $L_d^d$ multiplies every positive pole order by $q$. The latter follows by expanding the $d$ factors. The coefficient of $F$ is lower triangular with diagonal $1$, since a path with one wrap and fewer than $d$ shifts ends in a strictly smaller column, and two wraps require more than $d$ shifts. Thus a point with a pole has strictly increasing pole order along the powers of $L_d^d$. A denominator can be replaced by a nonzero multiple in $\mathbb F_q[T^d]$ (by finite integral extension), so such a pole cannot disappear. At the remaining places leading-term dominance gives
\[
                   H_0(L_d^d x)\ge qH_0(x)-O(1)
\]
for the maximum $H_0$ of zero and the pole orders at those places. Bounded sets are finite by projectivity over a finite field. Torsion in $M$ is finite by the bounded-degree assertion above.

Put $U=T^d$. The torsion-free quotient of $M$ by its torsion has finite rank over $\mathbb F_q[U]$ since $A$ is finite over this ring. In that quotient any lifts of a family independent modulo $U$ are independent over $\mathbb F_q(U)$. Indeed clear denominators in a relation, cancel the common $U$-power using torsion-freeness and reduce modulo $U$. The torsion-free quotient modulo $U$ is therefore finite. The map onto it from $M/L_d^d M$ has kernel equal to the image of the finite torsion subgroup, so $M/L_d^d M$ is finite. Take finitely many representatives $r$ and write $x=r+L_d^d y$. The pole inequality gives $H_0(y)\le (H_0(x)+O(1))/q$, with a uniform constant, so descent to a bounded set proves finite generation. Finally the preimage of $M$ by $b(L_d)$ is finitely generated by lifting generators and adjoining the finite kernel.

The dense open trace therefore lies in a product of finitely generated modules. The finitely generated assertion finishes the induction. For any closed $X$ take the components of the closure of the trace and choose a point of the trace as translator in each. Restricting back to $\Gamma$ preserves the coset description. Applying the incidence argument to the powers of $\Gamma$ gives the asserted uniformity, and the initial changes of coordinates recover the stated actions. This proves Theorem~\ref{thm:tensor}.\hfill$\square$

\clearpage\phantomsection\pdfbookmark[1]{References}{biblist}

\clearpage
\appendix
\section{Formal proof of Theorem 1}\label{sec:lean}
\noindent
Theorem~\ref{thm:mainfull} has a Lean proof with no arithmetic theorem
as an additional hypothesis. Its two entry points are in
\code{Dynamics/CoreFinal.lean}, in the namespace \code{Dynamics.Denis}.
The proof establishes the required torsion statement. At infinity it uses
a commutant calculation in place of the open image theorem. We describe
these two steps below. Appendix~\ref{sec:external} compares this argument
with the use of the literature in the main text.

\tagline{Input}
Let $A$ be a commutative ring and let $\Omega$ be algebraically closed
of characteristic $p$. For \code{denis\_mordell\_lang\_reduced}, give
a family of additive polynomials satisfying the addition, composition
and unit laws. Each nonzero scalar must have nonzero linear coefficient,
and at least one polynomial must be nonlinear. The linear coefficients
recover the embedding of $A$ into $\Omega$. A family of multivariate
polynomials specifies $X$ by its common zeros.

The version \code{denis\_mordell\_lang} takes a unital ring homomorphism
$A\to\Omega[\tau]$, $\tau c=c^p\tau$, with injective constant coefficient
map and at least one image of positive $\tau$-degree. It accepts a
Zariski-closed set directly. Lean derives the domain property, constructs
the module action and chooses a parameter $t$. The image of $A$ lies in
the polynomial centralizer of $\phi_t$, which gives finiteness over
$\mathbb F_p[t]$.

\tagline{Output}
For any finite nonempty set of coordinates the rank hypothesis is finite
dimension of $\operatorname{Frac}(A)\otimes_A\Gamma$ over
$\operatorname{Frac}(A)$. Both versions give a finite set of pairs
$(\gamma,H)$ with $\gamma\in\Gamma$, $H$ a Zariski-closed connected
$A$-submodule, and $\gamma+H\subseteq X$. They prove the asserted
equality of $X\cap\Gamma$ with the union of the $\gamma+(H\cap\Gamma)$.
The first version also gives a reduced coordinate ring with no
nontrivial idempotents for each direction. Its equations define a subgroup
stable under the scalar polynomials over every commutative $\Omega$-algebra.
The whole translate satisfies the equations of $X$ over each such algebra.

\tagline{Checking the hypotheses}
See \code{Manuscript.theorem\_one} in
\code{Paper.lean}. Its statement uses no project definitions.
It takes an additive subgroup stable under the displayed polynomials
and a finite list $v_1,\ldots,v_n$ in it such that, for every
$x\in\Gamma$, some $a\ne0$ and $b_1,\ldots,b_n$ in $A$ satisfy
$\phi_a(x)=\sum_{j=1}^n\phi_{b_j}(v_j)$. The proof derives finite tensor
rank. It expresses closedness by the vanishing ideal and connectedness
by the idempotent criterion above.

\tagline{Scope and reproduction}
The check covers powers of one module, including arbitrary ambient
transcendence degree. It excludes the mixed, quantitative and tensor-power
extensions. From the project root, run \code{lake update},
\code{lake exe cache get} and \code{lake env python3 verify.py} with Lean
and Mathlib 4.19.0. The script compiles \code{Paper.lean} separately,
audits dependencies and replays the proof library in the kernel
(569 modules and 4,354 theorems). The only axioms
reported for either theorem are \code{propext}, \code{Classical.choice}
and \code{Quot.sound}.

\tagline{Identifying the source files}
The planned repository for the formalization of Theorem~\ref{thm:mainfull} is
\begin{center}
\url{https://github.com/thomasrcoverdale-debug/Drinfeld-Mordell-Lang}
\end{center}
\noindent To identify the exact 575 Lean source files for this version independently of changes to the repository, run the following commands in Bash at the project root with GNU coreutils.
\begin{quote}\small
\verb|export LC_ALL=C|\\
\verb+sha256sum *.lean Dynamics/*.lean | sha256sum+
\end{quote}
The SHA-256 digest of this list of checksums is
\begin{center}\small\ttfamily
8889617dfd64f37395c1b17e347e3913febe4374fdb6b6ddd7b5be35e1b38780
\end{center}
\clearpage
\subsection*{The geometric commutant at infinity}
Write $\theta=\phi_t$ and $r=\deg_\tau\theta>0$. Work over a finitely
generated field $K$ of definition with $t$ transcendental, and put
$\mathcal L=\overline K((\tau^{-1}))$ with
$\|x\|=p^{\deg_\tau x}$ for $x\ne0$. For a degree-zero solution
$\theta Z=Z\tau^r$ with coefficients in $\Ksep$, let $G$ consist of the
geometric automorphisms fixing a prescribed finite subset of $\Ksep$.
Put $h_\sigma=\sigma(Z)Z^{-1}$ and
$C=\operatorname{Cent}_{\mathcal L}\{h_\sigma:\sigma\in G\}$.
The statement proved in \code{Ground.commutant\_proved} is
\[
                c\in C\quad\Longrightarrow\quad c\theta=\theta c .
\]
Each $h_\sigma$ commutes with $\theta$, so $\theta\in C$. The assertion
must hold after every finite restriction on $G$.

\tagline{Descent}
The valuations of the conjugator coefficients give unbounded geometric
orbit sizes for the normalized coefficients (\code{Ground.Ram.unbounded\_orbits}).
In particular some $\sigma\in G$ fixes the leading coefficient of $Z$
and moves $Z$. Thus $u=Z^{-1}(h_\sigma-1)Z$ is nonzero, has norm less
than one and commutes with $\tau^r$. If $c\in C$ has norm at most one,
then $V=Z^{-1}cZ$ commutes with $u$. Every coefficient of $V$ is algebraic
over the prime field. Indeed, choose a power of the $p^r$-Frobenius fixing all preceding coefficients. Differences of
the resulting conjugates commute with $u$. Comparing their first possible
nonzero term with the leading term of $u$ gives only finitely many choices
for that coefficient. Repetition proves the assertion inductively.
No common period for the infinite series is required.

\tagline{Bounding the coefficients}
Conjugate by a scalar and take the maximal common coefficientwise
Frobenius root in the separable closure. Enlarge the base finitely to
include the new coefficients and prescribed fixed elements. Reusing the
letters $K,\theta,t$ for these data, we have
$\theta=\tau^r+\sum_{j<r}a_j\tau^j$ with $a_0=t$ and some $a_m\notin K^p$.
The new $t$ may be a Frobenius root of the original parameter.
In this normalized setting the right expansions for $\|c\|\le1$ are
\[
   \tau^k c=\sum_{n\ge0}\left(\sum_{j<r} b_{n,k,j}(c)\tau^j\right)
                   \theta^{-n},\qquad 0\le k<r.
\]
For $y=\tau^k c$ the $n$th polynomial is
$[y\theta^n]_+-[y\theta^{n-1}]_+\theta$, where $[\,\cdot\,]_+$ takes
the polynomial part. For $c=\sum_i c_i\tau^{-i}$, the identity $cZ=ZV$ gives
$c_i^{p^i}\in\Ksep$. Since $G$ fixes $V$ and $c$ commutes with the
ratios, these powers belong to $K\Fpc$. Writing
$c\theta^n=\theta^nc'$ with $c'=\theta^{-n}c\theta^n$ in the same
unit ball now puts the polynomial parts, and hence the digits, in
$K\Fpc$. The conjugator recursion gives a pole bound linear in $n$,
uniform over this ball and all $K$-conjugates.
\clearpage
\subsection*{From bounded coefficients to commutation}
Multiplying the expansion by $\tau$ couples adjacent rows. The last
row uses $\theta c=(\theta c\theta^{-1})\theta$ and conjugation by
$\theta$ permutes the unit ball of $C$. The column indexed by $m$
involves a difference $x^p-a_m y^p$, where for $m=0$ the first term uses the next index. A first derivative nonzero on $a_m$ isolates $y^p$.
The pole order of $y^p$ is bounded by the largest pole order of a
conjugate of the difference above the chosen place plus a fixed loss.
The other columns bound the remaining entries. For $H_n$ take the
supremum of nonnegative pole orders at this place over $k,j$, the unit
ball of $C$ and all $K$-conjugates of the digits. Then
\[
                pH_n\le \max_{\ell\le n+1} H_\ell+O(1).
\]
Iteration against the linear bound gives a uniform bound. The proof
in \code{Graded.Companion.all\_digits} includes the conjugates and the
loss in taking derivatives.

\tagline{Evaluation}
Embed $\overline K$ in a complete valued field extending a place
with $|t|>1$, and put $s_n=t^{p^n}$. For the rows $y$ of degree less
than $r$, form $E_n(y)_j=\sum_{m\ge0}b_{m,j}(y)s_n^{-m}$ from the
right digits. The bound gives convergence and
$E_n(y)_j\to b_{0,j}(y)$. For higher degrees set
$E_n(y)=s_n^dE_n(y\theta^{-d})$, independently of sufficiently large
$d$ by the digit shift. Put $F_n(y)=E_n(y)v_n$.
Start with $v_0=e_0$ and set
\[
 v_{n+1,j}=v_{n,j-1}^{p}\quad(1\le j<r),\qquad
 (s_{n+1}-t)v_{n+1,0}=v_{n,r-1}^p+\sum_{1\le j<r} a_j v_{n+1,j}.
\]
These columns are nonzero. The recurrence gives
$F_n(y\theta)=s_nF_n(y)$, $F_0(\tau y)=0$ and
$F_{n+1}(\tau y)=F_n(y)^p$ on the relevant rows.

\tagline{Vanishing}
For $x=[\theta,c]$ all $F_n(\tau^i x)$ vanish for $0\le i<r$.
At $n=0$ we have $F_0(\theta c)=tF_0(c)=F_0(c\theta)$. At $n>0$ induction gives vanishing for $1\le i\le r$
and hence $F_n(\theta x)=tF_n(x)$. Put $d=p^n$. The map
$y\mapsto\theta^{-d}(c+y\theta)$ contracts the complete space $C$.
Its fixed point gives $x=\theta^d z-z\theta$ for $z=[\theta,y]$.
Each $\theta^j z$ is itself a commutator with $\theta$, so
$F_n(x)=(t^d-s_n)F_n(z)=0$.

If $x\ne0$, scale it into the unit ball using $x\theta^{-d}=[\theta,c\theta^{-d}]$. Multiply the
rows $\tau^i x$ by right powers of $\theta$ so their degrees, reordered,
are $0,\ldots,r-1$. As $n$ grows the evaluated matrices tend to a
triangular matrix with nonzero diagonal. Yet each kills $v_n$.
This contradiction proves the commutant assertion.

\clearpage
\subsection*{The row argument and the torsion step}
\tagline{The use of the commutant}
The geometric ratios are closed under multiplication and at least
one ratio differs from $1$. The formal proof
transfers the commutant test to the coefficient field of the height
construction. The finite-dimensional argument in \code{DrinfeldSpan.lean}
and \code{SpanMotion.lean} gives the following implication for a row $Q$
of operators and a tuple $w$ in the completed space.
\[
   Q(h_\sigma-1)w=0\quad(\sigma\in G)
       \quad\Longrightarrow\quad Q\theta^{-n}w=0\quad(n\ge0).
\]
Thus one can use the whole family of translated relations without
prescribing a separate Galois element for each inverse power.
The polynomial row argument now supplies the dependence needed in
Proposition~\ref{prop:drglobal}. In particular the finitely generated
case, \code{fg\_of\_commutant} applied to the result above, is available
before any torsion theorem is used.

\tagline{Two reductions}
Work first over $\mathbb F_p[T]$ and in finite transcendence degree.
The construction in \code{TraceSingle.lean} starts with a finite set
of coefficients to be fixed and a nonzero polynomial to be avoided.
Noether normalization with suitable inverses adjoined gives a good
reduction of characteristic $q$ coprime to this polynomial. Let $G_q$
fix the field of definition, the algebraic constants and all prime-to-$q$
torsion. A lift of a power of residue Frobenius gives a recurrence
modulo reduction. For torsion with bounded $G_q$-orbits, separability
and discreteness bound the positive valuations of nonzero errors away
from zero. Contraction under $\phi_q$ puts the errors in a fixed finite
torsion kernel.

For a closed irreducible set with dense points of this kind, an
ultrafilter on the points realizes a generic tuple in an extension.
A suitable power of the lifted automorphism preserves the equations.
The recurrence puts the iterates of the tuple in a finitely generated
module. The preceding case places two iterates in one coset. Descending
the direction gives periodicity modulo the largest scalar submodule of
the translation stabilizer. The recurrence for this period has nonzero
value at one, up to a nonzero scalar factor. Hence a single nonzero
scalar carries the whole set into that submodule
(\code{TraceExt.mod\_period}). Finite division gives the local coset
description.

For the first reduction, say at $r_1$, the product argument uniformly
bounds the number of cosets needed on any translate of the $G_{r_1}$-fixed
torsion, with finitely many possible nonzero directions. Choose a
second reduction at $q$ coprime to $r_1$ with $G_q$ preserving $X$
and those directions. For torsion $x$ and $\sigma\in G_q$ the difference
$\sigma x-x$ is killed by a power of $q$, so $G_{r_1}$ fixes it.
Outside the loci $x+H\subseteq X$ for the listed directions, the cover
therefore bounds the $G_q$-orbit. The second local result applies there.
Noetherian induction uses a coordinate slice in the stable case.
Passage to arbitrary ambient fields gives \code{torsion\_cosets}. The finite-rank argument then gives both entry points above.
\clearpage
\section{Construction of the arithmetic data}\label{sec:atlas}
\tagline{Fields and derivatives}
After the finite-transcendence-degree reduction, adjoin to the prime field
a transcendence basis, the finite set to be defined, and all coefficients of
$\Phi=\phi_t$. The resulting field $K$ is finitely generated and the
ambient field is an algebraic closure of $K$. Lean constructs a separating
transcendence basis and a finite $p$-basis $x_1,\ldots,x_d$. For every
$n$, the monomials $x^e$, $0\le e_i<p^n$, form a basis over $K^{p^n}$.
The same coordinates work over the separable closure.

Translate $x$ by formal variables in each such expansion, retaining
indices in the box $0\le e_i<p^n$. Changing $n$ preserves the common
coefficients because a $p^n$-th power contributes no nonconstant term
inside this box. This constructs compatible iterative Hasse derivatives
and proves the product rules, the splitting of multi-indices and
finiteness at each bounded order. Their simultaneous kernel on
$K^{\rm sep}$ is $\bigcap_n(K^{\rm sep})^{p^n}=\overline{\mathbb F}_p$.
Indeed, all these roots of a fixed element belong to one finite extension
of $K$ by separability. Northcott finiteness there forces repetition.
The reverse inclusion follows from perfection of finite fields.

\tagline{The places}
Over a rational function field the finite places come from irreducible
polynomials and infinity from total degree. A second polynomial chart
at infinity is obtained by exchanging the homogenizing coordinate with
one variable. In dimension zero there is no effective place at infinity.
The extension table records places with their embedding multiplicities.
The product formula, bounded sections, discrete value groups and
finiteness at bounded weight are proved for this table.

\tagline{Clearing a denominator upstairs}
Here is the finite-chart argument used in \code{Atlas.upstairs}.
Let $R$ be a polynomial chart of the rational field, $w$ an extension of
a place on that chart, and $x$ regular at $w$. Scale a polynomial
relation for $x$ by a coefficient of greatest absolute value and clear
the resulting denominators by a unit at the base place. Thus
$\sum_{i=0}^n a_i x^i=0$, with $a_i\in R$ and $a_j$ a unit at $w$ for some $j$.
Write
\[
 u_k=\sum_{i=k}^n a_i x^{i-k},\qquad
 u_0=u_{n+1}=0,\qquad u_k=a_k+xu_{k+1}.
\]
Each $u_k$ preserves the $R$-span of $1,x,\ldots,x^n$ under multiplication.
For $x^m u_k$ use the displayed sum if $m<k$ and subtract the terms
of index below $k$ from the relation multiplied by $x^{m-k}$ otherwise.
The determinant trick gives integrality of $u_k$, and the recurrence
gives integrality of $xu_k$. Since $a_j=u_j-xu_{j+1}$ is a unit and
$x$ is regular, at least one of $u_j,u_{j+1}$ is a unit at $w$. It is
the desired denominator. Finiteness of the integral closure over $R$
in the finite separable extension now supplies a single finite set of
ring generators for the chart. The two charts suffice.
\clearpage
\section{Comparison with the literature proof}\label{sec:external}
\tagline{Torsion}
The statement \code{ScanlonCosets}, proved by \code{torsion\_cosets}, is the specialization of
\href{https://swc-math.github.io/notes/files/03ScanlonNotes.pdf\#page=5}{Scanlon's
Arizona Winter School notes, Theorem~2.9}, to $\mathbb F_p[T]$. For each
positive power of a single generic-characteristic module over $\Omega$,
the torsion trace of a closed set is a finite union of cosets of
submodules of the torsion. Closing these cosets and using irreducibility
gives the dense-torsion assertion of \cite[Theorem~1]{S}.
The converse follows by Noetherian induction. Lean proves the equivalence
in \code{scanlon\_cosets\_iff}.

For a nonlinear $\phi_a$ specialize $T$ to $a$. The differential
is injective, and an $A$-torsion tuple has a finite orbit under $\phi_a$,
as the orbit lies in the finite kernel of an annihilator. A repeated
iterate gives a nonzero polynomial annihilator in $\mathbb F_p[T]$.
The direction of a nonempty additive coset is its difference set.
Applying the prime-ring statement for each nonlinear scalar therefore
proves stability of the same direction. For a linear scalar $b$ subtract
the actions of $t$ and $t+b$. This verifies the required $A$-stability.
The formal reduction does not invoke a mixed-module torsion assertion.

\tagline{Image at infinity}
Use the restriction $T\mapsto t$, now over the finitely generated
field $K$ of Appendix~\ref{sec:atlas}. In the ordinary Laurent division
ring $\mathcal L=\overline K((\tau^{-1}))$, let $\mathcal B$ centralize
all \emph{geometric} polynomial endomorphisms of the restricted module.
Choose a degree-zero series $Z$ over $K^{\rm sep}$ with
$\Phi Z=Z\tau^r$, $r=\deg_\tau\Phi$. For $\sigma$ acting on the
algebraic constants as the $d$-th power of arithmetic $p$-Frobenius, set
\[
   \rho_\infty(\sigma)=\sigma(Z)\tau^d Z^{-1}.
\]
The alternative hypothesis \code{Ground.ZywinaImage} asserts that
$\rho_\infty(W_K)\cap\mathcal B^\times$ is open in $\mathcal B^\times$.
This is the openness part of \cite[Theorem~1.2]{Z} with the representation
of \cite[Lemma~2.2]{Z}. It allows extra endomorphisms. Integer degree
uses $\mathbb F_p$ even if $K$ has a larger finite field of constants.
Lean constructs the ordinary completed ring, produces $Z$ and checks
independence of the choice. In the larger coefficient field, conjugation
reduces descent of centralizing coefficients to $u^{p^r}=u$. All these
roots are already in $\overline K$. This yields the required comparison
of full centralizers with their relative topologies. This comparison uses the cited result only over the finitely generated field.

\tagline{Reading the formal proof}
The open image hypothesis remains in a separate conditional proof.
Neither entry point of Appendix~\ref{sec:lean} uses it. In the Lean project, \code{Paper.txt} and \code{Statements.txt} give theorem types, \code{Inspect.txt} expands
the definitions, and \code{Dependencies.tsv} lists the local theorems
reached from the stronger entry point.

\clearpage\section{The fields at one height scale}
Retain the notation of the manuscript. In particular $K$ is finitely generated over $\mathbb F_p$, $\Phi=\phi_t$ has $\tau$-degree $r>0$, and $\mathbf F=(\overline K)^*$ carries the normalized height $H$. Allow the positive scales $M_n$ to tend to infinity along the ultrafilter. The coefficient field in Proposition~\ref{prop:drglobal} is
\[
 B=K^*\cap\Fz,\qquad \Fz=\{H=0\},\qquad \Fb=\{H<\infty\}.
\]
A germ in $B$ has a representative in $K$ with vanishing normalized height. This is the description used by \code{HeightScale.smallBase\_iff}. The fields $\Fb$ and $\Fz$ are algebraically closed by the monic root estimate. The field $B$ need not be algebraically closed.

\tagline{A bounded differential field}
To work throughout inside $\Fb$, use the bounded version in Section~\ref{sec:trunc}, namely
\[
 J_b=\{z\in(\Ksep)^* : H(D_\nu z)<\infty \text{ for every fixed }\nu\},
 \qquad C_b=C_*\cap\Fb,\qquad L_b=\Ksep C_b .
\]
The index $\nu=0$ is included. The product rule and the recursion for derivatives of an inverse make $J_b$ a field. The iterativity identity makes it stable under each $D_\mu$. Its simultaneous constants are exactly $C_b$. All diagonal elements of $\Ksep$ belong to $J_b$, and the global estimate \eqref{eq:drheightder} puts $K^*\cap\Fb$ in $J_b$ as well.

Lemma~\ref{lem:drwr} gives a nonzero minor for every finite list of diagonal elements linearly independent over $\Fpc$. This minor remains nonzero in $J_b$, so $\Ksep$ and $C_b$ are linearly disjoint over $\Fpc$. Consequently every geometric automorphism acts on $L_b$ by fixing $C_b$ and acting on the diagonal. In particular $L_b\subset J_b\subset\Fb$. The boundedness of the inputs to the triangular sums is verified in Appendix~\ref{sec:representatives}. The proof of Lemma~\ref{lem:drsmallmatrix} can then be run over $L_b$ with constants $C_b$, including the initial choice of the space of equations. No comparison of bases over $L$ and $L_b$ is required.

\clearpage
\section{The operator ring and the image at infinity}
Let $D=\Fz((\tau^{-1}))$ with $\tau c=c^p\tau$ and $\|u\|=p^{\deg_\tau u}$ for $u\ne 0$. The field $\Fz$ is perfect, so these series form a division ring by inversion of the leading monomial followed by geometric inversion. A Cauchy sequence has a common upper degree bound and its coefficients in each fixed range of high degrees stabilize. These stabilized coefficients give its limit. Thus $D$ is a complete normed division ring.

\tagline{The action}
Take $V$ to be the completion of the additive quotient $\Fb/\Fz$ in the metric of Section~\ref{sec:series}. A nonzero constant in $\Fz$ preserves distance by the height bounds for multiplication and inversion. The action of $u=\sum_{j\le m}u_j\tau^j$ therefore satisfies
\[
 d(u v,u w)\le \sum_{j\le m}p^j d(v,w)=\frac p{p-1}\|u\|\,d(v,w)
 \qquad (u\ne0).
\]
The same estimate applied to $u-u'$ yields joint continuity. Absolute convergence of the double sum, as in Section~\ref{sec:series}, gives associativity of the action. The space is nonzero. For $a\in K$ with $h(a)>0$, the sequence $a^{\lceil M_n\rceil}$ has normalized height $h(a)$. These choices define the \code{HeightAction}, with the quotient map followed by completion.

For \code{OrbitModel} take the diagonal algebraically closed subfield $\overline K\subset\Fz$ and embed the polynomial operators into $D$. A commuting operator with diagonal coefficients belongs by definition to $\mathcal O=\operatorname{Cent}_{\overline K[\tau]}(\Phi)$. The inclusion of $\mathcal O$ into $E=\mathcal O\otimes_{\mathbb F_p[t]}\mathbb F_p(t)\subset D$ gives its action by an $E$-scalar, nonzero for a nonzero operator.

\tagline{The centralizer}
For the degree-zero conjugator $Z$ of \eqref{eq:drconj}, conjugation by $Z^{-1}$ sends $\Phi$ to $\tau^r$. A series commuting with $\tau^r$ has every coefficient satisfying $a^{p^r}=a$. These solutions in $\Fz$ are the diagonal elements of $\mathbb F_{p^r}$. Thus enlarging the coefficient field from $\overline K$ to $\Fz$ leaves the centralizer of $\Phi$ unchanged. Conjugation preserves the degree topology. Since $E_\infty$ contains $\Phi$, the nonzero centralizer of $E_\infty$ in $D$ is the same topological group as $B^\times$ of Lemma~\ref{lem:drgalois}, where $B$ there denotes a division algebra.

\tagline{The Weil image}
For a finite subset $S\subset\Ksep$, the subgroup of $W_K$ fixing $S$ pointwise is the Weil group over $K(S)$, with degree still measured relative to $\mathbb F_p$. Apply Zywina's \href{https://arxiv.org/abs/1110.4098}{Theorem~1.2 and Lemma~2.2} to the restriction to $\mathbb F_p[t]$ over that field. The image intersected with this centralizer is open in the centralizer. Its elements satisfy $\|\rho_\infty(\sigma)\|=p^{\deg\sigma}$. Degree zero gives a geometric automorphism and the formula $\rho_\infty(\sigma)=\sigma(Z)Z^{-1}$. The preceding discussion describes its extension to $L_b$. This is the route in the main text. The Lean proof of
Appendix~\ref{sec:lean} uses the commutant test at this point.

In the argument using openness, for any finite list of elements of $L_b$ one may take $S$ to contain every diagonal coefficient in chosen fractional expressions for the list. The elements $1+\Phi^{-m}$ centralize $E_\infty$ and approach $1$. For every sufficiently large $m$ choose a preimage fixing $S$. Its norm under the representation is one, so its degree is zero. Its extension fixes the original list and supplies the required translation by $\Phi^{-m}$ on the completed quotient.

\clearpage
\linespread{1}\fontsize{10.5}{12.35}\selectfont
\section{Representatives, local places and Hasse derivatives}\label{sec:representatives}
Let $x$ be a tuple as in Proposition~\ref{prop:drglobal}. Fix representatives for the finite quotients $\Lambda/\Phi^k\Lambda$. For each positive $k$ take $B_k\ge1$ bounding the representative heights, the sum of the coefficient heights of $\Phi^k$, the constant in the polynomial height estimate for $\Phi^k$, and $p^{rk}h(b_{-a})$ for $0\le a\le k$, where $Z^{-1}=\sum b_{-a}\tau^{-a}$. Increase $B_k$ to be nondecreasing. For each index $n$ use the largest positive $k$ with $kB_k\le M_n$, using $1$ if the set is empty. This finite choice works for an ultrafilter on any index set, since each fixed $k$ eventually qualifies. Then $k_n\to\infty$ and $B_{k_n}/M_n\to0$ along that filter.

Write $x_{i,n}=\Phi^{k_n}(y_{i,n})+b_{i,n}$. The multipliers of the heights of $y_{i,n}$ are $p^{rk_n}$. Thus $Y_i=(y_{i,n}^{p^{rk_n}})_n$ has bounded normalized height, and $c_a=(b_{-a}^{p^{rk_n}})_n$ belongs to $\Fz$ for each fixed $a$. By the inverse recursion of Lemma~\ref{lem:drtail}, $b_{-a}^{p^a}\in\Ksep$. For fixed $a,j$ the element
\[
                  (c_a Y_i^{p^{-a}})^{p^{-j}}
\]
has a representative $(b_{-a}^{p^a} y_{i,n})^{p^{rk_n-a-j}}$ on a member of the ultrafilter. Every fixed positive derivative therefore vanishes and the normalized height is finite. This puts each such element in $C_b$, as needed for the fixed inputs to \code{LaurentData}. All arguments, offsets and coefficients of $\Phi$ lie in the ring of elements of $K$ integral outside the poles of the chosen generators and coefficients.

\tagline{Finite tables of places}
At each prime divisor $v$ of the normal projective model take the positive pole order weighted by $\deg v$. For any finite list $T$ of elements of $\overline K$, use $K'=K(T)$ and its finite normalization. At a prime $w$ over $v$ multiply the positive order by $\deg w/[K':K]$, and retain the finitely many $w$ at which a member of $T$ has a pole. Each such valuation extends to $\overline K$, with its normalization fixed on $K'$. For an element of $K$ the restriction factor is
\[
           \frac{e(w/v)[\kappa(w):\kappa(v)]}{[K':K]} .
\]
These factors sum to one over the full fiber by the length formula for the finite normalization of a discrete valuation ring. Indeed the integral closure is a free module of rank $[K':K]$ over the base valuation ring. The dimension of its quotient by the base uniformizer is the sum of the ramification indices times the residue degrees, also in the inseparable case. The retained factors therefore sum to at most one. Indexing the extended valuations by the list and prime gives a common set of places for \code{LocalTables}.

\tagline{An alternative construction in Lean}
The formal proof extends one valuation over each ground place and averages over the distinct conjugates of each element. For a finite test tuple the same averaging can be performed over its common orbit. All fibers over the orbit of a coordinate have equal size. This gives the same restriction to the base, also for inseparable elements, without assuming a table on the algebraic closure.

\tagline{Bounded height on the ground field}
Take the polarization pulled back by a finite map to projective space over the finite field, using homogeneous Noether normalization. A prime divisor of degree at most $b$ maps onto a hypersurface of degree at most $b$ by the projection formula. There are finitely many such hypersurfaces and finitely many primes over each. Thus only finitely many effective pole divisors have degree at most $b$. Each bounds a finite-dimensional space of sections over the finite field. This gives the global Northcott property used for the ground divisor table.

\tagline{Finite cover}
Choose a finite affine cover and finitely many algebra generators on each chart over $\mathbb F_p$. For each $v$ choose a chart containing its generic point. Its valuation ring is the localization at that point, so every integral element is a fraction in these generators with unit denominator. A uniformizer lowers a positive pole by one. These are the inputs for the local derivative calculation of \eqref{eq:drheightder}.

\clearpage
\normalsize\section{Passing from a single scale to the finite-rank reduction}\label{sec:passage}
The ambient field can first be taken to be the algebraic closure of a finitely generated field. Indeed the equations, module data and generators of a rational spanning module use only finitely many coefficients. All division points are algebraic over the resulting field by the division equations. The resulting cosets extend to any larger algebraically closed field, with unchanged trace on the group.

\tagline{The field for the generic tuple}
For each finitely generated module of tuples enlarge the field of definition $K$ by its generators and a finite generating set of endomorphisms. Its algebraic closure is unchanged. For a positive-dimensional irreducible $Y$ with dense intersection with this module, use an ultrafilter on the intersection avoiding each proper closed subset of $Y$. Such a filter exists by irreducibility and density. In particular it avoids every finite subset. Work with $M_n$ the maximum coordinate height, increased to $1$ if necessary. The heights on $K$ are integral for integral polarization weights. Poles are confined to a fixed finite set, so bounded-height tuples form a finite set by projectivity over a finite field. Hence $M_n$ tends to infinity. A coordinate with zero normalized height is eventually strictly below the maximum.

The finite $\mathbb F_p[t]$-module structure of $A$ makes the coordinates of the entire tuple module lie in $\mathbb F_p[\Phi]S$ for a finite $S\subset K$. Take the coordinates of the chosen module generators acted on by generators of $A$ over $\mathbb F_p[t]$. On the set supporting the ultrafilter these are representatives of precisely the type used by \code{proposition\_from\_generators}.

For the action on the height quotient, clear a denominator in $E$ by a nonzero element of $\mathbb F_p[t]$. The remaining endomorphism has coefficients in $K$ by the choice of field and commutes with $\phi(A)$. It therefore preserves the base field. The same construction applies to all subtuples. To pass from equations over $K$ to ambient coefficients, expand the finitely many coefficients in a $K$-basis of the ambient field. Each basis relation with coefficients in $K^*$ splits componentwise on a member of the ultrafilter. This is the descent used in \code{base\_free\_change}. No algebraicity claim about all ambient germs of height zero is needed.

\tagline{Bounded fixed points}
For \code{DivisorModels} include all prescribed data in $K$ and add field generators of $K$ to the fixed set. Choose a finite set $S$ of bad places so that outside it all fixed data and all coefficients of the actions of a finite set of ring generators are integral, and $\Phi$ has unit leading coefficient. Composition and addition give integrality of every $\phi_a$. For $a\ne0$, comparison of leading coefficients in $\phi_a\Phi=\Phi\phi_a$ gives $v(c)=p^r v(c)$ for the leading coefficient $c$ of $\phi_a$, hence $v(c)=0$. Its derivative is $a\ne0$. All extensions of all prime divisors, normalized on $K$, are permuted by conjugacy. Their positive pole orders on each element are bounded, by passing to a finite extension containing it. The space of sections of $m\sum_{v\in S}v$ is finite.

Lean derives \code{FixedBalls} in \code{fixedBalls\_of\_divisors}. Division points are separable and integral off $S$, since poles there persist under $\phi_a$. On the subring of $\Ksep$ integral off $S$, take the ceiling of the maximum positive pole order $q(x)$, including zero. Since $q(x^m)=m q(x)$, rounding costs at most $m$ in the power estimate. Fixed elements lie in $K$ by separability, hence form finite sets at bounded weight. The main text uses \href{https://math.berkeley.edu/~scanlon/papers/mmdr10f00.pdf}{Scanlon's Theorem~1} for the product loci in Lemma~\ref{lem:fewdirections}. The skew-polynomial proof uses \code{torsion\_cosets} from Appendix~\ref{sec:lean}. The ordinary-polynomial proof uses the same two reductions after descent to finite transcendence degree (\code{CoreFinite.lean}).

\begin{thebibliography}{BDJK}\markboth{References}{References}\raggedright
\small\setlength{\itemsep}{3pt}
\bibitem[AT]{AT} G.~W.~Anderson and D.~S.~Thakur, \href{https://doi.org/10.2307/1971503}{\emph{Tensor powers of the Carlitz module and zeta values}}, Ann. of Math. (2) \textbf{132} (1990), 159--191.
\bibitem[BNS]{BNS} G.~Binyamini, D.~Novikov and F.~M. Saettone, \emph{The Pila--Zannier strategy for Drinfeld modules and Drinfeld modular curves}, \arxiv{2607.19952}, 2026.
\bibitem[Bo]{Bo} V.~Bosser, \href{https://doi.org/10.1023/A:1020072121370}{\emph{Hauteurs normalis\'ees des sous-vari\'et\'es de produits de modules de Drinfeld}}, Compos. Math. \textbf{133} (2002), 323--353.
\bibitem[D]{D} L.~Denis, \href{https://doi.org/10.1515/9783110886153.285}{\emph{G\'eom\'etrie diophantienne sur les modules de Drinfeld}}, in \emph{The Arithmetic of Function Fields}, Ohio State Univ. Math. Res. Inst. Publ. \textbf{2}, de Gruyter, 1992, 285--302.
\bibitem[De]{De} L.~Demangos, \href{https://doi.org/10.5802/afst.1491}{\emph{Some examples toward a Manin--Mumford conjecture for abelian uniformizable $T$-modules}}, Ann. Fac. Sci. Toulouse Math. (6) \textbf{25} (2016), 171--190.
\bibitem[G]{G} D.~Ghioca, \href{https://doi.org/10.4153/CMB-2010-020-7}{\emph{Towards the full Mordell--Lang conjecture for Drinfeld modules}}, Canad. Math. Bull. \textbf{53} (2010), 95--101. Numbering follows \arxiv{math/0611476}.
\bibitem[Ge]{Ge} T.~Ge, \href{https://doi.org/10.1093/imrn/rnad167}{\emph{Uniform Mordell--Lang plus Bogomolov}}, Int. Math. Res. Not. \textbf{2024}, no.~9, 7360--7378. See also \arxiv{2202.02497}.
\bibitem[Go]{Goel} D.~Goel, \emph{Demangos's (2016) Manin--Mumford conjecture proved for products of equal-rank Drinfeld modules}, \href{https://hexagonmath.org/pdf/2612.03344v1}{Hexagon preprint 2612.03344v1}, 17 December 2026.
\bibitem[Gex]{Gex} D.~Ghioca, \href{https://personal.math.ubc.ca/~dghioca/papers/maximal.pdf}{\emph{Mordell exceptional locus for subvarieties of the additive group}}, Math. Res. Lett. \textbf{15} (2008), 43--50.
\bibitem[GGK]{GGK} Z.~Gao, T.~Ge and L.~K\"uhne, \href{https://doi.org/10.5802/pmihes.26}{\emph{The uniform Mordell--Lang conjecture}}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{143} (2026), 189--235. See also \arxiv{2105.15085}.
\bibitem[GMW]{GMW} D.~Ghioca, \href{https://personal.math.ubc.ca/~dghioca/papers/mw2.pdf}{\emph{The Lehmer inequality and the Mordell--Weil theorem for Drinfeld modules}}, J. Number Theory \textbf{122} (2007), 37--68. Numbering follows the linked text.
\bibitem[GS]{GS} D.~Ghioca and T.~Scanlon, \emph{Algebraic equations on the ad\`elic closure of a Drinfeld module}, Israel J. Math. \textbf{194} (2013), 461--483. See also \arxiv{1012.1825}.
\bibitem[GT]{GT} D.~Ghioca and T.~J. Tucker, \href{https://personal.math.ubc.ca/~dghioca/papers/Ghioca_Tucker_final.pdf}{\emph{A dynamical version of the Mordell--Lang conjecture for the additive group}}, Compos. Math. \textbf{144} (2008), 304--316. Numbering follows the linked text.
\bibitem[Po]{Po} B.~Poonen, \emph{Mordell--Lang plus Bogomolov II: the division group}, \arxiv{math/9808127}, 1998.
\bibitem[S]{S} T.~Scanlon, \href{https://math.berkeley.edu/~scanlon/papers/mmdr10f00.pdf}{\emph{Diophantine geometry of the torsion of a Drinfeld module}}, J. Number Theory \textbf{97} (2002), 10--25.
\bibitem[SU]{SU} T.~Scanlon, \href{https://math.berkeley.edu/~scanlon/papers/autouni.pdf}{\emph{Automatic uniformity}}, Int. Math. Res. Not. \textbf{2004}, no.~62, 3317--3326.
\bibitem[W]{W} J.~T.-Y. Wang, \href{https://doi.org/10.1007/s00229-001-0207-2}{\emph{The Mordel--Weil theorems for Drinfeld modules over finitely generated function fields}}, Manuscripta Math. \textbf{106} (2001), 305--314.
\bibitem[Z]{Z} D.~Zywina, \emph{The Sato--Tate law for Drinfeld modules}, Trans. Amer. Math. Soc. \textbf{368} (2016), 2185--2222. Numbering follows \arxiv{1110.4098}.
\end{thebibliography}
\end{document}